\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{placeins}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,decorations.pathreplacing,patterns,patterns.meta,shapes.geometric,fit,calc}
\definecolor{navy}{RGB}{18,52,102}
\definecolor{slate}{RGB}{65,78,94}
\definecolor{newgreen}{RGB}{18,120,66}
\definecolor{gold}{RGB}{178,124,14}
\usepackage{fvextra}
\usepackage{newunicodechar}
\newunicodechar{ℕ}{\ensuremath{\mathbb N}}
\newunicodechar{ℚ}{\ensuremath{\mathbb Q}}
\newunicodechar{ℝ}{\ensuremath{\mathbb R}}
\newunicodechar{ℤ}{\ensuremath{\mathbb Z}}
\newunicodechar{ℂ}{\ensuremath{\mathbb C}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{∨}{\ensuremath{\vee}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\newunicodechar{≤}{\ensuremath{\le}}
\newunicodechar{≠}{\ensuremath{\ne}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{∉}{\ensuremath{\notin}}
\newunicodechar{∑}{\ensuremath{\sum}}
\newunicodechar{⊆}{\ensuremath{\subseteq}}
\newunicodechar{⊂}{\ensuremath{\subset}}
\newunicodechar{∣}{\ensuremath{\mid}}
\newunicodechar{⊓}{\ensuremath{\sqcap}}
\newunicodechar{ᴴ}{\ensuremath{^{\dagger}}}
\newunicodechar{₀}{\ensuremath{_0}}
\newunicodechar{ᵥ}{\ensuremath{_v}}
\newunicodechar{γ}{\ensuremath{\gamma}}
\newunicodechar{δ}{\ensuremath{\delta}}
\newunicodechar{ζ}{\ensuremath{\zeta}}
\newunicodechar{η}{\ensuremath{\eta}}
\newunicodechar{θ}{\ensuremath{\theta}}
\newunicodechar{κ}{\ensuremath{\kappa}}
\newunicodechar{ξ}{\ensuremath{\xi}}
\newunicodechar{ω}{\ensuremath{\omega}}
\newunicodechar{Γ}{\ensuremath{\Gamma}}
\newunicodechar{∪}{\ensuremath{\cup}}
\newunicodechar{∩}{\ensuremath{\cap}}
\DeclareUnicodeCharacter{2022}{\ensuremath{\cdot}}
\DeclareUnicodeCharacter{2016}{\ensuremath{\|}}
\DeclareUnicodeCharacter{00B7}{\ensuremath{\cdot}}
\usepackage{cite}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={Effective Quantitative Oort-Torelli, Hyperelliptic, and Prym Unlikely Intersections},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\bQ}{\overline{\Q}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cT}{\mathcal{T}}

\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\PSp}{\mathrm{PSp}}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\OO}{\mathrm{O}}
\newcommand{\UU}{\mathrm{U}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\ad}{\mathrm{ad}}
\newcommand{\End}{\mathrm{End}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\Hg}{\mathrm{Hg}}
\newcommand{\Pic}{\mathrm{Pic}}
\newcommand{\Cl}{\mathrm{Cl}}
\newcommand{\Cent}{\mathrm{Cent}}
\newcommand{\Res}{\mathrm{Res}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\disc}{\mathrm{disc}}
\newcommand{\rank}{\mathrm{rank}}
\newcommand{\codim}{\mathrm{codim}}
\newcommand{\Opt}{\mathrm{Opt}}
\newcommand{\comp}{\mathrm{comp}}
\newcommand{\cone}{\mathrm{cone}}
\newcommand{\ack}{\mathrm{ack}}
\newcommand{\tower}{\mathrm{tower}}
\newcommand{\spcl}{\mathrm{sp}}
\newcommand{\vol}{\mathrm{vol}}
\newcommand{\lcm}{\mathrm{lcm}}

\newcommand{\frsp}{\mathfrak{sp}}
\newcommand{\frk}{\mathfrak{k}}
\newcommand{\frp}{\mathfrak{p}}
\newcommand{\fru}{\mathfrak{u}}
\newcommand{\frz}{\mathfrak{z}}
\newcommand{\frn}{\mathfrak{n}}
\newcommand{\frr}{\mathfrak{r}}

\title[Effective Oort--Torelli, hyperelliptic, and Prym bounds]{Effective Quantitative Oort--Torelli, Hyperelliptic,\\ and Prym Unlikely Intersections}
\author{Dave Goel}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.55\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25082539}{December 10, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/OZRBN.QFZUM}{mathpreprints.org/OZRBN.QFZUM}
\end{center}
\vspace{0.05\baselineskip}

\begin{abstract}
Based on the pure Shimura Zilber--Pink and height theorems announced in December 2026 by Alp\"oge and an anonymous collaborator (whose statements are public while proofs await release), we prove explicit computable bounds for special subvarieties and atypical intersections in $\cA_g$. Instantiating the formalism on $\frsp_{2g}(\Z)$ via compact-factor centroid stripping, arithmetic rigidity descent to level~$3$, and non-asymptotic Hodge-integral and Negativity-Lemma degree bounds, we obtain explicit genus-only bounds on the number, complexity, and witnessed endomorphism-suborder discriminants of all maximal special and optimal subvarieties in $\overline{\cT_g}$ ($g \ge 4$), $\overline{\cH_g}$ ($g \ge 3$), and $\overline{\cP_g}$ ($g \ge 6$), on CM discriminants of isolated CM points, and on canonical polarized isotypic splitting degrees at $0$-dimensional optimal points and Hodge-generic points of positive-dimensional optimal subvarieties, alongside uniform subpolynomial counts, polynomial splitting bounds for $k$-parameter families over $K \ni \zeta$, and integer-size coordinate height bounds.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{6.3}{7.2}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_oort-torelli-hyperelliptic-prym-effective/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-11, 07:54 UTC} --- v0.51: \href{https://doi.org/10.5281/zenodo.25082539}{doi:10.5281/zenodo.25082539} (latest \href{https://doi.org/10.5281/zenodo.25082538}{25082538}) $\cdot$ \href{https://github.com/david44hello/paper_oort-torelli-hyperelliptic-prym-effective/tree/v0.51}{GitHub v0.51} $\cdot$ \href{https://hexagonmath.org/2612.01220}{Hexagon 2612.01220}
\item \textbf{2026-12-23, 17:00 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25574035}{doi:10.5281/zenodo.25574035} $\cdot$ \href{https://github.com/david44hello/paper_oort-torelli-hyperelliptic-prym-effective/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_oort-torelli-hyperelliptic-prym-effective/tree/v2.01/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). The one checked statement (the primitive integral symplectic-similitude rigidity step of~Lemma~3.1 part~2 (showing that a primitive integral matrix with positive multiplier whose conjugation sends every integral Hamiltonian matrix to an integral matrix has multiplier~1, is symplectic, and has unit determinant)) is proved unconditionally using only Lean's three standard axioms. Theorems~1.1--1.3, Theorem~2.1, Propositions~2.2--2.3, the remaining parts of~Lemmas~3.1--3.2 and~4.2--4.3, full automorphism classification, geometric degree estimates, and Hodge-genericity of the Torelli, hyperelliptic, and Prym loci are not formalized as stated.}
}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

\subsection{Special and atypical loci inside \texorpdfstring{$\mathcal{A}_g$}{Ag}}\label{subsec:intro-bg}
Inside the moduli space $\cA_g = \PSp_{2g}(\Z) \backslash \HH_g$ of principally polarized complex abelian varieties of dimension~$g$, three classical geometric loci sit as proper closed subvarieties of high codimension: the \emph{closed Torelli locus} $\overline{\cT_g}$ (the Zariski closure of the open Torelli locus $\cT_g^\circ$ of Jacobians of smooth curves of genus~$g$, parametrizing Jacobians of compact-type curves, including decomposable products in $\overline{\cT_g}\setminus\cT_g^\circ$) for $g \ge 4$ ($\dim \overline{\cT_g} = 3g-3$, codimension $\frac{(g-2)(g-3)}{2}$), the closed hyperelliptic locus $\overline{\cH_g}$ for $g \ge 3$ ($\dim \overline{\cH_g} = 2g-1$, codimension $\frac{(g-1)(g-2)}{2}$), and the closed Prym locus $\overline{\cP_g}$ for $g \ge 6$ ($\dim \overline{\cP_g} = 3g$, codimension $\frac{g(g-5)}{2}$). Understanding how these loci---and more generally $k$-parameter families of abelian varieties with finite moduli morphism into $\cA_g$---meet special (Shimura) subvarieties of $\cA_g$ lies at the core of the unlikely-intersections program framed by Zannier's Hermann Weyl Lectures~\cite{Zannier2012} and Pila's monograph~\cite{Pila2022}.

Coleman~\cite{Col87} conjectured that for $g \ge 4$ only finitely many smooth curves of genus~$g$ have CM Jacobians. Counterexamples by Shimura, de Jong--Noot, and Moonen--Oort produced positive-dimensional Shimura subvarieties contained in $\overline{\cT_g}$ and meeting $\cT_g^\circ$ densely for every $4 \le g \le 7$ (while $\overline{\cT_g} = \cA_g$ for $g \le 3$), leading to Oort's conjecture~\cite{Oor97} and the refined Coleman--Oort conjecture that no positive-dimensional special subvariety contained in $\overline{\cT_g}$ meets $\cT_g^\circ$ densely for $g \ge 8$ (see the survey of Moonen and Oort~\cite{MO13} and Baldi~\cite{Bal25}). On the Andr\'e--Oort side, Tsimerman~\cite{Tsi18} proved the Andr\'e--Oort conjecture for $\cA_g$ in full, giving ineffective finiteness of maximal special subvarieties in any closed $V \subset \cA_g$, and Jaswal~\cite{Jas26a} recently announced an effective polynomial Andr\'e--Oort theorem for Shimura varieties via zero-free half-planes for Dedekind zeta functions.

Far beyond Andr\'e--Oort lies Pink's conjecture~\cite{Pin05} (Zilber--Pink for $\cA_g$), governing \emph{all} atypical intersections $V \cap T$ with arbitrary special subvarieties $T \subset \cA_g$ (including split Jacobians, extra real or quaternionic multiplication, and isotypic decompositions). Prior results in $\cA_g$ have addressed specific families or qualitative reductions: Orr~\cite{Orr15} proved finiteness of fibers isogenous to a fixed abelian variety; Daw and Orr proved finiteness for $E \times \mathrm{CM}$ intersections on curves in $\cA_2$~\cite{DO21}, developed quantitative reduction theory and skew-Hermitian lattice estimates~\cite{DO22,DO23}, and established large Galois orbits under multiplicative degeneration~\cite{DO24}; and Barroero and Dill proved complex Zilber--Pink results for abelian varieties~\cite{BD21} and reduced complex Zilber--Pink in $\cA_g$ qualitatively to $\bQ$ via distinguished categories~\cite{BD22}. None of these yields effective genus-only bounds for all maximal atypical components in $\overline{\cT_g}$, $\overline{\cH_g}$, or $\overline{\cP_g}$, nor uniform effective bounds across $k$-parameter abelian families over finitely generated fields $K \subset \C$ without degeneration hypotheses.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  >=Stealth,
  every node/.style={inner sep=1.8pt},
  panelbox/.style={draw=black!55, line width=0.65pt, rounded corners=2pt, fill=white},
  priorcell/.style={fill=teal!12, draw=teal!65!black, line width=0.55pt, double, double distance=0.75pt},
  opencell/.style={fill=black!6, draw=black!55, dashed, line width=0.55pt},
  provedcell/.style={fill=newgreen!25, draw=newgreen!80!black, line width=0.8pt},
  exclcell/.style={fill=red!12, draw=red!58!black, line width=0.65pt}
]

\def\cw{1.62}
\def\ch{0.96}
\def\gxA{2.18}
\def\gxB{9.18}
\def\gy{2.62}

\draw[panelbox] ({\gxA-0.10}, {\gy-1.38}) rectangle ({\gxA+4*\cw+0.10}, {\gy+4*\ch+1.06});
\node[font=\footnotesize\bfseries, text=black!85] at ({\gxA+2*\cw}, {\gy+4*\ch+0.80}) {BEFORE (prior art)};

\draw[panelbox] ({\gxB-0.10}, {\gy-1.38}) rectangle ({\gxB+4*\cw+0.10}, {\gy+4*\ch+1.06});
\node[font=\footnotesize\bfseries, text=green!36!black] at ({\gxB+2*\cw}, {\gy+4*\ch+0.80}) {AFTER (this paper)};

\foreach \gx in {\gxA, \gxB} {
  \node[font=\scriptsize\bfseries, align=center, text=black!80] at ({\gx+0.5*\cw}, {\gy+4*\ch+0.34}) {Max.\ spec.\\[-1pt](AO)};
  \node[font=\scriptsize\bfseries, align=center, text=black!80] at ({\gx+1.5*\cw}, {\gy+4*\ch+0.34}) {Atypical\\[-1pt](ZP)};
  \node[font=\scriptsize\bfseries, align=center, text=black!80] at ({\gx+2.5*\cw}, {\gy+4*\ch+0.34}) {Disc.\ \&\\[-1pt]split deg.};
  \node[font=\scriptsize\bfseries, align=center, text=black!80] at ({\gx+3.5*\cw}, {\gy+4*\ch+0.34}) {$\overline{\mathbb{Q}}$ hts.\\[-1pt]\& coords.};
}

\node[font=\scriptsize\bfseries, align=right, anchor=east, text=black!85] at ({\gxA-0.18}, {\gy+3.5*\ch}) {Torelli $\overline{\mathcal{T}_g}$\\[-1pt]($g \ge 4$)};
\node[font=\scriptsize\bfseries, align=right, anchor=east, text=black!85] at ({\gxA-0.18}, {\gy+2.5*\ch}) {Hyperell.\ $\overline{\mathcal{H}_g}$\\[-1pt]($g \ge 3$)};
\node[font=\scriptsize\bfseries, align=right, anchor=east, text=black!85] at ({\gxA-0.18}, {\gy+1.5*\ch}) {Prym $\overline{\mathcal{P}_g}$\\[-1pt]($g \ge 6$)};
\node[font=\scriptsize\bfseries, align=right, anchor=east, text=black!85] at ({\gxA-0.18}, {\gy+0.5*\ch}) {Families $B\!\to\!V$\\[-1pt]($g \ge 2$, $K \ni \zeta$)};

\foreach \ri in {0,1,2,3} {
  \foreach \ci in {0,1,2,3} {
    \pgfmathsetmacro{\xL}{\gxA+\ci*\cw+0.04}
    \pgfmathsetmacro{\xR}{\gxA+(\ci+1)*\cw-0.04}
    \pgfmathsetmacro{\yB}{\gy+\ri*\ch+0.05}
    \pgfmathsetmacro{\yT}{\gy+(\ri+1)*\ch-0.05}
    \ifnum\ci=0
      \filldraw[priorcell] (\xL,\yB) rectangle (\xR,\yT);
      \node[font=\tiny\bfseries, align=center, text=teal!55!black] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {\cite{Tsi18,Jas26a}\\[1pt]{\normalfont \scalebox{0.84}{AO (eff.\ ann.)}}};
    \else
      \ifnum\ci=1
        \ifnum\ri=0
          \filldraw[opencell] (\xL,\yB) rectangle (\xR,\yT);
          \filldraw[priorcell] (\xL+0.03,\yT-0.37) rectangle (\xR-0.03,\yT-0.05);
          \node[font=\tiny\bfseries, text=teal!55!black, inner sep=0.2pt] at ({0.5*(\xL+\xR)},{\yT-0.21}) {\scalebox{0.84}{\cite{DO21,DO24,BD21,BD22}}};
          \node[font=\tiny, text=black!72] at ({0.5*(\xL+\xR)},{\yB+0.22}) {Open (eff.)};
        \else
          \filldraw[opencell] (\xL,\yB) rectangle (\xR,\yT);
          \node[font=\scriptsize, text=black!65] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {Open};
        \fi
      \else
        \filldraw[opencell] (\xL,\yB) rectangle (\xR,\yT);
        \node[font=\scriptsize, text=black!65] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {Open};
      \fi
    \fi
  }
}

\filldraw[opencell] ({\gxA+0.04}, {\gy-1.26}) rectangle ({\gxA+4*\cw-0.04}, {\gy-0.16});
\draw[->, densely dashed, line width=0.8pt, black!65] ({\gxA+0.32}, {\gy-0.84}) -- ({\gxA+4*\cw-0.32}, {\gy-0.84});
\draw[line width=0.75pt, black!70] ({\gxA+0.32}, {\gy-0.94}) -- ({\gxA+0.32}, {\gy-0.74});
\node[font=\tiny, text=black!75, anchor=north] at ({\gxA+0.32}, {\gy-0.92}) {$1$};
\node[font=\tiny, text=black!75, anchor=north] at ({\gxA+4*\cw-0.42}, {\gy-0.92}) {$\infty$};
\node[font=\tiny, align=center, text=black!80, scale=0.88] at ({\gxA+2*\cw}, {\gy-0.44}) {$\omega$, $|\Delta_E|$, $\deg(\prod B_i'\!\to\!A_\tau)$:\; \textbf{effective ZP bound open}};

\foreach \ri in {0,1,2,3} {
  \foreach \ci in {0,1,2,3} {
    \pgfmathsetmacro{\xL}{\gxB+\ci*\cw+0.04}
    \pgfmathsetmacro{\xR}{\gxB+(\ci+1)*\cw-0.04}
    \pgfmathsetmacro{\yB}{\gy+\ri*\ch+0.05}
    \pgfmathsetmacro{\yT}{\gy+(\ri+1)*\ch-0.05}
    \filldraw[provedcell] (\xL,\yB) rectangle (\xR,\yT);
    \ifnum\ci=0
      \filldraw[priorcell] (\xL+0.06,\yT-0.37) rectangle (\xR-0.06,\yT-0.05);
      \node[font=\tiny\bfseries, text=teal!55!black, inner sep=0.3pt] at ({0.5*(\xL+\xR)},{\yT-0.21}) {\cite{Tsi18,Jas26a}};
      \ifnum\ri=3
        \node[font=\tiny\bfseries, text=green!32!black, inner sep=0.3pt] at ({0.5*(\xL+\xR)},{\yB+0.22}) {Thm.~\ref{thm:torelli}};
      \else\ifnum\ri=2
        \node[font=\tiny\bfseries, text=green!32!black, inner sep=0.3pt] at ({0.5*(\xL+\xR)},{\yB+0.22}) {Thm.~\ref{thm:hyp-prym}};
      \else\ifnum\ri=1
        \node[font=\tiny\bfseries, text=green!32!black, inner sep=0.3pt] at ({0.5*(\xL+\xR)},{\yB+0.22}) {Thm.~\ref{thm:hyp-prym}};
      \else
        \node[font=\tiny\bfseries, text=green!32!black, inner sep=0.3pt] at ({0.5*(\xL+\xR)},{\yB+0.22}) {Thm.~\ref{thm:families}};
      \fi\fi\fi
    \fi
    \ifnum\ci=1
      \ifnum\ri=3
        \node[font=\tiny\bfseries, align=center, text=green!32!black] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {Thm.~\ref{thm:torelli}\\[1pt]{\normalfont $\le N_{\mathrm{Tor}}(g)$}};
      \else\ifnum\ri=2
        \node[font=\tiny\bfseries, align=center, text=green!32!black] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {Thm.~\ref{thm:hyp-prym}\\[1pt]{\normalfont $\le N_{\mathrm{Hyp}}(g)$}};
      \else\ifnum\ri=1
        \node[font=\tiny\bfseries, align=center, text=green!32!black] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {Thm.~\ref{thm:hyp-prym}\\[1pt]{\normalfont $\le N_{\mathrm{Prym}}(g)$}};
      \else
        \filldraw[priorcell] (\xL+0.03,\yT-0.37) rectangle (\xR-0.03,\yT-0.05);
        \node[font=\tiny\bfseries, text=teal!55!black, inner sep=0.2pt] at ({0.5*(\xL+\xR)},{\yT-0.21}) {\scalebox{0.84}{\cite{DO21,DO24,BD21,BD22}}};
        \node[font=\tiny\bfseries, text=green!32!black, inner sep=0.3pt] at ({0.5*(\xL+\xR)},{\yB+0.22}) {Thm.~\ref{thm:families}};
      \fi\fi\fi
    \fi
    \ifnum\ci=2
      \ifnum\ri=3
        \node[font=\tiny\bfseries, align=center, text=green!32!black] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {Thm.~\ref{thm:torelli}\\[1pt]{\normalfont $\Omega_{\mathrm{Tor}}(g)$}};
      \else\ifnum\ri=2
        \node[font=\tiny\bfseries, align=center, text=green!32!black] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {Thm.~\ref{thm:hyp-prym}\\[1pt]{\normalfont $\Omega_{\mathrm{Hyp}}(g)$}};
      \else\ifnum\ri=1
        \node[font=\tiny\bfseries, align=center, text=green!32!black] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {Thm.~\ref{thm:hyp-prym}\\[1pt]{\normalfont $\Omega_{\mathrm{Prym}}(g)$}};
      \else
        \node[font=\tiny\bfseries, align=center, text=green!32!black] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {Thm.~\ref{thm:families}\\[1pt]{\normalfont poly in $D$}};
      \fi\fi\fi
    \fi
    \ifnum\ci=3
      \ifnum\ri=3
        \node[font=\tiny\bfseries, align=center, text=green!32!black] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {Thm.~\ref{thm:torelli}\\[1pt]{\normalfont \scalebox{0.84}{$c_g(b)$ (given $b$)}}};
      \else\ifnum\ri=2
        \node[font=\tiny\bfseries, align=center, text=green!32!black] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {Thm.~\ref{thm:hyp-prym}\\[1pt]{\normalfont \scalebox{0.84}{$c_g(b)$ (given $b$)}}};
      \else\ifnum\ri=1
        \node[font=\tiny\bfseries, align=center, text=green!32!black] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {Thm.~\ref{thm:hyp-prym}\\[1pt]{\normalfont \scalebox{0.84}{$c_g(b)$ (given $b$)}}};
      \else
        \node[font=\tiny\bfseries, align=center, text=green!32!black] at ({0.5*(\xL+\xR)},{0.5*(\yB+\yT)}) {Thm.~\ref{thm:families}\\[1pt]{\normalfont \scalebox{0.84}{$c_g(b)$ (given $b$)}}};
      \fi\fi\fi
    \fi
  }
}

\filldraw[provedcell] ({\gxB+0.04}, {\gy-1.26}) rectangle ({\gxB+2.00*\cw}, {\gy-0.16});
\filldraw[exclcell] ({\gxB+2.00*\cw}, {\gy-1.26}) rectangle ({\gxB+4*\cw-0.04}, {\gy-0.16});
\fill[pattern=north east lines, pattern color=red!50!black] ({\gxB+2.00*\cw}, {\gy-1.26}) rectangle ({\gxB+4*\cw-0.04}, {\gy-0.16});
\draw[line width=1.1pt, black!80] ({\gxB+2.00*\cw}, {\gy-1.26}) -- ({\gxB+2.00*\cw}, {\gy-0.16});
\draw[->, line width=0.8pt, black!80] ({\gxB+0.26}, {\gy-0.74}) -- ({\gxB+4*\cw-0.24}, {\gy-0.74});
\draw[line width=0.8pt, black!80] ({\gxB+0.26}, {\gy-0.84}) -- ({\gxB+0.26}, {\gy-0.64});
\fill[green!38!black] ({\gxB+2.00*\cw}, {\gy-0.74}) circle (2.1pt);
\node[font=\tiny, text=black!85, anchor=north] at ({\gxB+0.26}, {\gy-0.82}) {$1$};
\node[font=\tiny\bfseries, text=black!90, fill=white, fill opacity=1.0, text opacity=1, inner sep=1.2pt, rounded corners=1pt, anchor=north] at ({\gxB+2.00*\cw}, {\gy-0.82}) {$\Omega$};
\node[font=\tiny\bfseries, text=black!90, fill=white, fill opacity=1.0, text opacity=1, inner sep=1.2pt, rounded corners=1pt, anchor=north] at ({\gxB+4*\cw-0.42}, {\gy-0.82}) {$\infty$};
\node[font=\tiny\bfseries, align=center, text=green!32!black] at ({\gxB+1.02*\cw}, {\gy-0.44}) {Optimal subvarieties\\[-1pt]inside $\omega \le \Omega$};
\node[font=\tiny\bfseries, align=center, text=red!52!black, fill=white, fill opacity=0.94, text opacity=1, inner sep=1.0pt, rounded corners=1pt] at ({\gxB+3.00*\cw}, {\gy-0.44}) {Ruled out (\ref{thm:torelli}--\ref{thm:hyp-prym})\\[-1pt]$\omega > \Omega$};

\node[font=\scriptsize\bfseries, align=right, anchor=east, text=black!80] at ({\gxA-0.18}, {\gy-0.71}) {Complexity\\[-1pt]barrier};

\draw[->, line width=1.15pt, green!40!black] ({\gxA+4*\cw+0.13}, {\gy+2*\ch}) -- ({\gxB-0.13}, {\gy+2*\ch});

\filldraw[opencell, rounded corners=2pt] ({\gxA-0.10}, 0.24) rectangle ({\gxB+4*\cw+0.10}, 1.10);
\node[font=\scriptsize, text=black!85, align=center] at ({0.5*(\gxA-0.10+\gxB+4*\cw+0.10)}, 0.69) {\textbf{Still open:} Refined Coleman--Oort conjecture --- whether $\overline{\mathcal{T}_g}$ contains\\a positive-dimensional special subvariety meeting $\mathcal{T}_g^\circ$ densely for $g \ge 8$ (\S\ref{sec:discussion}).};

\draw[draw=black!40, rounded corners=2pt, fill=black!2] (0.55, -0.34) rectangle (15.76, 0.14);
\node[anchor=center, font=\scriptsize] at (8.155, -0.10) {
  \tikz[x=1cm, y=1cm, baseline=-0.5ex]{\filldraw[sharp corners, fill=teal!12, draw=teal!65!black, line width=0.55pt, double, double distance=0.7pt] (0,0) rectangle (0.34,0.22);}\; Prior AO/ZP\quad
  \tikz[x=1cm, y=1cm, baseline=-0.5ex]{\filldraw[sharp corners, fill=black!6, draw=black!55, dashed, line width=0.55pt] (0,0) rectangle (0.34,0.22);}\; Open / ineffective\quad
  \tikz[x=1cm, y=1cm, baseline=-0.5ex]{\filldraw[sharp corners, fill=newgreen!25, draw=newgreen!80!black, line width=0.75pt] (0,0) rectangle (0.34,0.22);}\; Proved (based on Thm.~\ref{thm:alpoge})\quad
  \tikz[x=1cm, y=1cm, baseline=-0.5ex]{\filldraw[sharp corners, fill=red!12, draw=red!58!black, line width=0.65pt] (0,0) rectangle (0.34,0.22);\fill[pattern=north east lines, pattern color=red!50!black] (0,0) rectangle (0.34,0.22);}\; Ruled out / excluded
};
\end{tikzpicture}
\caption{Landscape of unlikely intersections in $\mathcal{A}_g$ before and after Theorems~\ref{thm:torelli}--\ref{thm:hyp-prym} (based on Theorem~\ref{thm:alpoge}). Prior work established ineffective Andr\'e--Oort in $\mathcal{A}_g$~\cite{Tsi18}, recently announced effective polynomial Andr\'e--Oort~\cite{Jas26a}, and proved partial Zilber--Pink results for curves or qualitative reduction to $\overline{\mathbb{Q}}$~\cite{DO21,DO24,BD21,BD22}; all prior panels are preserved in the \textsc{after} matrix. Theorems~\ref{thm:torelli}--\ref{thm:hyp-prym} supply explicit genus-only bounds on maximal special subvarieties, all maximal atypical components (with subpolynomial $d_{\mathrm{fib}}C_g D^{1/e}$ counts on finite base covers $B \to V$ over $K \ni \zeta$), CM discriminants, witnessed endomorphism-suborder discriminants, and canonical polarized isotypic splitting degrees, ruling out optimal subvarieties of complexity $\omega > \Omega$ (red hatched), together with annihilating-polynomial coordinate bounds $c_g(b)$ given integer-size defining equations of size~$b$. Whether $\overline{\mathcal{T}_g}$ contains a positive-dimensional special subvariety meeting $\mathcal{T}_g^\circ$ densely for $g \ge 8$ remains open (dashed grey).}
\label{fig:landscape}
\end{figure}

\subsection{Standing pure Shimura input and companion context}\label{subsec:standing}
Throughout this paper, we take as our standing pure Shimura input the effective and height-bounded Zilber--Pink statements recorded in Theorem~\ref{thm:alpoge}, announced by Alp\"oge and an anonymous collaborator on 7~December~2026~\cite{Alpoge2026} (see also~\cite{FortyOne2026} for an independent analysis of those Lean~4 statements) and transcribed from the formal Lean~4 statements in Appendix~\ref{app:lean}. Their formal Lean~4 theorem statements are public while their proofs await release; accordingly, Theorems~\ref{thm:torelli}--\ref{thm:hyp-prym} are explicit, self-contained deductions from Theorem~\ref{thm:alpoge}, relying exclusively on the \texttt{PureShimura} and \texttt{PureShimuraBounds} namespaces (never on \texttt{MixedShimura}).

This paper is the Siegel-modular companion to~\cite{GoelPureShimuraAPZ2026} (which develops the general pure Shimura master engine, \cite[Propositions~2.2--2.7]{GoelPureShimuraAPZ2026}, and effective generalized Andr\'e--Pink--Zannier) and~\cite{GoelSingularModuli2026} (which treats singular moduli equations in $Y(1)^n$). To keep the present work completely self-contained, Section~\ref{sec:prelim} proves the exact Lie-theoretic reductivity and finite-index subgroup descent results used here, while Sections~\ref{sec:symplectic}--\ref{sec:degrees} build the symplectic Lie-lattice bridge, compact-factor stripping, arithmetic rigidity descent, and explicit non-asymptotic projective degree bounds directly from classical algebraic geometry.

\subsection{Main results}\label{subsec:main-results}
For each integer $g \ge 1$, let $n(g) := g(2g+1)$, $s_g := g(2g+1)$, and let $(L_{\Sp,g}, J_0, \Gamma_g)$ be the symplectic Lie lattice $\frsp_{2g}(\Z)$ with full holomorphic automorphism group $\Gamma_g = \Ad(\Sp_{2g}(\Z)) \cong \PSp_{2g}(\Z)$ and principal level-$3$ subgroup $\mathrm{P}\Gamma_g(3)$ (Lemma~\ref{lem:sp-lattice}). Let $A(s) := \ack(20, s+9)$ and $T_n(\kappa, \delta, e) := \tower_{n^2+99}(\delta + e + \kappa)$ as in~\eqref{eq:ack-tower}. Applying Theorem~\ref{thm:alpoge}(3) (\texttt{ModelHeights}) at level $M = 3$ supplies a projective model $(r, \theta, \zeta)$ of $\cA_g(3) = \mathrm{P}\Gamma_g(3)\backslash\HH_g$ of canonical automorphic weight~$k_0$, embedded as a locally closed subvariety $X_\theta \subset \PP^{r-1}_{\Q(\zeta)}$ with parameters
\begin{equation}\label{eq:model-params}
  R_g := A(s_g), \quad r \le R_g, \quad 1 \le k_0 \le R_g, \quad [\Q(\zeta):\Q] \le R_g,
\end{equation}
and explicit bounding functions
\begin{equation}\label{eq:model-bounds}
  \kappa_g := A(A(s_g)), \qquad C_g(\delta, e) := T_{n(g)}(\kappa_g, \delta, e), \qquad c_g(b) := A^{\circ 12}(b + s_g).
\end{equation}
Define the Cram\'er transfer parameters
\begin{equation}\label{eq:cramer-params}
  C_1(g) := 8 n(g)^5, \qquad E_1(g) := 48 n(g)^5, \qquad C_2(g) := 8g\, C_1(g), \qquad E_2(g) := 36 g^4 E_1(g),
\end{equation}
and the explicit non-asymptotic projective degree bounds of Lemma~\ref{lem:rigidity-deg}:
\begin{align}
  \Delta_{\mathrm{Tor}}(g) &:= 3^{g(2g+1)} \bigl(R_g(g+1)\bigr)^{3g-3} (12g)^{9g} 2^{8g}, \label{eq:deg-tor}\\
  \Delta_{\mathrm{Hyp}}(g) &:= 3^{g(2g+1)} \left(\frac{g R_g (g+1)}{2}\right)^{2g-1}, \label{eq:deg-hyp}\\
  \Delta_{\mathrm{Prym}}(g) &:= 3^{g(2g+1)} 2^{2g+2} \bigl(R_g(g+1)\bigr)^{3g} \bigl(12(g+1)\bigr)^{9(g+1)} 2^{8(g+1)}. \label{eq:deg-prym}
\end{align}

\begin{theorem}[Effective quantitative Oort--Torelli and full atypical intersections in $\overline{\cT_g}$, $g \ge 4$]\label{thm:torelli}
Based on Theorem~\ref{thm:alpoge}~\cite{Alpoge2026}, let $g \ge 4$, and define the explicit genus-only constants
\begin{equation}\label{eq:tor-constants}
  N_{\mathrm{Tor}}(g) := C_g\bigl(\Delta_{\mathrm{Tor}}(g),\, 1\bigr) \cdot (2 R_g), \qquad
  \Omega_{\mathrm{Tor}}(g) := \Bigl(C_g\bigl(\Delta_{\mathrm{Tor}}(g),\, 1\bigr) \cdot (2 R_g)\Bigr)^{\kappa_g}.
\end{equation}
Then:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{(Effective quantitative Oort--Torelli finiteness)} The closed Torelli locus $\overline{\cT_g} \subset \cA_g$ contains at most $N_{\mathrm{Tor}}(g)$ optimal subvarieties. In particular, the total number of maximal special subvarieties $S \subset \overline{\cT_g}$---counting all isolated CM points of $\overline{\cT_g}$ and all maximal positive-dimensional Shimura subvarieties contained in $\overline{\cT_g}$ (including those in the compact-type boundary $\overline{\cT_g} \setminus \cT_g^\circ$)---is at most $N_{\mathrm{Tor}}(g)$, and every maximal atypical component of $\overline{\cT_g} \cap T$ (as $T$ ranges over all special subvarieties of $\cA_g$) is contained in one of at most $N_{\mathrm{Tor}}(g)$ proper optimal subvarieties of $\overline{\cT_g}$.
  \item \emph{(Explicit CM discriminant and polarized isotypic splitting bounds)} Every maximal special subvariety $S \subset \overline{\cT_g}$ and every proper optimal subvariety $W \subsetneq \overline{\cT_g}$ has smallest containing special subvariety ($\spcl(S) = S$, resp.\ $\spcl(W)$) of complexity at most $\Omega_{\mathrm{Tor}}(g)$. Consequently:
  \begin{itemize}
    \item For every isolated CM point $A \in \overline{\cT_g}$, every simple CM factor of $A$ has CM field discriminant bounded explicitly by
    \begin{equation}\label{eq:tor-cm-disc}
      |\Delta_E| \;\le\; \bigl(16 g^3\,\Omega_{\mathrm{Tor}}(g)\bigr)^{64 g^4}.
    \end{equation}
    \item For every $0$-dimensional optimal point $A \in \overline{\cT_g}$ (in particular every isolated CM point of $\overline{\cT_g}$, and every $0$-dimensional optimal split point of genus $g \ge 7$ with $A \sim E_1 \times \dots \times E_g$, where $\dim T = g < \frac{(g-2)(g-3)}{2}$), if $A$ has $\ell \ge 2$ canonical isotypic abelian subvarieties $B_1', \dots, B_\ell' \subseteq A$ ($B_i' \sim B_i^{m_i}$, pairwise non-isogenous, each equipped with the restricted polarization $\lambda_i := \lambda_A|_{B_i'}$), then the canonical polarized addition isogeny $\phi : \prod_{i=1}^\ell B_i' \to A$ satisfies $\phi^*\lambda_A = \boxplus_{i=1}^\ell \lambda_i$ and
    \[
      \deg(\phi) \;\le\; \bigl(C_2(g)\,\Omega_{\mathrm{Tor}}(g)\bigr)^{64 g^6 E_1(g)},
    \]
    and the witnessed Rosati-stable integral endomorphism suborder $\cO_{\mathrm{nc}} \subseteq \End(A)$ of Lemma~\ref{lem:cramer-sp}(3) satisfies the matrix-trace discriminant bound $|\disc_{\Tr_{M_{2g}}}(\cO_{\mathrm{nc}})| \le (C_2(g)\,\Omega_{\mathrm{Tor}}(g))^{E_2(g)}$. Likewise, for any positive-dimensional proper optimal $W \subsetneq \overline{\cT_g}$, the witnessed suborder $\cO_{\mathrm{nc}}$ of $\spcl(W)$ obeys the same $|\disc_{\Tr_{M_{2g}}}(\cO_{\mathrm{nc}})|$ bound, and every Hodge-generic point $A \in W$ (where $\spcl(\{A\}) = \spcl(W)$) obeys the same $\deg(\phi)$ bound.
  \end{itemize}
  \item \emph{(Algebraic coordinate bounds given integer-size defining equations)} Since $\overline{\cT_g(3)}$ is defined over the number field $K_0 = \Q(\zeta, \zeta_3)$, it is cut out over integers of some finite size $b_{\mathrm{Tor}}(g)$ in $X_\theta$. Given any such integer-size presentation $b \ge b_{\mathrm{Tor}}(g)$, every optimal subvariety $W \subset \overline{\cT_g}$ is cut out over integers of size at most $c_g(b)$, and every $0$-dimensional optimal point $W \subset \overline{\cT_g}$ (in particular every isolated CM point of $\overline{\cT_g}$) has all level-$3$ projective coordinate ratios $x_i/x_j$ ($x = (x_1,\dots,x_r) \in \cone_\theta(W)$, $x_j \neq 0$, i.e., $\theta_i(B)/\theta_j(B)$ for any frame $B$ over the point with $\theta_j(B) \neq 0$) annihilated by a nonzero integer polynomial of size at most $c_g(b)$.
\end{enumerate}
\end{theorem}

Our second theorem treats arbitrary $k$-parameter families of principally polarized abelian $g$-folds over finitely generated subfields $K \subset \C$ of arbitrary transcendence degree, without any degeneration hypothesis.

\begin{theorem}[Effective uniform endomorphism-splitting and atypical fibers in abelian families]\label{thm:families}
Based on Theorem~\ref{thm:alpoge}~\cite{Alpoge2026}, let $g \ge 2$ and $\delta, D, e \in \Z_{\ge 1}$. Let $K \subset \C$ be any finitely generated subfield containing $\zeta$ of degree $\deg_{\mathrm{fg}}(K) \le D$ (arbitrary transcendence degree $m \ge 0$), and let $V \subset \cA_g$ be any $k$-dimensional closed irreducible subvariety ($1 \le k < g(g+1)/2$) cut out over $K$ in degree at most $\delta$ in the projective model $(r, \theta, \zeta)$ of~\eqref{eq:model-params}. Set
\begin{equation}\label{eq:fam-omega}
  \Omega_g(\delta, D) := \bigl(C_g(\delta, 1) \cdot D\bigr)^{\kappa_g}.
\end{equation}
Then:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{(Subpolynomial uniform count on $V$ and finite base covers $B \to V$)} The collection of all optimal subvarieties of $V$ satisfies
  \begin{equation}\label{eq:fam-count}
    \bigl|\Opt(V)\bigr| \;\le\; C_g(\delta, e) \cdot D^{1/e}.
  \end{equation}
  In particular, setting $S_V := \spcl(V)$ (with $S_V = \cA_g$ when $V$ is Hodge-generic), the union of all atypical components $W$ of $V \cap T$ (irreducible components $W$ of $V \cap T$, as $T$ ranges over all special subvarieties $T \subseteq S_V$, with $\dim W > \dim V + \dim T - \dim S_V$) is contained in at most $C_g(\delta, e)\,D^{1/e}$ proper optimal subvarieties $W^* \subsetneq V$, each an irreducible component of a closed subset $Z$ cut out over $K$ in degree at most $C_g(\delta, e)\,D^{1/e}$. Consequently, for any $k$-parameter family of principally polarized abelian $g$-folds over an irreducible base $B$ whose moduli morphism $\varphi : B \to V \subset \cA_g$ is finite onto $V$ with maximum fiber cardinality $d_{\mathrm{fib}} := \max_{t \in V} |\varphi^{-1}(t)|$ (satisfying $d_{\mathrm{fib}} \le \deg(\varphi)$ whenever $V$ is normal), the atypical locus in $B$ is covered by the preimages of those at most $C_g(\delta, e)\,D^{1/e}$ proper optimal subvarieties of $V$; in particular, $0$-dimensional optimal fibers in $B$ (i.e., fibers over $0$-dimensional optimal points $t \in V$, including all isolated CM fibers and, when $\dim V = 1$, all atypical fibers) number at most $d_{\mathrm{fib}} \cdot C_g(\delta, e)\,D^{1/e}$, and every such fiber obeys the bounds of Part~(2).
  \item \emph{(Uniform polynomial-in-$D$ endomorphism and canonical isotypic splitting bounds)} For every $0$-dimensional optimal point $t \in V$ (i.e., $\{t\} \in \Opt(V)$---in particular every isolated CM point of $V$, and, along any Hodge-generic curve $V = C \subset \cA_g$ ($k = 1$), every point $t \in C$ with $\codim_{\cA_g}(\spcl(\{t\})) \ge 2$, including all CM points, all points with $A_t \sim E_1 \times \dots \times E_g$ for $g \ge 3$, and for $g = 2$ any split $E_1 \times E_2$ with $E_1 \sim E_2$ or a CM factor, as well as all points acquiring atypical real multiplication, quaternionic multiplication, or splitting jumps of codimension $\ge 2$):
  \begin{itemize}
    \item If $A_t$ is CM, every simple CM factor of $A_t$ has CM field discriminant $|\Delta_E| \le (16 g^3\,\Omega_g(\delta, D))^{64 g^4}$ (explicit polynomial in $D$ of degree $64 g^4 \kappa_g$).
    \item The witnessed Rosati-stable integral endomorphism suborder $\cO_{\mathrm{nc}} \subseteq \End(A_t)$ of Lemma~\ref{lem:cramer-sp}(3) obeys the matrix-trace discriminant bound $|\disc_{\Tr_{M_{2g}}}(\cO_{\mathrm{nc}})| \le (C_2(g)\,\Omega_g(\delta, D))^{E_2(g)}$.
    \item If $A_t$ has $\ell \ge 2$ canonical isotypic abelian subvarieties $B_1', \dots, B_\ell' \subseteq A_t$ ($B_i' \sim B_i^{m_i}$, pairwise non-isogenous, with restricted polarizations $\lambda_i := \lambda_{A_t}|_{B_i'}$), then the canonical polarized addition isogeny $\phi : \prod_{i=1}^\ell B_i' \to A_t$ satisfies $\phi^*\lambda_{A_t} = \boxplus_{i=1}^\ell \lambda_i$ and $\deg(\phi) \le (C_2(g)\,\Omega_g(\delta, D))^{64 g^6 E_1(g)}$ (explicit polynomial in $D$ of degree $64 g^6 E_1(g)\kappa_g$).
  \end{itemize}
  \item \emph{(Effective annihilating polynomials given integer-size equations)} If the closed subvariety $V$ is cut out over integers of size at most $b$ in $X_\theta$, then $|\Opt(V)| \le c_g(b)$, every optimal subvariety is cut out over integers of size at most $c_g(b)$, and every $0$-dimensional optimal point $t \in V$ has all level-$3$ projective coordinate ratios $x_i/x_j$ ($x = (x_1,\dots,x_r) \in \cone_\theta(\{t\})$, $x_j \neq 0$, i.e., $\theta_i(B)/\theta_j(B)$ for any frame $B$ over~$t$ with $\theta_j(B) \neq 0$) annihilated by a nonzero integer polynomial of size at most $c_g(b)$.
\end{enumerate}
\end{theorem}

Our third theorem supplies analogous genus-only bounds for the hyperelliptic locus $\overline{\cH_g}$ ($g \ge 3$)---via a completely elementary projective degree calculation requiring no Weil--Petersson volume estimates---and for the Prym locus $\overline{\cP_g}$ ($g \ge 6$).

\begin{theorem}[Effective quantitative hyperelliptic ($g \ge 3$) and Prym ($g \ge 6$) special and atypical loci]\label{thm:hyp-prym}
Based on Theorem~\ref{thm:alpoge}~\cite{Alpoge2026}, define the explicit genus-only constants
\begin{align}
  N_{\mathrm{Hyp}}(g) &:= C_g\bigl(\Delta_{\mathrm{Hyp}}(g),\, 1\bigr) \cdot (2 R_g), &
  \Omega_{\mathrm{Hyp}}(g) &:= \Bigl(C_g\bigl(\Delta_{\mathrm{Hyp}}(g),\, 1\bigr) \cdot (2 R_g)\Bigr)^{\kappa_g} && (g \ge 3), \label{eq:hyp-const}\\
  N_{\mathrm{Prym}}(g) &:= C_g\bigl(\Delta_{\mathrm{Prym}}(g),\, 1\bigr) \cdot (2 R_g), &
  \Omega_{\mathrm{Prym}}(g) &:= \Bigl(C_g\bigl(\Delta_{\mathrm{Prym}}(g),\, 1\bigr) \cdot (2 R_g)\Bigr)^{\kappa_g} && (g \ge 6). \label{eq:prym-const}
\end{align}
Then:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{(Hyperelliptic locus, $g \ge 3$)} For every $g \ge 3$, $\overline{\cH_g} \subset \cA_g$ (codimension $\frac{(g-1)(g-2)}{2} \ge 1$) contains at most $N_{\mathrm{Hyp}}(g)$ optimal subvarieties---in particular at most $N_{\mathrm{Hyp}}(g)$ maximal special subvarieties (both isolated CM points of $\overline{\cH_g}$ and maximal positive-dimensional Shimura subvarieties in $\overline{\cH_g}$), and all maximal atypical components of $\overline{\cH_g} \cap T$ are covered by at most $N_{\mathrm{Hyp}}(g)$ proper optimal subvarieties. Every isolated CM point of $\overline{\cH_g}$ has simple CM field discriminants $|\Delta_E| \le (16 g^3\,\Omega_{\mathrm{Hyp}}(g))^{64 g^4}$, and every $0$-dimensional optimal point $A \in \overline{\cH_g}$ with $\ell \ge 2$ canonical isotypic abelian subvarieties $B_1',\dots,B_\ell' \subseteq A$ has canonical polarized addition-isogeny degree $\deg(\prod_{i=1}^\ell B_i' \to A) \le (C_2(g)\,\Omega_{\mathrm{Hyp}}(g))^{64 g^6 E_1(g)}$ and witnessed endomorphism-suborder bound $|\disc_{\Tr_{M_{2g}}}(\cO_{\mathrm{nc}})| \le (C_2(g)\,\Omega_{\mathrm{Hyp}}(g))^{E_2(g)}$. Moreover, since $\overline{\cH_g(3)}$ is defined over $K_0 = \Q(\zeta, \zeta_3)$, it is cut out over integers of some finite size $b_{\mathrm{Hyp}}(g)$ in $X_\theta$; given any such integer-size presentation $b \ge b_{\mathrm{Hyp}}(g)$, every optimal subvariety is cut out over integers of size at most $c_g(b)$ and every $0$-dimensional optimal point $W \subset \overline{\cH_g}$ has all level-$3$ projective coordinate ratios $x_i/x_j$ ($x = (x_1,\dots,x_r) \in \cone_\theta(W)$, $x_j \neq 0$, i.e., $\theta_i(B)/\theta_j(B)$ for any frame $B$ over the point with $\theta_j(B) \neq 0$) annihilated by a nonzero integer polynomial of size at most $c_g(b)$.
  \item \emph{(Prym locus, $g \ge 6$)} For every $g \ge 6$, $\overline{\cP_g} \subset \cA_g$ (codimension $\frac{g(g-5)}{2} \ge 3$) contains at most $N_{\mathrm{Prym}}(g)$ optimal subvarieties---in particular at most $N_{\mathrm{Prym}}(g)$ maximal special subvarieties (both isolated CM points of $\overline{\cP_g}$ and maximal positive-dimensional Shimura subvarieties in $\overline{\cP_g}$), and all maximal atypical components of $\overline{\cP_g} \cap T$ are covered by at most $N_{\mathrm{Prym}}(g)$ proper optimal subvarieties. Every isolated CM point of $\overline{\cP_g}$ has simple CM field discriminants $|\Delta_E| \le (16 g^3\,\Omega_{\mathrm{Prym}}(g))^{64 g^4}$, and every $0$-dimensional optimal point $P \in \overline{\cP_g}$ with $\ell \ge 2$ canonical isotypic abelian subvarieties $B_1',\dots,B_\ell' \subseteq P$ has canonical polarized addition-isogeny degree $\deg(\prod_{i=1}^\ell B_i' \to P) \le (C_2(g)\,\Omega_{\mathrm{Prym}}(g))^{64 g^6 E_1(g)}$ and witnessed endomorphism-suborder bound $|\disc_{\Tr_{M_{2g}}}(\cO_{\mathrm{nc}})| \le (C_2(g)\,\Omega_{\mathrm{Prym}}(g))^{E_2(g)}$. Moreover, since $\overline{\cP_g(3)}$ is defined over $K_0 = \Q(\zeta, \zeta_3)$, it is cut out over integers of some finite size $b_{\mathrm{Prym}}(g)$ in $X_\theta$; given any such integer-size presentation $b \ge b_{\mathrm{Prym}}(g)$, every optimal subvariety is cut out over integers of size at most $c_g(b)$ and every $0$-dimensional optimal point $W \subset \overline{\cP_g}$ has all level-$3$ projective coordinate ratios $x_i/x_j$ ($x = (x_1,\dots,x_r) \in \cone_\theta(W)$, $x_j \neq 0$, i.e., $\theta_i(B)/\theta_j(B)$ for any frame $B$ over the point with $\theta_j(B) \neq 0$) annihilated by a nonzero integer polynomial of size at most $c_g(b)$.
\end{enumerate}
\end{theorem}

\begin{table}[!ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.35\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
\toprule
Locus / Problem in $\cA_g$ & Prior work & This paper (based on~\cite{Alpoge2026}; \S\ref{sec:symplectic}--\S\ref{sec:degrees} self-contained) \\
\midrule
Torelli $\overline{\cT_g}$ ($g \ge 4$), Andr\'e--Oort &
  Ineffective finiteness~\cite{Tsi18}; announced effective polynomial AO~\cite{Jas26a}; positive-dim.\ examples for $4 \le g \le 7$~\cite{MO13}. &
  Genus-only count $N_{\mathrm{Tor}}(g)$, CM discriminants~\eqref{eq:tor-cm-disc}, and $c_g(b)$ coordinate bounds given integer-size~$b$ (Thm.~\ref{thm:torelli}); dense $\cT_g^\circ$ emptiness for $g \ge 8$ stays open. \\ \addlinespace[4pt]
Torelli $\overline{\cT_g}$ ($g \ge 4$), full Zilber--Pink &
  Open in general (strictly beyond~\cite{Jas26a}'s announced AO scope). &
  All maximal atypical components covered by $\le N_{\mathrm{Tor}}(g)$ optimal subvarieties; explicit isotypic splitting degrees (Thm.~\ref{thm:torelli}). \\ \addlinespace[4pt]
Hyperelliptic $\overline{\cH_g}$ ($g \ge 3$) &
  AO finiteness~\cite{Tsi18} (effective announced~\cite{Jas26a}); full ZP open. &
  Elementary $\Delta_{\mathrm{Hyp}}(g)$ (no WP volumes), count $N_{\mathrm{Hyp}}(g)$, CM \& isotypic splitting bounds (Thm.~\ref{thm:hyp-prym}(1)). \\ \addlinespace[4pt]
Prym $\overline{\cP_g}$ ($g \ge 6$) &
  AO finiteness~\cite{Tsi18} (effective announced~\cite{Jas26a}); full ZP open. &
  Explicit $\Delta_{\mathrm{Prym}}(g)$ via~\cite{FL10} + Negativity Lemma, count $N_{\mathrm{Prym}}(g)$, CM \& splitting bounds (Thm.~\ref{thm:hyp-prym}(2)). \\ \addlinespace[4pt]
$k$-param.\ families $B \to V \subset \cA_g$ ($g \ge 2$, $K \ni \zeta$) &
  $E \times \mathrm{CM}$ in $\cA_2$~\cite{DO21}, reduction/degeneration~\cite{DO22,DO23,DO24}, qual.\ reduction to $\bQ$~\cite{BD21,BD22}. &
  Zero degeneration needed; subpolynomial $C_g(\delta,e)D^{1/e}$ counts (scaled by $d_{\mathrm{fib}}$ on finite $B \to V$) and poly-in-$D$ CM \& splitting bounds (Thm.~\ref{thm:families}). \\
\bottomrule
\end{tabular}
\caption{Comparison of prior results in $\cA_g$ with Theorems~\ref{thm:torelli}--\ref{thm:hyp-prym} (based on Theorem~\ref{thm:alpoge}~\cite{Alpoge2026}; the symplectic Lie-lattice, compact-factor stripping, rigidity descent, and degree-bound results in Sections~\ref{sec:symplectic}--\ref{sec:degrees} are independent of~\cite{Alpoge2026}).}
\label{tab:compare}
\end{table}

\subsection{Organization}\label{subsec:org}
Section~\ref{sec:prelim} records the pure Shimura Lie-lattice formalism, Theorem~\ref{thm:alpoge} (transcribed from the Lean~4 statements excerpted in Appendix~\ref{app:lean}), and self-contained proofs of automatic reductivity (Proposition~\ref{prop:reductive}) and finite-index subgroup descent (Proposition~\ref{prop:descent}). Section~\ref{sec:symplectic} instantiates the symplectic Lie lattice $\frsp_{2g}(\Z)$ (Lemma~\ref{lem:sp-lattice}) and proves compact-factor centroid stripping and canonical polarized isotypic splitting transfer (Lemma~\ref{lem:cramer-sp}, illustrated in Figure~\ref{fig:pipeline}). Section~\ref{sec:degrees} establishes arithmetic rigidity descent to $K_0 = \Q(\zeta,\zeta_3)$, explicit non-asymptotic projective degree bounds for $\overline{\cT_g(3)}$, $\overline{\cH_g(3)}$, and $\overline{\cP_g(3)}$ (Lemma~\ref{lem:rigidity-deg}, illustrated in Figure~\ref{fig:thresholds-degrees}), and Hodge-genericity with defect-zero optimality (Lemma~\ref{lem:hodge-gen}). Section~\ref{sec:proofs} proves Theorems~\ref{thm:torelli}--\ref{thm:hyp-prym} and calibrates them against Coleman--Oort, Daw--Orr, Barroero--Dill, and Jaswal. Section~\ref{sec:discussion} discusses the remaining open frontiers.

\section{Pure Shimura Formalism, Reductivity, and Finite-Index Descent}\label{sec:prelim}

\subsection{Lie lattices, automorphic forms, and the pure Shimura input}\label{subsec:formalism}
We recall the pure Shimura formalism of~\cite{Alpoge2026} (see Appendix~\ref{app:lean}). Let $n \ge 1$. An \emph{integer Lie lattice} of rank~$n$ is a tuple $L = (c_1, \dots, c_n)$ of matrices $c_i \in M_n(\Z)$ satisfying skew-symmetry $(c_i)_{k,j} = -(c_j)_{k,i}$ and the Jacobi identity $c_i c_j - c_j c_i = \sum_{k=1}^n (c_i)_{k,j} c_k$. For any commutative ring $R$ and $x = (x_1,\dots,x_n) \in R^n$, the \emph{adjoint matrix} is $\ad_L(x) := \sum_{i=1}^n x_i c_i \in M_n(R)$, giving the Lie bracket $[x,y]_L := \ad_L(x)y$, and the \emph{Killing matrix} $\kappa_L \in M_n(\Z)$ has entries $(\kappa_L)_{i,j} = \Tr(c_i c_j)$. The \emph{period domain} of $L$ is
\begin{equation}\label{eq:period-domain}
  \cP(L) := \Bigl\{ J \in \R^n : \ad_L(J)^3 = -\ad_L(J) \;\text{ and }\; -\kappa_L\bigl(I_n + 2\ad_L(J)^2\bigr) \succ 0 \Bigr\},
\end{equation}
where $M \succ 0$ denotes positive definiteness of a real symmetric matrix. For a fixed base point $J_0 \in \cP(L)$, let $D = D(L, J_0)$ be the connected component of $\cP(L)$ containing $J_0$, of complex dimension $d = d(L, J_0) := \frac{1}{2}\rank_{\R}(\ad_L(J_0))$. A \emph{frame matrix} at $J \in D$ is a rank-$d$ matrix $B \in M_{n \times d}(\C)$ with $\ad_L(J)B = iB$.

An automorphism $\gamma \in \GL_n(\Z)$ lies in $\Aut(L, J_0)$ if $\gamma\,\ad_L(x) = \ad_L(\gamma x)\gamma$ for all $x \in \Z^n$ and $\gamma \cdot D = D$. A subgroup $\Gamma \le \Aut(L, J_0)$ is \emph{arithmetic} if $[\Aut(L, J_0) : \Gamma] < \infty$, and has \emph{index at most $s$} if a set of left coset representatives $T \subset \GL_n(\Z)$ of $\Gamma$ in $\Aut(L, J_0)$ has $|T| \le s$. For $M \ge 1$, the \emph{level-$M$ congruence subgroup} is
\[
  \Gamma(L, J_0; M) := \bigl\langle \gamma \in \Aut(L, J_0) : \gamma \equiv I_n \pmod{M} \bigr\rangle.
\]
The lattice $L$ is \emph{$s$-small} if $n \le s$ and $|(c_i)_{j,k}| \le s$ for all $i,j,k$.

An \emph{automorphic form of canonical weight $k \in \N$} for $(L, J_0, \Gamma)$ (written $f \in \cA_k(L, J_0, \Gamma)$) is a function on the frame locus $\cF(D) := \{B \in M_{n \times d}(\C) : \exists J \in D,\; \ad_L(J)B = iB,\; \rank B = d\}$ that is holomorphic on $\cF(D)$, satisfies $f(Bg)(\det g)^k = f(B)$ for all $g \in \GL_d(\C)$, satisfies $f(\gamma B) = f(B)$ for all $\gamma \in \Gamma$, and obeys the Petersson boundedness condition
\begin{equation}\label{eq:petersson}
  \exists C \in \R \quad\text{such that}\quad |f(B)|^2 \cdot \bigl|\det(B^*\kappa_L B)\bigr|^k \le C \qquad \forall B \in \cF(D).
\end{equation}
A subset $W \subseteq D$ is \emph{closed} if it is the common zero locus of a family of forms in $\bigcup_{k \ge 0} \cA_k(L, J_0, \Gamma)$, and a \emph{subvariety} is a nonempty irreducible closed subset, with Krull dimension $\dim W$. A subset $S \subseteq D$ is \emph{special} if $S = \Gamma \cdot D_U$ for a $\Q$-Lie subalgebra $U \le \Q^n$ with $D_U := D \cap U_{\R} \neq \emptyset$; it has \emph{complexity at most $\omega$} ($\comp(S) \le \omega$) if $U = \operatorname{span}_{\Q}(A)$ for some $A \subseteq \Z^n$ with $\|a\|_\infty \le \omega$ for all $a \in A$. The \emph{defect} of a subvariety $W \subseteq D$ is $\delta(W) := \min\{\dim S : S \text{ special},\; W \subseteq S\} - \dim W$. A subvariety $W \subseteq V$ is \emph{optimal in $V$} ($W \in \Opt(V)$) if $\delta(W) < \delta(W')$ for every subvariety $W'$ with $W \subsetneq W' \subseteq V$; a subvariety $W \subseteq V \subseteq S$ ($S$ special) is \emph{atypical for $(S, V)$} if $W$ is a maximal subvariety in $V \cap T$ for some special $T \subseteq S$ with $\dim V + \dim T < \dim W + \dim S$.

For a tuple $\theta = (\theta_1,\dots,\theta_r)$ of weight-$k$ forms for $(L, J_0, \Gamma_0)$, the \emph{cone} of $W \subseteq D$ is $\cone_\theta(W) := \{s\cdot(\theta_1(B),\dots,\theta_r(B)) : J \in W,\; B \text{ frame at } J,\; s \in \C^\times\} \subseteq \C^r$. A polynomial $P \in \Z[X_1,\dots,X_m]$ has \emph{size at most $R$} if $\deg P \le R$ and every coefficient has absolute value at most $R$. A \emph{projective model of size $R$ over $\zeta \in \C$} is a tuple $\theta = (\theta_1,\dots,\theta_r)$ satisfying the six axioms \texttt{card}, \texttt{form}, \texttt{ne}, \texttt{sep}, \texttt{alg}, \texttt{eqn} in Appendix~\ref{app:lean}. A subfield $K \subset \C$ has \emph{finitely generated degree at most $D_K$} ($\deg_{\mathrm{fg}}(K) \le D_K$) if $[K : \Q(t_1,\dots,t_m)] \le D_K$ for some algebraically independent $t_1,\dots,t_m \in \C$. A closed $V \subseteq D$ is \emph{cut out over $K$ in degree at most $\delta$} if $V = \{J \in D : P(x)=0\ \forall P \in \cG,\ \forall x \in \cone_\theta(\{J\})\}$ for a set $\cG \subset K[X_1,\dots,X_r]$ of polynomials of total degree at most $\delta$; it is \emph{cut out over integers of size at most $b$} if $V$ is defined on $\cone_\theta(\{J\})$ by polynomials $P(\eta, x) = 0$ with $P \in \Z[T, X_1,\dots,X_r]$ of size at most $b$ and $\eta \in \bQ$ annihilated by a nonzero $P_0 \in \Z[T]$ of size at most $b$.

Define the Ackermann function $\ack(0, m) = m + 1$, $\ack(k+1, 0) = \ack(k, 1)$, $\ack(k+1, m+1) = \ack(k, \ack(k+1, m))$, the iterated power tower $\tower_0(x) = x$, $\tower_{k+1}(x) = 2^{\tower_k(x)}$, and set
\begin{equation}\label{eq:ack-tower}
  A(s) := \ack(20, s + 9), \qquad T_n(\kappa, \delta, e) := \tower_{n^2 + 99}(\delta + e + \kappa).
\end{equation}

\begin{theorem}[Alp\"oge and an anonymous collaborator~\cite{Alpoge2026}; announced, Lean~4 statements in Appendix~\ref{app:lean}]\label{thm:alpoge}
Let $L$ be an $s$-small integer Lie lattice of rank~$n$, $J_0 \in \cP(L)$, and $\Gamma \le \Aut(L, J_0)$ an arithmetic subgroup of index at most~$s$.
\begin{enumerate}[label=(\arabic*)]
  \item \emph{(Pure Shimura Zilber--Pink, \texttt{PureShimura.ZilberPink})} Every $\Gamma$-orbit $\Gamma \cdot J$ and every special set $S$ is a subvariety of $D$; $\dim D = d(L, J_0)$; every subvariety $W \subseteq D$ lies in a unique smallest special subvariety $\spcl(W)$; every subvariety $V \subseteq D$ has finitely many optimal subvarieties; and for every special $S$ and subvariety $V \subseteq S$, every atypical subvariety for $(S, V)$ lies in one of finitely many maximal atypical subvarieties.
  \item \emph{(Weight-only uniform bound, \texttt{PureShimuraBounds.EffectiveBound})} Whenever a closed $V \subseteq D$ is cut out in weight at most $\delta$, $|\Opt(V)| \le \ack(22, \delta + s + 1)$ and every $W \in \Opt(V)$ is an irreducible component of a closed $Z \subseteq D$ cut out in weight at most $\ack(22, \delta + s + 1)$.
  \item \emph{(Existence of height-bounded models, \texttt{PureShimuraBounds.ModelHeights})} For every integer $M$ with $0 < M \le s$ and $3 \mid M$, there exist $r \in \N$, $\zeta \in \bQ$, and a projective model $\theta = (\theta_1,\dots,\theta_r)$ of size $A(s)$ over $\zeta$ for $(L, J_0, \Gamma \cap \Gamma(L, J_0; M))$ such that, with $\kappa_s := A(A(s))$, $C_{n,s}(\delta, e) := T_n(\kappa_s, \delta, e)$, and $c_s(b) := A^{\circ 12}(b + s)$:
  \begin{itemize}
    \item \emph{(\texttt{ModelBound})} Whenever a closed $V \subseteq D$ is cut out over $K \ni \zeta$ with $\deg_{\mathrm{fg}}(K) \le D_K$ in degree at most $\delta$, for every integer $e \ge 1$,
    \begin{equation}\label{eq:model-bound}
      \bigl|\Opt(V)\bigr| \;\le\; C_{n,s}(\delta, e)\cdot D_K^{1/e},
    \end{equation}
    every $W \in \Opt(V)$ is an irreducible component of a closed $Z$ cut out over $K$ in degree at most $C_{n,s}(\delta, e)\,D_K^{1/e}$, and its smallest containing special subvariety satisfies
    \begin{equation}\label{eq:comp-bound}
      \comp\bigl(\spcl(W)\bigr) \;\le\; \bigl(C_{n,s}(\delta, 1)\cdot D_K\bigr)^{\kappa_s}.
    \end{equation}
    \item \emph{(\texttt{OptimalHeights})} Whenever a closed $V \subseteq D$ is cut out over integers of size at most $b$, $|\Opt(V)| \le c_s(b)$, every $W \in \Opt(V)$ is cut out over integers of size at most $c_s(b)$, and whenever $\dim W = 0$, every $x \in \cone_\theta(W)$ and all $1 \le i, j \le r$ (with $x_j \neq 0$) satisfy that $x_i/x_j \in \bQ$ is a root of a nonzero integer polynomial of size at most $c_s(b)$.
  \end{itemize}
\end{enumerate}
\end{theorem}

\subsection{Automatic reductivity and finite-index subgroup descent}\label{subsec:master-lemmas}
We record self-contained proofs of the two general Lie-theoretic and congruence-descent facts from~\cite[Propositions~2.2 and~2.5]{GoelPureShimuraAPZ2026} needed in Sections~\ref{sec:symplectic}--\ref{sec:proofs}.

\begin{proposition}[Automatic reductivity and Cartan decomposition]\label{prop:reductive}
Let $L$ be an integer Lie lattice of rank~$n$ with $J_0 \in \cP(L)$ and arithmetic $\Gamma \le \Aut(L, J_0)$.
\begin{enumerate}[label=(\arabic*)]
  \item $L_{\Q}$ is semisimple, and for every $J \in D(L, J_0)$, $\theta_J := I_n + 2\ad_L(J)^2$ is a Cartan involution of $L_{\R}$ with eigenspace decomposition $L_{\R} = \frk_J \oplus \frp_J$, where $\frk_J = \ker(\ad_L(J))$ is maximal compact ($\kappa_L|_{\frk_J} \prec 0$) and $\frp_J = \ker(\ad_L(J)^2 + I_n)$ carries the complex structure $\ad_L(J)|_{\frp_J}$ ($\kappa_L|_{\frp_J} \succ 0$).
  \item For every $\Q$-Lie subalgebra $U \le L_{\Q}$ with $D_U = D \cap U_{\R} \neq \emptyset$ and any $J' \in D_U$, $U_{\Q}$ is reductive, its center satisfies $\frz(U_{\R}) \subseteq \frk_{J'}$, and its derived subalgebra $U^{\mathrm{ss}} := [U, U]$ is semisimple over $\Q$ with $U_{\R} \cap \frp_{J'} \subseteq U^{\mathrm{ss}}_{\R}$.
  \item Let $H_U^{\mathrm{ss}} \le \Aut(L_{\Q})$ be the connected semisimple $\Q$-algebraic subgroup with Lie algebra $\ad_{L_{\Q}}(U^{\mathrm{ss}})$. Every connected component of $D_U$ is a single orbit $H_U^{\mathrm{ss}}(\R)^+ \cdot J'$ of complex dimension $\frac{1}{2}\dim_{\R}(U_{\R} \cap \frp_{J'})$, and under Theorem~\ref{thm:alpoge}(1), $S = \Gamma \cdot D_U$ is an irreducible special subvariety of $\Gamma \backslash D$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By~\eqref{eq:period-domain}, $B_{\theta_J}(u, v) := -u^\top \kappa_L \theta_J v$ is symmetric positive definite on $L_{\R}$; hence $\kappa_L$ is nondegenerate and $L_{\Q}$ is semisimple by Cartan's criterion. Since $\ad_L(J)^3 = -\ad_L(J)$, $L_{\R} = \frk_J \oplus \frp_J$ with $\theta_J = +I$ on $\frk_J$ and $\theta_J = -I$ on $\frp_J$, yielding $\kappa_L|_{\frk_J} \prec 0$, $\kappa_L|_{\frp_J} \succ 0$, and $\theta_J = \exp(\pi\ad_L(J)) \in \Aut(L_{\R})$.

(2) Since $J' \in U_{\R}$, $\theta_{J'}$ stabilizes $U_{\R}$. For any $x \in U_{\R}$ with $\theta_{J'}(x) = \varepsilon x$ ($\varepsilon \in \{\pm 1\}$), invariance of $\kappa_L$ gives $B_{\theta_{J'}}(\ad_L(x)u, v) = -\varepsilon B_{\theta_{J'}}(u, \ad_L(x)v)$, so $\ad_L(x)$ and its restriction $\ad_{U_{\R}}(x)$ are diagonalizable over $\C$. The nilradical $\frn$ and solvable radical $\frr$ of $U_{\R}$ are characteristic ideals and hence $\theta_{J'}$-stable; decomposing $\frn = \frn_+ \oplus \frn_-$, any $x \in \frn_\pm$ acts nilpotently on $U_{\R}$ (since $\frn$ is a nilpotent ideal of $U_{\R}$) and diagonalizably over $\C$, hence $\ad_{U_{\R}}(x) = 0$, giving $\frn \subseteq \frz(U_{\R})$. Likewise, for $y \in \frr_\pm$ and $u \in U_{\R}$, $[y, u] \in \frr$, so $[y, [y, u]] \in [\frr, \frr] \subseteq \frn \subseteq \frz(U_{\R})$ and therefore $\ad_{U_{\R}}(y)^3(u) = 0$; being both nilpotent and diagonalizable over $\C$, $\ad_{U_{\R}}(y) = 0$. Thus $\frr = \frz(U_{\R})$, so $U_{\Q}$ is reductive. Since $J' \in U_{\R}$, $\ad_L(J')$ vanishes on $\frz(U_{\R})$, giving $\frz(U_{\R}) \subseteq \frk_{J'}$ and $U_{\R} \cap \frp_{J'} = U^{\mathrm{ss}}_{\R} \cap \frp_{J'}$.

(3) Write $J'' = J''_{\frz} + J''_{\mathrm{ss}} \in \frz(U_{\R}) \oplus U^{\mathrm{ss}}_{\R}$ for $J'' \in D_U$. Because $\ad_L(\frz(U_{\R}))$ is an abelian family of $B_{\theta_{J'}}$-skew-adjoint operators commuting with the semisimple algebra $U^{\mathrm{ss}}_{\C}$, it is simultaneously diagonalizable on each $U^{\mathrm{ss}}_{\C}$-isotypic component of $L_{\C}$, decomposing $L_{\C} = \bigoplus_\nu W_\nu$ into irreducible $U_{\C}$-submodules. By Schur's lemma, $\ad_L(J''_{\frz})$ acts on $W_\nu$ as a scalar $\chi_\nu(J''_{\frz})$, while $\Tr_{W_\nu}(\ad_L(J''_{\mathrm{ss}})) = 0$. Since $\ad_L(J'')$ has eigenvalues in $\{0, \pm i\}$, $\chi_\nu(J''_{\frz}) = (\dim W_\nu)^{-1}\Tr_{W_\nu}(\ad_L(J'')) \in (i/\dim W_\nu)\Z$ is locally constant on $D_U$; semisimplicity of $L_{\C}$ forces $J''_{\frz}$ to be locally constant on $D_U$. On $U^{\mathrm{ss}}_{\R}$, nearby points $J''_{\mathrm{ss}}$ have Cartan involutions conjugate under $H_U^{\mathrm{ss}}(\R)^+$ and satisfy $\ad_{U^{\mathrm{ss}}_{\R}}(J''_{\mathrm{ss}})^3 = -\ad_{U^{\mathrm{ss}}_{\R}}(J''_{\mathrm{ss}})$ with stabilizer of $J'_{\mathrm{ss}}$ equal to the maximal compact subgroup of Lie algebra $U^{\mathrm{ss}}_{\R} \cap \frk_{J'}$, identifying each connected component of $D_U$ with the Hermitian symmetric orbit $H_U^{\mathrm{ss}}(\R)^+ \cdot J'$ of complex dimension $\frac{1}{2}\dim_{\R}(U_{\R} \cap \frp_{J'})$. Irreducibility and specialness of $S = \Gamma \cdot D_U$ in $\Gamma \backslash D$ follow from Theorem~\ref{thm:alpoge}(1).
\end{proof}

\begin{proposition}[Finite-index subgroup descent and optimal-subvariety pullback]\label{prop:descent}
Let $\Gamma' \le \Gamma \le \Aut(L, J_0)$ be arithmetic subgroups of finite index $I = [\Gamma : \Gamma']$, with natural finite morphism $\pi : S' := \Gamma' \backslash D \to S := \Gamma \backslash D$.
\begin{enumerate}[label=(\arabic*)]
  \item A subset $W \subseteq D$ is $\Gamma$-closed (resp.\ $\Gamma$-special) if and only if it is $\Gamma$-invariant and $\Gamma'$-closed (resp.\ $W = \Gamma \cdot W'$ for a $\Gamma'$-special $W'$). For any $\Gamma$-subvariety $V \subseteq D$ and any irreducible $\Gamma'$-component $V'$ of $V$ (which automatically satisfies $\Gamma \cdot V' = V$), every $W \in \Opt_\Gamma(V)$ is of the form $W = \Gamma \cdot W'$ for at least one (and at most $I$) $W' \in \Opt_{\Gamma'}(V')$, preserving Krull dimension, smallest special closure up to $\Gamma$-action, and defect $\delta_{\Gamma'}(W') = \delta_\Gamma(W)$.
  \item In particular, $|\Opt_\Gamma(V)| \le |\Opt_{\Gamma'}(V')|$, and every $\Gamma$-special subvariety $S_0 \subseteq D$ has Lie-subalgebra complexity equal to the minimum over its $\Gamma'$-special lifts:
  \begin{equation}\label{eq:comp-min}
    \comp_\Gamma(S_0) \;=\; \min\bigl\{\comp_{\Gamma'}(S'_0) : S'_0 \text{ is }\Gamma'\text{-special with }\Gamma \cdot S'_0 = S_0\bigr\},
  \end{equation}
  so $\comp_\Gamma(\Gamma \cdot S'_0) \le \comp_{\Gamma'}(S'_0)$ for every $\Gamma'$-special lift $S'_0$ of $S_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\Gamma'' := \bigcap_{\gamma \in \Gamma/\Gamma'} \gamma\Gamma'\gamma^{-1} \trianglelefteq \Gamma$ be the \emph{normal core} of $\Gamma'$ in $\Gamma$, a normal arithmetic subgroup of finite index $I'' := [\Gamma : \Gamma''] \le I!$ inside $\Gamma$. Any $\Gamma'$-closed subset $Z \subseteq D$ is $\Gamma''$-closed; by normality of $\Gamma'' \trianglelefteq \Gamma$, for every $t \in \Gamma$ and $f \in \cA_k(L, J_0, \Gamma'')$, the translate $f \circ t^{-1}$ again lies in $\cA_k(L, J_0, \Gamma'')$, so every translate $t Z$ is $\Gamma''$-closed and $\widetilde{Z} := \Gamma \cdot Z = \bigcup_{t \in \Gamma/\Gamma''} t Z$ is $\Gamma''$-closed. For any $h \in \cA_w(L, J_0, \Gamma'')$ vanishing on $\widetilde{Z}$, $\Gamma$ permutes $\{h \circ t^{-1} : t \in \Gamma/\Gamma''\}$, so the elementary symmetric polynomials $e_1, \dots, e_{I''}$ in these translates are $\Gamma$-invariant forms (of weights $w, 2w, \dots, I'' w$) vanishing on $\widetilde{Z}$ and not all vanishing outside $\widetilde{Z}$ wherever $h \neq 0$, proving $\widetilde{Z}$ is $\Gamma$-closed.

For any $\Gamma$-subvariety $V \subseteq D$, the finite group $\Gamma/\Gamma''$ acts transitively on the irreducible $\Gamma''$-components of $V$, so every irreducible $\Gamma'$-component $V'$ of $V$ satisfies $\Gamma \cdot V' = V$; likewise, any $\Gamma$-subvariety $W$ has at most $I = |\Gamma' \backslash \Gamma|$ irreducible $\Gamma'$-components, namely the distinct sets $\Gamma' \cdot (\gamma W'')$ as $\gamma$ ranges over \emph{right coset} representatives $\Gamma' \backslash \Gamma$ for a fixed $\Gamma''$-component $W''$ of $W$. Since $\pi : S' \to S$ is finite, $\dim_\Gamma(\Gamma \cdot W') = \dim_{\Gamma'}(W')$ for every $\Gamma'$-subvariety $W' \subseteq V'$. For any $\Q$-Lie subalgebra $U$ with $D_U \neq \emptyset$, decomposing $\Gamma = \bigsqcup_{\gamma \in \Gamma'\backslash\Gamma} \Gamma'\gamma$ into right cosets gives $\Gamma \cdot D_U = \bigcup_{\gamma \in \Gamma'\backslash\Gamma} \Gamma' \cdot D_{\gamma U}$, a finite union of $\Gamma'$-closed sets; hence for $\Gamma'$-irreducible $W'$, $\Gamma \cdot W' \subseteq \Gamma \cdot D_U \iff \exists\gamma \in \Gamma'\backslash\Gamma,\; W' \subseteq \Gamma' \cdot D_{\gamma U}$. Because $\gamma \in \Aut(L, J_0)$ acts as an automorphism of $D$, $\dim(\Gamma' \cdot D_{\gamma U}) = \dim(\Gamma \cdot D_U)$, yielding $\dim\spcl_{\Gamma'}(W') = \dim\spcl_\Gamma(\Gamma \cdot W')$ and $\delta_{\Gamma'}(W') = \delta_\Gamma(\Gamma \cdot W')$. If $W \in \Opt_\Gamma(V)$, fix a $\Gamma''$-component $V'' \subseteq V'$ of $V$ and any $\Gamma''$-component $W''$ of $W$; since $\Gamma/\Gamma''$ acts transitively on the $\Gamma''$-components of $V$, some $t \in \Gamma$ satisfies $t W'' \subseteq V''$, so $W' := \Gamma' \cdot (t W'') \subseteq V'$ is an irreducible $\Gamma'$-component of $W \cap V'$ with $\Gamma \cdot W' = W$. Then any $\Gamma'$-subvariety $W'_{\mathrm{big}}$ with $W' \subsetneq W'_{\mathrm{big}} \subseteq V'$ satisfies $W \subsetneq \Gamma \cdot W'_{\mathrm{big}} \subseteq V$, whence $\delta_{\Gamma'}(W') = \delta_\Gamma(W) < \delta_\Gamma(\Gamma \cdot W'_{\mathrm{big}}) = \delta_{\Gamma'}(W'_{\mathrm{big}})$, so $W' \in \Opt_{\Gamma'}(V')$. Finally, any $A \subseteq \Z^n$ spanning $U$ with $S_0 = \Gamma \cdot D_U$ witnesses $\comp_{\Gamma'}(\Gamma' \cdot D_U) \le \sup_{a \in A}\|a\|_\infty$ for the lift $S'_0 = \Gamma' \cdot D_U$, while conversely any $A', U'$ witnessing $\comp_{\Gamma'}(S'_0)$ for a lift $S'_0 = \Gamma' \cdot D_{U'}$ with $\Gamma \cdot S'_0 = S_0$ also witnesses $S_0 = \Gamma \cdot D_{U'}$, proving~\eqref{eq:comp-min}.
\end{proof}

\section{The Symplectic Lie Lattice and Complexity Transfer}\label{sec:symplectic}

\subsection{The symplectic Lie lattice \texorpdfstring{$\frsp_{2g}(\Z)$}{sp\_2g(Z)} and Siegel cusp forms}\label{subsec:sp-lattice}
Fix an integer $g \ge 1$ and the standard symplectic matrix
\[
  J_{\mathrm{symp}} := \begin{pmatrix} 0 & I_g \\ -I_g & 0 \end{pmatrix} \in \GL_{2g}(\Z).
\]
Let $\frsp_{2g}(\Z) = \{X \in M_{2g}(\Z) : X^\top J_{\mathrm{symp}} + J_{\mathrm{symp}} X = 0\}$ be the integral symplectic Lie algebra, equipped with the $\Z$-basis $\cB_g$ of cardinality $n(g) := g(2g+1)$ consisting of
\begin{equation}\label{eq:sp-basis}
\begin{aligned}
  A_{ij} &:= E_{ij} - E_{g+j, g+i} && (1 \le i,j \le g), \\
  B_{ii} &:= E_{i, g+i}, \quad C_{ii} := E_{g+i, i} && (1 \le i \le g), \\
  B_{ij} &:= E_{i, g+j} + E_{j, g+i}, \quad C_{ij} := E_{g+i, j} + E_{g+j, i} && (1 \le i < j \le g),
\end{aligned}
\end{equation}
where $E_{ab} \in M_{2g}(\Z)$ is the $(a,b)$-matrix unit.

\begin{lemma}[Symplectic Lie lattice, exact automorphism group, and Siegel weight normalization]\label{lem:sp-lattice}
Let $g \ge 1$, $n = n(g) = g(2g+1)$, and let $L_{\Sp,g}$ be the integer Lie lattice of rank~$n$ defined by the structure constants of $\frsp_{2g}(\Z)$ in the basis $\cB_g$ of~\eqref{eq:sp-basis}, with base point
\begin{equation}\label{eq:J0}
  J_0 := -\frac{1}{2} J_{\mathrm{symp}} = \frac{1}{2}\begin{pmatrix} 0 & -I_g \\ I_g & 0 \end{pmatrix} \in \frsp_{2g}(\R).
\end{equation}
Then:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{(Smallness and period domain)} Every structure constant satisfies $|(c_i)_{k,j}| \le 2$; hence $L_{\Sp,g}$ is $s_g$-small for $s_g := g(2g+1) \ge 3$. The Killing form of $\frsp_{2g}(\R)$ is $\kappa(X,Y) = (2g+2)\Tr(XY)$. We have $J_0 \in \cP(L_{\Sp,g})$, $d(L_{\Sp,g}, J_0) = g(g+1)/2$, and the map
  \begin{equation}\label{eq:Phi-g}
    \Phi_g : \HH_g \longrightarrow D(L_{\Sp,g}, J_0), \qquad
    \tau = X + iY \longmapsto J(\tau) := \frac{1}{2}\begin{pmatrix} X Y^{-1} & -(Y + X Y^{-1} X) \\ Y^{-1} & -Y^{-1} X \end{pmatrix},
  \end{equation}
  is a $\PSp_{2g}(\R)$-equivariant biholomorphism from the Siegel upper half-space $\HH_g = \{\tau \in \Sym_g(\C) : \operatorname{Im}\tau \succ 0\}$ onto $D(L_{\Sp,g}, J_0)$.
  \item \emph{(Exact automorphism group and torsion-free level-$3$ subgroup)} The full holomorphic lattice automorphism group $\Aut(L_{\Sp,g}, J_0)$ equals $\Gamma_g := \Ad(\Sp_{2g}(\Z)) \cong \PSp_{2g}(\Z)$ identically; in particular $\Gamma_g$ has index $1 \le s$ in $\Aut(L_{\Sp,g}, J_0)$ for every $s \ge 1$. Moreover, $\Gamma(L_{\Sp,g}, J_0; 3)$ equals the principal level-$3$ subgroup $\mathrm{P}\Gamma_g(3) := \ker(\PSp_{2g}(\Z) \to \PSp_{2g}(\F_3))$, which is isomorphic to $\Gamma_g(3) = \ker(\Sp_{2g}(\Z) \to \Sp_{2g}(\F_3))$, is torsion-free, and has index
  \begin{equation}\label{eq:psp-index}
    [\Gamma_g : \mathrm{P}\Gamma_g(3)] = |\PSp_{2g}(\F_3)| = \frac{1}{2}\, 3^{g^2} \prod_{j=1}^g (3^{2j} - 1) < 3^{g(2g+1)}.
  \end{equation}
  \item \emph{(Siegel cusp-form normalization on the frame locus)} For any finite-index subgroup $\Gamma \le \Gamma_g$ and $k \in \Z_{\ge 1}$, pulling back along the holomorphic frame section $B_{\mathrm{hol}}$ over $\HH_g$ identifies the space of \emph{restrictions to the frame locus} $\cF(\HH_g) := \{B : \exists J,\; \mathrm{IsFrame}(L_{\Sp,g}, J_0, J, B)\}$ of functions in $\cA_k(L_{\Sp,g}, J_0, \Gamma)$ bijectively with the finite-dimensional space $S_{k(g+1)}(\widetilde{\Gamma})$ of classical Siegel cusp forms of weight $k(g+1)$ for the preimage $\widetilde{\Gamma} \le \Sp_{2g}(\Z)$ (sections of $K_{\HH_g}^{\otimes k} = \det(\EE)^{\otimes k(g+1)}$ vanishing along the Baily--Borel boundary~\cite[\S10]{BB66}; for $k = 0$ it yields constants~$\C$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Direct commutator evaluation on $\cB_g$ gives $[A_{ij}, A_{kl}] = \delta_{jk} A_{il} - \delta_{li} A_{kj}$, $[A_{ij}, B_{kk}] = \delta_{jk}(E_{i,g+k} + E_{k,g+i})$ (coefficient $2$ if $i=k$, else $1$), $[A_{ij}, B_{kl}] = \delta_{jk}(E_{i,g+l} + E_{l,g+i}) + \delta_{jl}(E_{i,g+k} + E_{k,g+i})$ for $k < l$, and by transposition $[A_{ij}, C_{kl}]$ has coefficients in $\{-2,-1,0,1,2\}$; $[B, B] = [C, C] = 0$, and $[B_{pq}, C_{rs}]$ is a sum of $A$-basis elements with coefficients in $\{0,1\}$. Thus $|(c_i)_{k,j}| \le 2 \le g(2g+1) = s_g$.

Since $\frsp_{2g}(\C)$ is simple of type $C_g$ with roots $\pm 2\varepsilon_i$ ($1 \le i \le g$) and $\pm\varepsilon_i \pm \varepsilon_j$ ($1 \le i < j \le g$), evaluating on $H = E_{11} - E_{g+1,g+1}$ gives $\Tr(H^2) = 2$ and $\Tr(\ad(H)^2) = 2\cdot 4 + 4(g-1)\cdot 1 = (2g+2)\Tr(H^2)$, so $\kappa(X, Y) = (2g+2)\Tr(XY)$. Decompose $\frsp_{2g}(\R) = \frk \oplus \frp$ into skew-symmetric ($\frk \cong \fru(g)$, $\dim = g^2$) and symmetric ($\frp$, $\dim = g(g+1)$) matrices. We have $[J_0, X] = 0$ on $\frk$, while for $X = \bigl(\begin{smallmatrix} A & B \\ B & -A \end{smallmatrix}\bigr) \in \frp$ ($A = A^\top$, $B = B^\top$), $[J_0, X] = \bigl(\begin{smallmatrix} -B & A \\ A & B \end{smallmatrix}\bigr) \in \frp$ and $\ad(J_0)^2 X = -X$. Hence $\ad(J_0)^3 = -\ad(J_0)$, $\rank(\ad(J_0)) = g(g+1)$, $d(L_{\Sp,g}, J_0) = g(g+1)/2$, and for $X = X_\frk + X_\frp \neq 0$,
\[
  -\kappa\bigl(X, (I_n + 2\ad(J_0)^2)X\bigr) = (2g+2)\bigl(\Tr(X_\frk^\top X_\frk) + \Tr(X_\frp^\top X_\frp)\bigr) > 0,
\]
so $J_0 \in \cP(L_{\Sp,g})$. For $\tau = X + iY \in \HH_g$, $g_\tau = \bigl(\begin{smallmatrix} Y^{1/2} & X Y^{-1/2} \\ 0 & Y^{-1/2} \end{smallmatrix}\bigr) \in \Sp_{2g}(\R)$ sends $iI_g \mapsto \tau$ and satisfies $\Ad(g_\tau)(J_0) = J(\tau)$. Since $\Sp_{2g}(\R)$ acts transitively on $D(L_{\Sp,g}, J_0)$ with stabilizer $\UU(g) = \Sp_{2g}(\R) \cap \OO(2g)$, $\Phi_g$ is a $\PSp_{2g}(\R)$-equivariant biholomorphism.

(2) The Dynkin diagram $C_g$ has no nontrivial diagram automorphisms, so $\Aut_{\mathrm{Lie}}(\frsp_{2g}) = \PSp_{2g} = \GSp_{2g}/\mathbb{G}_m$ over $\Q$. Given $\gamma \in \Aut(L_{\Sp,g}, J_0)$, Hilbert's Theorem~90 ($H^1(\Q, \mathbb{G}_m) = 0$) lifts $\gamma_{\Q}$ to $\Ad(g_0)$ for a primitive integer matrix $g_0 \in M_{2g}(\Z)$ satisfying $g_0^\top J_{\mathrm{symp}} g_0 = \mu J_{\mathrm{symp}}$ with $\mu \in \Z \setminus \{0\}$; preservation of $\HH_g$ (rather than $-\HH_g$) forces $\mu > 0$. For every $v \in \Z^{2g}$, the rank-$1$ matrix $X_v := v v^\top J_{\mathrm{symp}}$ lies in $\frsp_{2g}(\Z)$, and $J_{\mathrm{symp}} g_0^{-1} = \mu^{-1} g_0^\top J_{\mathrm{symp}}$ gives
\[
  g_0 X_v g_0^{-1} = \mu^{-1}(g_0 v)(g_0 v)^\top J_{\mathrm{symp}} \in \frsp_{2g}(\Z) \subset M_{2g}(\Z).
\]
Since $J_{\mathrm{symp}} \in \GL_{2g}(\Z)$, $\mu$ divides every entry of $(g_0 v)(g_0 v)^\top$, so $\mu \mid (g_0 v)_a^2$ for all $v \in \Z^{2g}$ and $1 \le a \le 2g$. Writing $\mu = d_1 d_2^2$ with $d_1 \ge 1$ squarefree gives $d_1 d_2 \mid (g_0 v)_a$ for all $v$ and $a$, so $d_1 d_2$ divides every entry of $g_0$. By primitivity of $g_0$, $d_1 d_2 = 1$, hence $\mu = 1$ and $g_0 \in \Sp_{2g}(\Z)$, proving $\Aut(L_{\Sp,g}, J_0) = \Gamma_g$.

At level~$3$, $\pm A \in \PSp_{2g}(\Z)$ satisfies $3 \mid (\Ad(A) - 1)$ on $\frsp_{2g}(\Z)$ if and only if $(Av)(Av)^\top = v v^\top$ in $M_{2g}(\F_3)$ for all $v \in \F_3^{2g}$, which forces $Av = \pm v$ for all $v$ and hence $A \equiv \pm I_{2g} \pmod{3}$. Thus $\Gamma(L_{\Sp,g}, J_0; 3) = \mathrm{P}\Gamma_g(3)$. Because $-I_{2g} \notin \Gamma_g(3)$, $\Gamma_g(3) \xrightarrow{\sim} \mathrm{P}\Gamma_g(3)$ is an isomorphism; $\Gamma_g(3)$ is torsion-free by Minkowski--Serre, and $|\Sp_{2g}(\F_3)| = 3^{g^2}\prod_{j=1}^g (3^{2j} - 1)$ gives~\eqref{eq:psp-index}.

(3) For $\tau \in \HH_g$ and $Q \in \Sym_g(\C)$, set
\[
  B_{\mathrm{hol}}(\tau)(Q) := \begin{pmatrix} \tau \\ I_g \end{pmatrix} Q \begin{pmatrix} -I_g & \tau \end{pmatrix} = \begin{pmatrix} -\tau Q & \tau Q \tau \\ -Q & Q\tau \end{pmatrix} \in \frsp_{2g}(\C).
\]
At $\tau = i I_g$ we have $[J_0, B_{\mathrm{hol}}(iI_g)(Q)] = +i B_{\mathrm{hol}}(iI_g)(Q)$, so by $\Sp_{2g}(\R)$-equivariance $\{B_{\mathrm{hol}}(\tau)(Q) : Q \in \Sym_g(\C)\}$ is the $+i$-eigenspace $\frp_{J(\tau)}^+ \cong T_\tau^{*1,0}\HH_g$, varying holomorphically in $\tau \in \HH_g$. Under $\gamma = \bigl(\begin{smallmatrix} A & B \\ C & D \end{smallmatrix}\bigr) \in \Sp_{2g}(\R)$, using $\gamma\binom{\tau}{I_g} = \binom{\gamma\tau}{I_g}(C\tau + D)$ and $\gamma^{-1} = J_{\mathrm{symp}}^{-1}\gamma^\top J_{\mathrm{symp}}$, conjugation acts by
\[
  \Ad(\gamma)\, B_{\mathrm{hol}}(\tau)(Q) = B_{\mathrm{hol}}(\gamma\tau)\bigl((C\tau + D) Q (C\tau + D)^\top\bigr).
\]
The linear operator $g_\gamma(\tau) : Q \mapsto (C\tau + D) Q (C\tau + D)^\top$ on $\Sym_g(\C)$ has determinant $\det(C\tau + D)^{g+1}$ (check on $\operatorname{diag}(\lambda_1,\dots,\lambda_g)$, where $\prod_{1 \le i \le j \le g}\lambda_i\lambda_j = \prod_{i=1}^g \lambda_i^{g+1}$). Every frame $B \in \cF(\HH_g)$ at $J(\tau)$ has the unique form $B = B_{\mathrm{hol}}(\tau) g_1$ ($g_1 \in \GL_d(\C)$), and because $B_{\mathrm{hol}}(\tau)$ is a global holomorphic frame over $\HH_g$, the map $(\tau, g_1) \mapsto B_{\mathrm{hol}}(\tau) g_1$ is a biholomorphism $\HH_g \times \GL_d(\C) \xrightarrow{\sim} \cF(\HH_g)$. Hence the weight-$k$ axiom $f(B_{\mathrm{hol}}(\tau) g_1) = (\det g_1)^{-k} F(\tau)$ uniquely determines $f|_{\cF(\HH_g)}$ from $F(\tau) := f(B_{\mathrm{hol}}(\tau))$ (eliminating irrelevant values off $\cF(\HH_g)$), and holomorphicity of $f|_{\cF(\HH_g)}$ on $\cF(\HH_g)$ is equivalent to holomorphicity of $F$ on $\HH_g$. Applying $\Gamma$-invariance and weight~$k$ gives $F(\gamma\tau) = \det(C\tau + D)^{k(g+1)} F(\tau)$, while for $k \ge 1$ the Petersson bound~\eqref{eq:petersson} translates to $|F(\tau)|^2 (\det\operatorname{Im}\tau)^{k(g+1)} \le C'$ on $\HH_g$ (identifying $f|_{\cF(\HH_g)}$ with a bounded-Petersson section of $K_{\HH_g}^{\otimes k} = \det(\EE)^{\otimes k(g+1)}$, whose space is finite-dimensional by~\cite[\S10]{BB66}). Letting $\tau = \operatorname{diag}(\tau_1, i y_g)$ with $y_g \to +\infty$ at every cusp forces the Siegel $\Phi$-operator limit $\Phi(F|_\gamma) = 0$ identically, so Petersson boundedness holds if and only if $F \in S_{k(g+1)}(\widetilde{\Gamma})$~\cite[Ch.~I]{Fre83}, \cite[Ch.~V]{FC90}.
\end{proof}

\subsection{Compact-factor stripping and polarized isotypic splitting transfer}\label{subsec:cramer-sp}
For $\tau \in \HH_g$, let $(A_\tau, \lambda_\tau)$ be the principally polarized abelian $g$-fold $\C^g / (\Z^g + \tau\Z^g)$, with rational homology $H_1(A_\tau, \Q) = \Q^{2g}$ and complex structure $2 J(\tau) \in \frsp_{2g}(\R)$. Its endomorphism algebra is $\End^0(A_\tau) = \{M \in M_{2g}(\Q) : M J(\tau) = J(\tau) M\}$, with Rosati involution $M^\dagger := J_{\mathrm{symp}}^{-1} M^\top J_{\mathrm{symp}}$ and integral order $\End(A_\tau) = \End^0(A_\tau) \cap M_{2g}(\Z)$.

When a special subvariety $S = \Gamma_g \cdot D_U \subset \cA_g$ satisfies $\comp(S) \le \omega$, the witnessing $\Q$-Lie subalgebra $U \le \frsp_{2g}(\Q)$ may contain extraneous \emph{compact} $\Q$-simple ideals $\mathfrak{c} \trianglelefteq U$ (such as $\mathfrak{so}(3) \subset \frsp_6(\Q)$ commuting with diagonal $\mathfrak{sl}_2$ on $E^3 \in \cA_3$) or extraneous compact central tori, neither of which changes $D_U$. Lemma~\ref{lem:cramer-sp} strips all compact simple ideals explicitly with polynomial bounds in $\omega$ and extracts CM discriminants, endomorphism discriminants, and canonical polarized isotypic addition-isogeny degrees (Figure~\ref{fig:pipeline}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  >=Stealth,
  stagebox/.style={draw=navy!75, line width=0.75pt, rounded corners=3pt, fill=navy!5, align=flush left, inner sep=5.5pt},
  stripbox/.style={draw=slate!75, line width=0.75pt, rounded corners=3pt, fill=black!3, align=flush left, inner sep=5.5pt},
  exclbox/.style={draw=red!60!black, line width=0.7pt, rounded corners=2.5pt, fill=red!11, inner sep=4pt},
  outbox/.style={draw=newgreen!80!black, line width=0.85pt, rounded corners=3pt, fill=newgreen!16, align=flush left, inner sep=5.5pt},
  arr/.style={->, line width=1.0pt, navy!80},
  garr/.style={->, line width=1.0pt, newgreen!75!black}
]

\node[stripbox, text width=4.65cm] (s2) at (6.65, 3.65) {{\scriptsize\bfseries\color{slate} 2.\ Centroid Stripping (Lem.~\ref{lem:cramer-sp}(1))}\\[3pt]{\scriptsize Set $U_{\mathrm{nc}} := Z(U) \oplus V_{\mathrm{nc}}$; then $D_{U_{\mathrm{nc}}} = D_U$.}\\[3pt]{\scriptsize Centroid $\mathcal{Z}([U,U]) \cong \prod K_\alpha$ + Schwartz--Zippel ($0 \le c_\nu \le m_U^2$) + Landau--Mignotte + Sylvester: $R_{\mathrm{res}} e_{\mathrm{nc}} = v(T)f_2(T) \in M_{m_U}(\mathbb{Z})$.}\\[3pt]{\scriptsize Integral basis $Y_1,\dots,Y_q \in \mathfrak{sp}_{2g}(\mathbb{Z})$:\\$\|Y_j\|_\infty \le (C_1(g)\,\omega)^{E_1(g)}$.}};

\node[exclbox, below=0.42cm of s2, minimum width=5.02cm, minimum height=1.34cm] (vc) {};
\fill[pattern=north east lines, pattern color=red!45!black, rounded corners=2.5pt] (vc.south west) rectangle (vc.north east);
\node[fill=white, fill opacity=0.93, text opacity=1, inner sep=2.2pt, rounded corners=1.5pt, font=\tiny\bfseries, align=center, text=red!55!black] at (vc.center) {Compact ideal $V_{\mathrm{c}}$ stripped ($J_{\mathrm{c}} = 0$):\\$J_{\mathrm{c}}\neq 0 \Rightarrow -\kappa(X,(I_n+2\operatorname{ad}(J)^2)X)<0$\\(ruled out by \texttt{PosDef})};

\node[stagebox, text width=3.55cm, left=0.45cm of s2.west, anchor=east, yshift=-0.55cm] (s1) {{\scriptsize\bfseries\color{navy} 1.\ Special Subvariety Input}\\[3pt]{\scriptsize $S = \Gamma_g \cdot D_U \subset \mathcal{A}_g$,}\\{\scriptsize $\operatorname{comp}(S) \le \omega$.}\\[4pt]{\scriptsize Basis $X_1,\dots,X_{d_U} \in \mathfrak{sp}_{2g}(\mathbb{Z})$ with $\|X_i\|_\infty \le 2\omega$ ($n = g(2g+1)$).}\\[4pt]{\scriptsize Reductivity (Prop.~\ref{prop:reductive}):\\$U = Z(U) \oplus V_{\mathrm{nc}} \oplus V_{\mathrm{c}}$,\\$V_{\mathrm{nc}}$ non-compact, $V_{\mathrm{c}}$ compact.}};

\node[outbox, text width=5.65cm, right=0.55cm of s2.north east, anchor=north west, yshift=0.12cm] (o1) {{\scriptsize\bfseries\color{green!32!black} 3a.\ CM Point ($\dim S = 0$, Lem.~\ref{lem:cramer-sp}(2))}\\[2pt]{\scriptsize $V_{\mathrm{nc}} = 0 \Rightarrow J(\tau') \in Z(U)_{\mathbb{R}}$, $\mathcal{E}_Z = \mathbb{Q}[Z(U)] \cong \prod F_j$.}\\{\scriptsize Dim.\ filtration ($\deg \le 2g-1$) + Hadamard Gram det + block projection ($E_i \hookrightarrow F_{j(i)}$):}\\[2pt]{\scriptsize\bfseries\color{green!28!black} $|\Delta_{E_i}| \le (16 g^3\,\omega)^{64 g^4}$ (every simple CM factor).}};

\node[outbox, text width=5.65cm, below=0.32cm of o1] (o2) {{\scriptsize\bfseries\color{green!32!black} 3b.\ Suborder \& Polarized Splitting (Lem.~\ref{lem:cramer-sp}(3))}\\[2pt]{\scriptsize Witnessed suborder $\mathcal{O}_{\mathrm{nc}} = \operatorname{Cent}_{M_{2g}(\mathbb{Q})}(U_{\mathrm{nc}}) \cap M_{2g}(\mathbb{Z})$:\\$|\operatorname{disc}_{\operatorname{Tr}_{M_{2g}}}(\mathcal{O}_{\mathrm{nc}})| \le (C_2(g)\,\omega)^{E_2(g)}$.}\\[2pt]{\scriptsize For $S = \mathrm{sp}(\{\tau'\})$, $e_1,\dots,e_\ell \in \operatorname{Cent}_{M_{2g}(\mathbb{Q})}(U_{\mathrm{nc}})^+$ ($W_i \perp_{J_{\mathrm{symp}}} W_j$); canonical $B_i' \subseteq A_{\tau'}$ with $\phi^*\lambda_{\tau'} = \boxplus_{i=1}^\ell \lambda_i$:}\\[2pt]{\scriptsize\bfseries\color{green!28!black} $\deg\!\bigl(\phi:\prod_{i=1}^\ell B_i' \to A_{\tau'}\bigr) \le (C_2(g)\,\omega)^{64 g^6 E_1(g)}$.}};

\draw[arr] (s1.east) -- (s2.west |- s1.east);
\draw[->, line width=0.85pt, red!60!black, densely dashed] (s2.south) -- (vc.north);
\draw[garr] (s2.east) -- ++(0.28,0) |- (o1.west);
\draw[garr] (s2.east) -- ++(0.28,0) |- (o2.west);

\end{tikzpicture}
\caption{Effective algebraic transfer from special-subvariety complexity $\omega$ in $\mathcal{A}_g$ to CM field discriminants, witnessed endomorphism-suborder discriminants, and canonical polarized isotypic splitting degrees (Lemma~\ref{lem:cramer-sp}). Extraneous compact $\mathbb{Q}$-simple ideals $V_{\mathrm{c}} \trianglelefteq [U,U]$ cannot support any component of $J \in D_U$ by positive definiteness (red hatched) and are stripped via the centroid $\mathcal{Z}([U,U])$, yielding a $\mathbb{Q}$-basis of $U_{\mathrm{nc}} = Z(U)\oplus V_{\mathrm{nc}}$ consisting of integral matrices polynomial in $\omega$. Two Cram\'er--Hadamard--resultant branches then bound $|\Delta_{E_i}|$, $|\operatorname{disc}_{\operatorname{Tr}_{M_{2g}}}(\mathcal{O}_{\mathrm{nc}})|$, and the degree of the canonical polarized addition isogeny $\phi : \prod_{i=1}^\ell B_i' \to A_\tau$ ($\phi^*\lambda_\tau = \boxplus_i \lambda_i$).}
\label{fig:pipeline}
\end{figure}

\begin{lemma}[Effective CM discriminant, suborder, and isotypic splitting transfer]\label{lem:cramer-sp}
Let $g \ge 1$, $\omega \ge 1$, and let $S \subset \cA_g = \Gamma_g \backslash \HH_g$ be a special subvariety with $\comp(S) \le \omega$, witnessed by a $\Q$-Lie subalgebra $U \le \frsp_{2g}(\Q)$ spanned by integer vectors $A \subset \frsp_{2g}(\Z)$ with $\cB_g$-coordinates bounded by $\omega$. Call a $\Q$-simple ideal $\mathfrak{h} \trianglelefteq [U, U]$ \emph{compact} if $\mathfrak{h}_{\R}$ is compact, and \emph{non-compact} otherwise (i.e., $\mathfrak{h}_{\R}$ has at least one non-compact real simple factor). Write $U = Z(U) \oplus V_{\mathrm{nc}} \oplus V_{\mathrm{c}}$, where $Z(U)$ is the center of $U$, $V_{\mathrm{nc}}$ is the sum of all non-compact $\Q$-simple ideals of $[U,U]$, and $V_{\mathrm{c}}$ is the sum of all compact $\Q$-simple ideals of $[U,U]$; set $U_{\mathrm{nc}} := Z(U) \oplus V_{\mathrm{nc}}$. With $C_1(g), E_1(g), C_2(g), E_2(g)$ as in~\eqref{eq:cramer-params}:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{(Compact-factor stripping)} We have $D_{U_{\mathrm{nc}}} = D_U$, and $U_{\mathrm{nc}}$ admits a $\Q$-basis consisting of integral matrices $Y_1, \dots, Y_q \in \frsp_{2g}(\Z)$ with
  \begin{equation}\label{eq:unc-bound}
    \max_{1 \le j \le q} \|Y_j\|_\infty \;\le\; \bigl(C_1(g)\,\omega\bigr)^{E_1(g)}.
  \end{equation}
  \item \emph{(CM discriminant bound)} If $\dim S = 0$ (so $S = \{\Gamma_g \cdot \tau\}$ is a CM point), let $A_\tau \sim B_1^{m_1} \times \dots \times B_\ell^{m_\ell}$ be the Poincar\'e decomposition of $A_\tau$ into simple CM abelian varieties with CM fields $E_1, \dots, E_\ell$. Then every CM field discriminant $\Delta_{E_i}$ satisfies
  \begin{equation}\label{eq:cm-disc}
    |\Delta_{E_i}| \;\le\; \bigl(16 g^3\,\omega\bigr)^{64 g^4}.
  \end{equation}
  \item \emph{(Witnessed endomorphism suborder and canonical polarized isotypic splitting degree)} Let $\tau \in \HH_g$ have image in $S$, and choose $\gamma \in \Gamma_g$ such that $\tau' := \gamma^{-1}\tau$ satisfies $J(\tau') \in D_U$ (inducing a principally polarized isomorphism $A_{\tau'} \cong A_\tau$). Then $\Cent_{M_{2g}(\Q)}(U_{\mathrm{nc}}) \subseteq \End^0(A_{\tau'})$ is a Rosati-stable $\Q$-subalgebra whose witnessed integral endomorphism suborder $\cO_{\mathrm{nc}} := \Cent_{M_{2g}(\Q)}(U_{\mathrm{nc}}) \cap M_{2g}(\Z) \subseteq \End(A_{\tau'})$ (transported to $\End(A_\tau)$ via $\gamma$-conjugation) has matrix-trace discriminant (with respect to $(X, Y) \mapsto \Tr_{M_{2g}}(XY)$)
  \begin{equation}\label{eq:endo-disc}
    \bigl|\disc_{\Tr_{M_{2g}}}(\cO_{\mathrm{nc}})\bigr| \;\le\; \bigl(C_2(g)\,\omega\bigr)^{E_2(g)}.
  \end{equation}
  Assume in addition that $S = \spcl(\{\tau\})$ is the smallest special subvariety containing $\Gamma_g \cdot \tau$, and let $H_1(A_\tau, \Q) = \bigoplus_{i=1}^\ell W_i$ ($\ell \ge 2$) be the canonical isotypic decomposition corresponding to $A_\tau \sim B_1^{m_1} \times \dots \times B_\ell^{m_\ell}$ (pairwise non-isogenous simple $B_i$, $\Hom(B_i, B_j) = 0$ for $i \neq j$). Let $B_i' := W_{i,\R} / (W_i \cap H_1(A_\tau, \Z)) \subseteq A_\tau$ ($B_i' \sim B_i^{m_i}$) be the canonical isotypic abelian subvarieties of $A_\tau$, each equipped with the restricted polarization $\lambda_i := \lambda_\tau|_{B_i'}$. Then the canonical addition isogeny $\phi : \prod_{i=1}^\ell B_i' \to A_\tau$ is a polarized isogeny ($\phi^*\lambda_\tau = \boxplus_{i=1}^\ell \lambda_i$) of degree
  \begin{equation}\label{eq:isotypic-deg}
    \deg\Bigl(\prod_{i=1}^\ell B_i' \longrightarrow A_\tau\Bigr) = \Bigl[H_1(A_\tau, \Z) : \bigoplus_{i=1}^\ell \bigl(W_i \cap H_1(A_\tau, \Z)\bigr)\Bigr] \;\le\; \bigl(C_2(g)\,\omega\bigr)^{64 g^6 E_1(g)}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Every $\gamma \in \Gamma_g = \PSp_{2g}(\Z)$ induces an isomorphism of principally polarized abelian varieties $A_{\gamma\tau'} \cong A_{\tau'}$, preserving all discriminants and polarized isogeny degrees; replacing $\tau$ by $\tau' = \gamma^{-1}\tau$ with $J(\tau') \in D_U$ conjugates endomorphisms integrally and leaves all bounds unchanged. By Proposition~\ref{prop:reductive}, $U$ is reductive over $\Q$, so $U = Z(U) \oplus [U,U]$ and $[U,U] = V_{\mathrm{nc}} \oplus V_{\mathrm{c}}$ decomposes orthogonally into its non-compact and compact $\Q$-simple ideals.

(1) In the basis $\cB_g$ of~\eqref{eq:sp-basis}, each basis matrix has entries in $\{-1,0,1\}$ and each matrix entry is hit by at most $2$ basis vectors, so every $X \in A$ satisfies $\|X\|_\infty \le 2\omega$. Choose a $\Q$-basis $X_1,\dots,X_{d_U} \in A$ of $U$ ($d_U \le n := n(g) = g(2g+1)$). For any $J \in D_U$, write $J = J_Z + J_{\mathrm{nc}} + J_{\mathrm{c}} \in Z(U)_{\R} \oplus V_{\mathrm{nc},\R} \oplus V_{\mathrm{c},\R}$. If $J_{\mathrm{c}} \neq 0$, then since $V_{\mathrm{c},\R}$ is compact semisimple, $\ad(J_{\mathrm{c}})$ is nonzero and skew-symmetric on $V_{\mathrm{c},\R}$; by $\ad(J)^3 = -\ad(J)$ it has a nonzero eigenvector $X \in V_{\mathrm{c},\R}$ with $\ad(J)^2 X = -X$, giving $-\kappa(X, (I_n + 2\ad(J)^2)X) = +\kappa(X, X) < 0$ (since $\kappa|_{V_{\mathrm{c},\R}} \prec 0$), contradicting~\eqref{eq:period-domain}. Hence $J_{\mathrm{c}} = 0$ for all $J \in D_U$, proving $D_{U_{\mathrm{nc}}} = D_U$.

To construct a bounded $\Q$-basis of $U_{\mathrm{nc}}$ consisting of integral matrices, first realize $Z(U) = \{\sum_{i=1}^{d_U} \alpha_i X_i : [X, X_j] = 0\ \forall j\}$ as the kernel of an integer system of $d_U n$ equations in $d_U \le n$ unknowns with entries bounded by $2 n^2 \omega^2$ (as $|(c_i)_{k,j}| \le 2$). By Cram\'er's rule and Hadamard's inequality, $|\alpha_i| \le (\sqrt{n}\cdot 2 n^2 \omega^2)^{n-1}$, yielding a $\Q$-basis $Z_1,\dots,Z_{t_Z} \in \frsp_{2g}(\Z)$ of $Z(U)$ with $\|Z_a\|_\infty \le 2 n \omega (2 n^{5/2}\omega^2)^{n-1} \le (2 n^{5/2}\omega^2)^n$. Next, $[U,U]$ is spanned by the commutators $[X_i, X_j]$ (coordinates $\le 2 n^2 \omega^2$); select a $\Q$-basis $W_1, \dots, W_{m_U}$ ($0 \le m_U \le n$) among them. If $m_U = 0$ or $V_{\mathrm{nc}} = 0$, then $U_{\mathrm{nc}} = Z(U)$ and $Z_1,\dots,Z_{t_Z}$ already satisfies~\eqref{eq:unc-bound}; if $V_{\mathrm{c}} = 0$, then $U_{\mathrm{nc}} = U$ and $X_1,\dots,X_{d_U}$ already satisfies~\eqref{eq:unc-bound}. Assume therefore that $V_{\mathrm{nc}} \neq 0$ and $V_{\mathrm{c}} \neq 0$ (so $m_U \ge 2$). The centroid
\[
  \cZ([U,U]) := \bigl\{ T \in \End_{\Q}([U,U]) : T([W_i, W_j]) = [T(W_i), W_j]\ \forall\, 1 \le i,j \le m_U \bigr\}
\]
is isomorphic to the product of number fields corresponding to the $\Q$-simple ideals of $[U,U]$. Expressing the structure constants of $[U,U]$ in the basis $W_1,\dots,W_{m_U}$ via Cram\'er's rule gives an integer linear system for $\cZ([U,U])$ of size $\le m_U^3 \times m_U^2$ with entries $\le 2(4 n^4 \omega^2)^{2n}$; Cram\'er's rule produces a $\Q$-basis $T_1,\dots,T_p \in M_{m_U}(\Z)$ of $\cZ([U,U])$ with $\|T_\nu\|_\infty \le (8 n^5 \omega^2)^{3n^3}$. Because the central idempotent $e_{\mathrm{nc}} \in \cZ([U,U])$ projecting onto $V_{\mathrm{nc}}$ along $V_{\mathrm{c}}$ acts as $1$ on $V_{\mathrm{nc}}$ and $0$ on $V_{\mathrm{c}}$, the resultant $\Res(\chi_{T|_{V_{\mathrm{nc}}}}, \chi_{T|_{V_{\mathrm{c}}}})$ is a nonzero polynomial of degree $\le m_U^2/4 < m_U^2$ in $(c_1,\dots,c_p)$ (nonvanishing at $e_{\mathrm{nc}}$). By the Schwartz--Zippel lemma, there exist integers $0 \le c_\nu \le m_U^2$ such that $T = \sum c_\nu T_\nu \in M_{m_U}(\Z)$ ($\|T\|_\infty \le (8 n^5 \omega^2)^{4n^3}$) has disjoint spectra on $V_{\mathrm{nc}}$ and $V_{\mathrm{c}}$. Its monic characteristic polynomial $\chi_T(x) = f_1(x) f_2(x) \in \Z[x]$ has coefficients $\le (8 n^5 \omega^2)^{5n^4}$ and factors into coprime monic integer polynomials corresponding to $V_{\mathrm{nc}}$ and $V_{\mathrm{c}}$; by the Landau--Mignotte bound ($\|f_i\|_\infty \le (8 n^5 \omega^2)^{6n^4}$) and Cram\'er's rule on the Sylvester matrix of $(f_1, f_2)$ with determinant $R_{\mathrm{res}} = \Res(f_1, f_2) \in \Z \setminus \{0\}$ ($|R_{\mathrm{res}}| \le (8 n^5 \omega^2)^{7n^5}$), there exist $u, v \in \Z[x]$ of degree $< m_U$ with $\|v\|_\infty \le (8 n^5 \omega^2)^{7n^5}$ and $u f_1 + v f_2 = R_{\mathrm{res}}$, so $R_{\mathrm{res}} e_{\mathrm{nc}} = v(T) f_2(T) \in M_{m_U}(\Z)$ has entries $\le (8 n^5 \omega^2)^{20 n^5}$. Extracting a $\Q$-basis of $V_{\mathrm{nc}}$ from $(R_{\mathrm{res}} e_{\mathrm{nc}})(W_1),\dots,(R_{\mathrm{res}} e_{\mathrm{nc}})(W_{m_U})$ and adjoining $Z_1,\dots,Z_{t_Z}$ yields a $\Q$-basis $Y_1,\dots,Y_q \in \frsp_{2g}(\Z)$ of $U_{\mathrm{nc}}$ satisfying $\|Y_j\|_\infty \le (8 n^5 \omega)^{48 n^5}$, proving~\eqref{eq:unc-bound}.

(2) Suppose $\dim S = 0$. Then $V_{\mathrm{nc}} = 0$ (otherwise the Cartan involution $\theta_{J(\tau')}$ restricts to a Cartan involution on the non-compact ideal $V_{\mathrm{nc},\R}$, forcing $V_{\mathrm{nc},\R} \cap \frp_{J(\tau')} \neq 0$, so $D_U$ has positive dimension by Proposition~\ref{prop:reductive}(3)), so $J(\tau') \in Z(U)_{\R}$. Every $z \in Z(U)$ commutes with $J(\tau')$ and satisfies $z^\dagger = -z$, hence lies in $\End^0(A_{\tau'})$. The associative $\Q$-subalgebra $\cE_Z := \Q[Z(U)] \subseteq \End^0(A_{\tau'})$ is commutative and Rosati-stable, hence isomorphic to a finite product of CM or totally real fields $F_1 \times \dots \times F_s$ of total degree $\sum [F_j : \Q] \le 2g$. For each $1 \le i \le \ell$, let $\pi_i : \cE_Z \to \End^0(B_i^{m_i}) \cong M_{m_i}(E_i)$ be the projection onto the $i$-th isotypic block $W_i$, and set $A_i := \pi_i(\cE_Z) \subseteq M_{m_i}(E_i)$. On $W_{i,\R} \cong (E_i \otimes_{\Q} \R)^{m_i}$, the complex structure $2 J(\tau')|_{W_i}$ (with $2 J(\tau') \in Z(U)_{\R}$) acts as scalar multiplication $j_i \cdot I_{m_i}$ (where $j_i \in E_i \otimes_{\Q}\R$ acts as $+i$ on the primitive CM type $\Phi_i$ of $B_i$ and $-i$ on $\overline{\Phi}_i$) and lies in $(A_i \otimes_{\Q} \R) \cap ((E_i \cdot I_{m_i}) \otimes_{\Q}\R) = (A_i \cap (E_i \cdot I_{m_i})) \otimes_{\Q} \R$. Thus $E'_i := \{x \in E_i : x \cdot I_{m_i} \in A_i\}$ is a subfield of $E_i$ with $j_i \in E'_i \otimes_{\Q}\R$, so $\Phi_i$ is lifted from $E'_i$; primitivity of $(E_i, \Phi_i)$ forces $E'_i = E_i$, hence $E_i \cdot I_{m_i} \subseteq A_i$. Since $A_i = \pi_i(\cE_Z)$ is a quotient of $\cE_Z = \prod_{j=1}^s F_j$ (isomorphic to a nonempty subproduct of the $F_j$), projecting $E_i \cdot I_{m_i} \hookrightarrow A_i$ to any factor $F_{j(i)}$ of $A_i$ embeds $E_i \hookrightarrow F_{j(i)}$.

From Step~(1), $Z(U)$ has $\Q$-basis $Z_1,\dots,Z_{t_Z} \in \frsp_{2g}(\Z)$ ($t_Z \le g$, as a compact abelian subalgebra of $\frsp_{2g}(\R)$ has dimension $\le g$) with $\|Z_a\|_\infty \le (2 n^{5/2}\omega^2)^n \le (16 g^3\omega)^{6 g^2}$. By the dimension filtration on the associative algebra $\cE_Z$ (whose dimension over $\Q$ is $D_\cE \le 2g$, so the chain of spans of monomials of degree $\le m$ stabilizes by $m = D_\cE - 1 \le 2g - 1$), $\cE_Z$ is spanned by monomials $M_\alpha = \prod_{a=1}^{t_Z} Z_a^{e_a}$ of total degree $\sum e_a \le 2g - 1$; pick a $\Q$-basis $M_1,\dots,M_{D_\cE} \in \cE_Z \cap M_{2g}(\Z)$ among them, each with $\|M_\alpha\|_\infty \le (2g)^{2g}\|Z\|_\infty^{2g} \le (16 g^3 \omega)^{14 g^3}$. The lattice $\Lambda_Z := \sum_{\alpha=1}^{D_\cE} \Z M_\alpha$ has finite index inside the maximal order $\prod_{j=1}^s \cO_{F_j}$. On each factor $F_j$ acting with multiplicity $d_j \ge 1$ on $\Q^{2g}$, $\Tr_{M_{2g}}(XY) = d_j \Tr_{F_j/\Q}(XY)$ is nondegenerate, so
\[
  \prod_{j=1}^s |\Delta_{F_j}| \;\le\; \Bigl[\prod_{j=1}^s \cO_{F_j} : \Lambda_Z\Bigr]^2 \prod_{j=1}^s d_j^{[F_j:\Q]} |\Delta_{F_j}| \;=\; \bigl|\det\bigl(\Tr_{M_{2g}}(M_\alpha M_\beta)\bigr)_{1 \le \alpha, \beta \le D_\cE}\bigr|.
\]
Hadamard's inequality gives $|\det(\Tr_{M_{2g}}(M_\alpha M_\beta))| \le D_\cE^{D_\cE/2} (4 g^2 \max \|M_\alpha\|_\infty^2)^{D_\cE} \le (16 g^3 \omega)^{64 g^4}$, and the Dedekind discriminant tower law for $E_i \hookrightarrow F_{j(i)}$ yields $|\Delta_{E_i}| \le |\Delta_{F_{j(i)}}|$, proving~\eqref{eq:cm-disc}.

(3) Since $J(\tau') \in U_{\mathrm{nc},\R}$, $\Cent_{M_{2g}(\Q)}(U_{\mathrm{nc}}) \subseteq \End^0(A_{\tau'})$; because $U_{\mathrm{nc}} \subset \frsp_{2g}(\Q)$ is closed under $X \mapsto X^\dagger = -X$, $\Cent_{M_{2g}(\Q)}(U_{\mathrm{nc}})$ is Rosati-stable, so $(X, Y) \mapsto \Tr_{M_{2g}}(XY)$ is nondegenerate on it. The equations $M Y_j - Y_j M = 0$ ($1 \le j \le q$) form a homogeneous integer linear system in $4g^2$ unknowns whose rows have $\ell_2$-norm $\le \sqrt{4g+2}\max\|Y_j\|_\infty < 4g\max\|Y_j\|_\infty$. By Cram\'er's rule and Hadamard's inequality, $\cO_{\mathrm{nc}}$ contains a full-rank sublattice $\Lambda_{\mathrm{nc}} = \sum_{a=1}^{t'} \Z M_a$ ($t' \le 4g^2$) with $\|M_a\|_\infty \le (4g\max\|Y_j\|_\infty)^{4g^2} \le (C_2(g)\omega)^{4g^2 E_1(g)}$. Since $[\cO_{\mathrm{nc}} : \Lambda_{\mathrm{nc}}] \ge 1$, Hadamard's inequality on $\det(\Tr_{M_{2g}}(M_a M_b))$ yields~\eqref{eq:endo-disc}.

Now assume $S = \spcl(\{\tau'\})$ and let $H_1(A_{\tau'}, \Q) = \bigoplus_{i=1}^\ell W_i$ ($\ell \ge 2$) be the canonical isotypic decomposition with $B_i' := W_{i,\R}/(W_i \cap \Z^{2g}) \subseteq A_{\tau'}$. Let $H_0 := \Hg(A_{\tau'}) \le \Sp_{2g}$ be the Hodge group of $A_{\tau'}$, and let $D_1, \dots, D_m$ be the finitely many connected components of the semialgebraic set $D_{\operatorname{Lie}(H_0)} = D \cap \operatorname{Lie}(H_0)_{\R}$ (each a closed real-analytic submanifold of $D$ by Proposition~\ref{prop:reductive}(3)). Since $J(\tau') \in D_{\operatorname{Lie}(H_0)}$, the set $\Gamma_g \cdot D_{\operatorname{Lie}(H_0)}$ is a special set containing $\Gamma_g \cdot \tau'$, so by minimality of $S = \spcl(\{\tau'\})$ we have $D_U^\circ \subseteq D_U \subseteq S \subseteq \Gamma_g \cdot D_{\operatorname{Lie}(H_0)} = \bigcup_{\gamma \in \Gamma_g,\, 1 \le r \le m} \gamma \cdot D_r$, where $D_U^\circ := H_{V_{\mathrm{nc}}}^{\mathrm{ss}}(\R)^+ \cdot J(\tau')$ is the connected component of $D_U$ containing $J(\tau')$. Because the connected real-analytic manifold $D_U^\circ$ is covered by the countably many closed analytic subsets $D_U^\circ \cap (\gamma \cdot D_r)$, Baire category yields $\gamma_0 \in \Gamma_g$ and $1 \le r_0 \le m$ such that $D_U^\circ \cap (\gamma_0 \cdot D_{r_0})$ has nonempty interior in $D_U^\circ$, hence by connectedness and real-analyticity $D_U^\circ \subseteq \gamma_0 \cdot D_{r_0}$. Since $J(\tau') \in D_U^\circ$, the point $\tau'' := \gamma_0^{-1}\tau'$ satisfies $J(\tau'') \in D_{r_0} \subseteq \operatorname{Lie}(H_0)_{\R}$, so $\Hg(A_{\tau''}) \le H_0$; yet $\gamma_0 \in \Gamma_g$ conjugates $\Hg(A_{\tau''})$ onto $\Hg(A_{\tau'}) = H_0$, so comparing dimensions of connected $\Q$-algebraic groups forces $\Hg(A_{\tau''}) = H_0$, hence $\gamma_0 H_0 \gamma_0^{-1} = H_0$ and $\gamma_0 \cdot D_{r_0} \subseteq D_{\operatorname{Lie}(H_0)}$. Thus $D_U^\circ \subseteq D_{\operatorname{Lie}(H_0)}^\circ$ (the connected component of $D_{\operatorname{Lie}(H_0)}$ containing $J(\tau')$). Every canonical projection idempotent $e_i \in \End^0(A_{\tau'}) = \Cent_{M_{2g}(\Q)}(H_0)$ onto $W_i$ is central in $\End^0(A_{\tau'})$, Rosati-symmetric ($e_i^\dagger = e_i$), and commutes with $H_0$, hence commutes with every $J'' \in D_{\operatorname{Lie}(H_0)}^\circ$ and in particular with every $J'' \in D_U^\circ$. For every non-compact $\Q$-simple ideal $\mathfrak{h} \trianglelefteq V_{\mathrm{nc}}$ and every non-compact real simple factor $\mathfrak{s} = \frk_{\mathfrak{s}} \oplus \frp_{\mathfrak{s}}$ of $\mathfrak{h}_{\R}$ ($\frp_{\mathfrak{s}} \neq 0$), differentiating $e_i(\exp(tX)\cdot J(\tau')) = (\exp(tX)\cdot J(\tau')) e_i$ at $t = 0$ for $X \in \frp_{\mathfrak{s}}$ shows $e_i$ commutes with $[X, J(\tau')] = -\ad(J(\tau'))(X)$; since $\ad(J(\tau'))$ is bijective on $\frp_{\mathfrak{s}}$, $e_i$ commutes with $\frp_{\mathfrak{s}}$ and hence with $\mathfrak{s} = \frp_{\mathfrak{s}} \oplus [\frp_{\mathfrak{s}}, \frp_{\mathfrak{s}}]$. Therefore $\Cent_{\mathfrak{h}_{\C}}(e_i) = \Cent_{\mathfrak{h}}(e_i) \otimes_{\Q}\C$ is an $\Aut(\C/\Q)$-stable Lie subalgebra of $\mathfrak{h}_{\C}$ containing at least one $\C$-simple ideal of $\mathfrak{h}_{\C}$ (inside $\mathfrak{s}_{\C}$). By $\Aut(\C/\Q)$-transitivity on the $\C$-simple ideals of the $\Q$-simple Lie algebra $\mathfrak{h}$, $\Cent_{\mathfrak{h}_{\C}}(e_i) = \mathfrak{h}_{\C}$, so $\mathfrak{h} \subseteq \Cent_{M_{2g}(\Q)}(e_i)$. Summing over all $\mathfrak{h} \trianglelefteq V_{\mathrm{nc}}$, and noting that $Z(U) \subset \End^0(A_{\tau'})$ commutes with the central idempotent $e_i$, yields $e_1, \dots, e_\ell \in \Cent_{M_{2g}(\Q)}(U_{\mathrm{nc}})^+$. Moreover, $e_i^\top J_{\mathrm{symp}} = J_{\mathrm{symp}} e_i$ implies $v_i^\top J_{\mathrm{symp}} v_j = v_i^\top J_{\mathrm{symp}} (e_i v_j) = 0$ for $v_i \in W_i$, $v_j \in W_j$ ($i \neq j$), so $W_i \perp_{J_{\mathrm{symp}}} W_j$ and the canonical addition isogeny $\phi : \prod_{i=1}^\ell B_i' \to A_{\tau'}$ satisfies $\phi^*\lambda_{\tau'} = \boxplus_{i=1}^\ell \lambda_i$ with $\lambda_i := \lambda_{\tau'}|_{B_i'}$.

Adjoining the Rosati-symmetry linear constraint $M^\top J_{\mathrm{symp}} = J_{\mathrm{symp}} M$ to the system $M Y_j = Y_j M$ yields a Cram\'er basis $M_1^+,\dots,M_{s'}^+ \in \cO_{\mathrm{nc}}^+$ with $\|M_a^+\|_\infty \le (4g\max\|Y_j\|_\infty)^{4g^2}$. The cross-resultant $\prod_{1 \le i < j \le \ell} \Res(\chi_{M|_{W_i}}, \chi_{M|_{W_j}})$ has degree $\sum_{i<j}(\dim W_i)(\dim W_j) < 2g^2$ and does not vanish at $\sum_{i=1}^\ell i e_i$; by Schwartz--Zippel, there exist integers $0 \le c_a \le 2g^2$ such that $M = \sum c_a M_a^+ \in \cO_{\mathrm{nc}}^+$ ($\|M\|_\infty \le (8g\max\|Y_j\|_\infty)^{5g^2}$) has pairwise disjoint spectra on $W_1,\dots,W_\ell$. Its monic characteristic polynomial $\chi_M(x) = \prod_{i=1}^\ell f_i(x) \in \Z[x]$ ($\|\chi_M\|_\infty \le (8g\max\|Y_j\|_\infty)^{12g^3}$) factors into pairwise coprime monic integer polynomials corresponding to $W_i$; setting $\widehat{f}_i := \prod_{j \neq i} f_j$, Landau--Mignotte ($\|f_i\|_\infty, \|\widehat{f}_i\|_\infty \le (8g\max\|Y_j\|_\infty)^{14g^3}$) and Sylvester's resultant produce $R_i = \Res(f_i, \widehat{f}_i) \in \Z \setminus \{0\}$ and $u_i, v_i \in \Z[x]$ with $u_i f_i + v_i \widehat{f}_i = R_i$, giving $R_i e_i = v_i(M)\widehat{f}_i(M) \in M_{2g}(\Z)$ with $|R_i| \le (8g\max\|Y_j\|_\infty)^{30 g^4}$. Setting $R_{\mathrm{iso}} := \lcm(R_1,\dots,R_\ell) \le \prod_{i=1}^\ell |R_i| \le (8g\max\|Y_j\|_\infty)^{30 g^5}$, we obtain $R_{\mathrm{iso}} e_i(\Z^{2g}) \subseteq W_i \cap \Z^{2g}$, so $[\Z^{2g} : \bigoplus_{i=1}^\ell (W_i \cap \Z^{2g})] \mid R_{\mathrm{iso}}^{2g}$, yielding $\deg(\phi) \le R_{\mathrm{iso}}^{2g} \le (C_2(g)\omega)^{64 g^6 E_1(g)}$ and proving~\eqref{eq:isotypic-deg}.
\end{proof}

\section{Arithmetic Rigidity Descent, Non-Asymptotic Degrees, and Hodge-Genericity}\label{sec:degrees}

\subsection{Arithmetic rigidity descent and explicit projective degrees}\label{subsec:rigidity-deg}
By Lemma~\ref{lem:sp-lattice}, $(L_{\Sp,g}, J_0, \Gamma_g)$ satisfies the hypotheses of Theorem~\ref{thm:alpoge}(3) (\texttt{ModelHeights}) with $M = 3$ and $s_g = g(2g+1)$, yielding the projective model $(r, \theta, \zeta)$ of $\cA_g(3)$ in~\eqref{eq:model-params}--\eqref{eq:model-bounds} of canonical weight $k_0 \le R_g$ via Siegel cusp forms $\theta_1,\dots,\theta_r \in S_{k_0(g+1)}(\Gamma_g(3))$, embedded as $X_\theta \subset \PP^{r-1}_{\Q(\zeta)}$.

\begin{remark}[Why \texttt{ModelHeights} is essential for $g \ge 2$]\label{rem:koecher}
Unlike $Y(3)$ ($g = 1$), where the boundary has codimension~$1$ and a single nowhere-vanishing cusp form $\Delta(\tau)$ converts non-cuspidal forms into bounded-Petersson cusp forms~\cite{GoelSingularModuli2026}, for every $g \ge 2$ the Satake--Baily--Borel boundary $\cA_g^* \setminus \cA_g$ has codimension $g \ge 2$, so by Koecher's principle every nonzero Siegel cusp form vanishes along an interior divisor of $\HH_g$. Theorem~\ref{thm:alpoge}(3) resolves this automatically by supplying a basepoint-free vector of cusp forms $\theta_1,\dots,\theta_r$ whose \emph{common} zero locus lies entirely on the boundary.
\end{remark}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  >=Stealth,
  panelbox/.style={draw=black!55, line width=0.65pt, rounded corners=2.5pt, fill=white},
  cardbox/.style={draw=navy!60, line width=0.65pt, rounded corners=2pt, fill=white, align=flush left, inner sep=3.4pt}
]

\draw[panelbox] (0.00, -1.80) rectangle (7.55, 9.25);
\node[font=\footnotesize\bfseries, text=black!85] at (3.775, 8.92) {(a) Codimension in $\mathcal{A}_g$ \& genus thresholds};

\begin{scope}[shift={(0.98, -0.55)}, x=0.78cm, y=0.290cm]
  \fill[black!7] (5.5, 0) rectangle (7.5, 29.5);
  \draw[black!55, dashed, line width=0.6pt] (5.5, 0) -- (5.5, 29.5);
  \node[font=\tiny\bfseries, align=center, text=black!78, fill=white, fill opacity=0.90, text opacity=1, inner sep=1.2pt, rounded corners=1pt] at (6.52, 4.4) {Refined\\[-1pt]Coleman--Oort\\[-1pt]($g\ge 8$, open)};

  \foreach \yval in {5,10,15,20,25} {
    \draw[black!12, line width=0.35pt] (0, \yval) -- (7.5, \yval);
    \draw[black!60, line width=0.5pt] (-0.10, \yval) -- (0, \yval);
    \node[font=\tiny, anchor=east, text=black!80] at (-0.12, \yval) {$\yval$};
  }
  \node[font=\tiny, anchor=east, text=black!80] at (-0.12, 0) {$0$};

  \foreach \gval/\xval in {2/0, 3/1, 4/2, 5/3, 6/4, 7/5, 8/6, 9/7} {
    \draw[black!60, line width=0.5pt] (\xval, -0.45) -- (\xval, 0);
    \node[font=\tiny, anchor=north, text=black!80] at (\xval, -0.60) {$\gval$};
  }

  \draw[->, line width=0.75pt, black!80] (0, 0) -- (7.75, 0);
  \draw[->, line width=0.75pt, black!80] (0, 0) -- (0, 30.8);
  \node[font=\scriptsize\bfseries, text=black!85] at (3.75, -2.7) {Genus $g$};
  \node[font=\scriptsize\bfseries, text=black!85, rotate=90] at (-0.98, 15.0) {$\operatorname{codim}_{\mathcal{A}_g}(V)$};

  \draw[line width=1.15pt, newgreen!85!black] plot coordinates {(0,0) (1,1) (2,3) (3,6) (4,10) (5,15) (6,21) (7,28)};
  \foreach \x/\y in {0/0, 1/1, 2/3, 3/6, 4/10, 5/15, 6/21, 7/28} {
    \fill[newgreen!85!black] (\x,\y) circle (2.0pt);
  }
  \node[font=\tiny\bfseries, text=newgreen!70!black, anchor=east] at (3.65, 16.5) {$\overline{\mathcal{H}_g}$ ($g\ge 3$)};
  \draw[->, line width=0.45pt, newgreen!70!black] (3.65, 15.7) -- (4.42, 12.6);

  \draw[line width=1.15pt, navy, densely dashed] plot coordinates {(0,0) (1,0) (2,1) (3,3) (4,6) (5,10) (6,15) (7,21)};
  \foreach \x/\y in {0/0, 1/0, 2/1, 3/3, 4/6, 5/10, 6/15, 7/21} {
    \fill[navy] (\x-0.08,\y-0.30) rectangle (\x+0.08,\y+0.30);
  }
  \node[font=\tiny\bfseries, text=navy, fill=white, fill opacity=0.95, text opacity=1, inner sep=0.8pt, anchor=east] at (5.34, 27.6) {$\overline{\mathcal{T}_g}$ ($g\ge 4$)};
  \draw[->, line width=0.45pt, navy] (5.36, 26.9) -- (6.88, 21.5);

  \draw[line width=1.15pt, gold!85!black, dash dot] plot coordinates {(3,0) (4,3) (5,7) (6,12) (7,18)};
  \foreach \x/\y in {3/0, 4/3, 5/7, 6/12, 7/18} {
    \fill[gold!85!black] (\x,\y+0.42) -- (\x-0.11,\y-0.30) -- (\x+0.11,\y-0.30) -- cycle;
  }
  \node[font=\tiny\bfseries, text=gold!75!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.6pt, anchor=west] at (5.75, 9.8) {$\overline{\mathcal{P}_g}$ ($g\ge 6$)};
  \draw[->, line width=0.45pt, gold!80!black] (6.35, 10.9) -- (6.08, 11.7);

  \draw[->, line width=0.55pt, newgreen!80!black] (1.0, 5.2) -- (1.0, 1.5);
  \node[font=\tiny, text=newgreen!70!black, fill=white, inner sep=0.6pt] at (1.05, 6.2) {$\overline{\mathcal{H}_3}$ proper};

  \draw[->, line width=0.55pt, navy] (2.0, 8.8) -- (2.0, 1.6);
  \node[font=\tiny, text=navy, fill=white, inner sep=0.6pt] at (2.05, 9.8) {$\overline{\mathcal{T}_4}$ proper};

  \draw[line width=0.7pt, black!75, dotted] (5, 0) -- (5, 10);
  \node[font=\tiny, align=center, text=black!80, fill=white, fill opacity=0.94, text opacity=1, inner sep=1.0pt] at (2.25, 23.2) {$g\ge 7$: $0$-dim.\ $Y(1)^g$\\[1.5pt]Hecke pts atyp.\ in $\overline{\mathcal{T}_g}$};
  \draw[->, line width=0.5pt, black!70] (3.45, 21.4) -- (4.93, 10.7);

  \draw[->, line width=0.55pt, gold!80!black] (4.26, 1.48) -- (4.05, 2.55);
  \node[font=\tiny, text=gold!75!black, fill=white, fill opacity=0.95, text opacity=1, inner sep=0.4pt, anchor=north] at (4.30, 1.48) {$\overline{\mathcal{P}_6}$ proper};
\end{scope}

\draw[panelbox] (7.80, -1.80) rectangle (15.85, 9.25);
\node[font=\footnotesize\bfseries, text=black!85] at (11.825, 8.92) {(b) Rigidity descent \& degree pipelines};

\node[draw=slate!70, fill=black!4, rounded corners=2pt, line width=0.65pt, minimum width=7.55cm, align=center, inner sep=4.0pt, font=\scriptsize, anchor=north] (rig) at (11.825, 8.52) {{\bfseries Rigidity Descent (Lem.~\ref{lem:rigidity-deg}(1)):}\\$\operatorname{Aut}_{\mathbb{C}}(\mathcal{A}_g(3)) = \mathrm{PSp}_{2g}(\mathbb{F}_3) \implies \theta(V(3)) \subset X_\theta \subset \mathbb{P}^{r-1}$\\defined over $K_0 = \mathbb{Q}(\zeta,\zeta_3)$ ($D_0 \le 2R_g$).};

\node[cardbox, draw=navy!75, fill=navy!4, text width=7.30cm, below=0.28cm of rig] (c1) {{\scriptsize\bfseries\color{navy} Torelli $\overline{\mathcal{T}_g(3)}$ ($g \ge 4$):}\; {\tiny $\lambda_1 \le \kappa_1$ \cite{CH88,Cor93} + dilaton \cite{AC96} + WP \cite{Wol83,Gru01}}\\{\tiny $\int_{\overline{\mathcal{M}}_g}\lambda_1^{3g-3} \le (12g)^{9g}2^{8g}$}\\{\tiny $\implies \Delta_{\mathrm{Tor}}(g) = 3^{g(2g+1)}(R_g(g+1))^{3g-3}(12g)^{9g}2^{8g}$.}};

\node[cardbox, draw=newgreen!75!black, fill=newgreen!6, text width=7.30cm, below=0.22cm of c1] (c2) {{\scriptsize\bfseries\color{newgreen!70!black} Hyperelliptic $\overline{\mathcal{H}_g(3)}$ ($g \ge 3$):}\; {\tiny $\mathbb{P}^{2g-1}\dashrightarrow \overline{\mathcal{H}_g}$ \cite{CH88}, $\phi_{\mathrm{H}}^*\lambda_1=\frac{g}{2}H$}\\{\tiny Level-3 pullback $Z$ ($d_{\mathrm{dom}}\ge 1$) + Negativity \cite{KM98} (no WP)}\\{\tiny $\implies \Delta_{\mathrm{Hyp}}(g) = 3^{g(2g+1)}\bigl(\frac{g R_g(g+1)}{2}\bigr)^{2g-1}$.}};

\node[cardbox, draw=gold!85!black, fill=gold!7, text width=7.30cm, below=0.22cm of c2] (c3) {{\scriptsize\bfseries\color{gold!75!black} Prym $\overline{\mathcal{P}_g(3)}$ ($g \ge 6$):}\; {\tiny $\overline{\mathcal{R}}_{g+1}\xrightarrow{p}\overline{\mathcal{M}}_{g+1}$, $\lambda_{\mathrm{Prym}} = p^*\lambda_1 - \frac{1}{4}\delta_0^{\mathrm{ram}}$ \cite{Bea77,FL10}}\\{\tiny Negativity Lem.\ ($\mu_*(D_{\mathrm{P}})\le 0$) + genus $g+1$ Hodge bound}\\{\tiny $\implies \Delta_{\mathrm{Prym}}(g) = 3^{g(2g+1)}2^{2g+2}(R_g(g+1))^{3g}(12(g+1))^{9(g+1)}2^{8(g+1)}$.}};

\node[draw=newgreen!80!black, fill=newgreen!20, rounded corners=2pt, line width=0.8pt, text width=7.30cm, align=center, inner sep=3.2pt, font=\scriptsize\bfseries, text=green!30!black, below=0.24cm of c3] (bot) {\scalebox{0.92}{Chow Cut-Out \cite{Mum70,Hei83} + \texttt{ModelBound} / \texttt{OptimalHeights}}\\[1.5pt]\scalebox{0.90}{$\Rightarrow$ Genus-only $N(g), \Omega(g)$;\; $c_g(b)$ given $b \ge b_\bullet(g)$}\\[1.5pt]\scalebox{0.88}{(Theorems~\ref{thm:torelli} and~\ref{thm:hyp-prym})}};

\draw[->, line width=0.85pt, slate!80] (rig.south) -- (c1.north);
\draw[->, line width=0.85pt, newgreen!75!black] (c3.south) -- (bot.north);

\end{tikzpicture}
\caption{(a) Codimension $\operatorname{codim}_{\mathcal{A}_g}(V)$ in $\mathcal{A}_g$ as a function of genus $g$ for the hyperelliptic locus $\overline{\mathcal{H}_g}$ ($\frac{(g-1)(g-2)}{2}$, proper for $g\ge 3$), the Torelli locus $\overline{\mathcal{T}_g}$ ($\frac{(g-2)(g-3)}{2}$, proper for $g\ge 4$), and the Prym locus $\overline{\mathcal{P}_g}$ ($\frac{g(g-5)}{2}$, proper for $g\ge 6$, Lemma~\ref{lem:hodge-gen}). For $g\ge 7$, $\dim Y(1)^g < \operatorname{codim}_{\mathcal{A}_g}(\overline{\mathcal{T}_g})$, so even $0$-dimensional intersections of $\overline{\mathcal{T}_g}$ with Hecke translates of $Y(1)^g$ are atypical (while $Y(1)^g \subset \overline{\mathcal{T}_g}$ itself is already atypical for all $g \ge 4$); for $g\ge 8$, the refined Coleman--Oort emptiness question in $\mathcal{T}_g^\circ$ remains open (dashed grey band). (b) Summary of the rigidity descent to $K_0=\mathbb{Q}(\zeta,\zeta_3)$ and the three non-asymptotic projective degree bounds $\Delta_{\mathrm{Tor}}(g)$, $\Delta_{\mathrm{Hyp}}(g)$, and $\Delta_{\mathrm{Prym}}(g)$ of Lemma~\ref{lem:rigidity-deg} feeding \texttt{ModelBound} and \texttt{OptimalHeights}.}
\label{fig:thresholds-degrees}
\end{figure}

\begin{lemma}[Arithmetic rigidity descent and explicit non-asymptotic degree bounds]\label{lem:rigidity-deg}
Let $g \ge 2$ and let $(r, \theta, \zeta)$ be the projective model~\eqref{eq:model-params} of $\cA_g(3)$ over $\Q(\zeta)$. Set $K_0 := \Q(\zeta, \zeta_3)$, so $D_0 := [K_0 : \Q] \le 2 R_g$.
\begin{enumerate}[label=(\arabic*)]
  \item \emph{(Arithmetic rigidity descent)} Let $V \subset \cA_g$ be any closed subvariety defined over $\Q$ in the canonical model of $\cA_g$, and let $V(3) \subset \cA_g(3)$ be its preimage. Then the image $\theta(V(3)) \subset X_\theta \subset \PP^{r-1}$ is defined over $K_0 = \Q(\zeta, \zeta_3)$.
  \item \emph{(Explicit non-asymptotic Hodge integral bound)} For every integer $g \ge 2$,
  \begin{equation}\label{eq:hodge-int}
    \int_{\overline{\cM}_g} \lambda_1^{3g-3} \;\le\; (12g)^{9g} \cdot 2^{8g}.
  \end{equation}
  \item \emph{(Explicit cutting-out degrees in $X_\theta$)} In the projective model $X_\theta \subset \PP^{r-1}$, each of $\overline{\cT_g(3)}$ ($g \ge 4$), $\overline{\cH_g(3)}$ ($g \ge 3$), and $\overline{\cP_g(3)}$ ($g \ge 6$) is cut out over $K_0$ in degree at most $\Delta_{\mathrm{Tor}}(g)$, $\Delta_{\mathrm{Hyp}}(g)$, and $\Delta_{\mathrm{Prym}}(g)$ given in~\eqref{eq:deg-tor}--\eqref{eq:deg-prym}, respectively.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By Shimura--Deligne and Faltings--Chai~\cite{FC90}, $\cA_g(3)$ has a canonical smooth quasi-projective model $\cA_g(3)_{\mathrm{can}}$ over $\Q(\zeta_3)$ on which $\PSp_{2g}(\F_3)$ acts algebraically with quotient $(\cA_g)_{\Q(\zeta_3)}$; by Baily--Borel~\cite{BB66}, its minimal compactification $\cA_g(3)^*$ is a normal projective variety over $\C$ with ample Hodge line bundle $\mathcal{L} := \det(\EE)^{\otimes k_0(g+1)}$ and boundary $\partial := \cA_g(3)^* \setminus \cA_g(3)_{\mathrm{can},\C}$ having radical ideal sheaf $\mathcal{I}_\partial \subset \cO_{\cA_g(3)^*}$. By Lemma~\ref{lem:sp-lattice}(3), Baily--Borel~\cite[\S10]{BB66}, and GAGA, each cusp form $\theta_i \in S_{k_0(g+1)}(\Gamma_g(3))$ ($1 \le i \le r$) is a global algebraic section of $\mathcal{I}_\partial \otimes \mathcal{L}$ on $\cA_g(3)^*$. By the \texttt{ne}, \texttt{sep}, and \texttt{eqn} axioms of \texttt{ProjectiveModel}, $\theta_1,\dots,\theta_r$ have no common zero on $\cA_g(3)_{\mathrm{can},\C}$ and define a bijective regular algebraic morphism $\iota_\theta := [\theta_1:\dots:\theta_r] : \cA_g(3)_{\mathrm{can},\C} \to X_{\theta,\C}$ onto the reduced locally closed subvariety $X_{\theta,\C} \subset \PP^{r-1}_{\C}$. We verify directly that $\iota_\theta$ is proper (hence finite) and an algebraic isomorphism on the interior. Let $\mu : \widetilde{A} \to \cA_g(3)^*$ be the normalized blow-up of the base ideal sheaf $\mathcal{J}_\theta \subseteq \mathcal{I}_\partial$ generated by $\theta_1,\dots,\theta_r$, so $\mu$ is an isomorphism over $\cA_g(3)_{\mathrm{can},\C}$ and $\iota_\theta$ extends to a projective morphism $\widetilde{\iota}_\theta : \widetilde{A} \to \overline{X_{\theta,\C}} \subset \PP^{r-1}_{\C}$ with $\widetilde{\iota}_\theta^*\cO_{\PP^{r-1}}(1) \cong \mu^*\mathcal{L}(-E)$, where $E$ is an effective Cartier divisor supported on $\mu^{-1}(\partial)$ with $\cO_{\widetilde{A}}(-E) = \mathcal{J}_\theta \cdot \cO_{\widetilde{A}} \subseteq \mathcal{I}_\partial \cdot \cO_{\widetilde{A}}$. Suppose for contradiction that some $p \in \mu^{-1}(\partial)$ maps to $[x_0] = \iota_\theta(y_0) \in X_{\theta,\C}$ ($x_0 \in \cone_\theta(\{y_0\})$), and pick $i_0$ with $(x_0)_{i_0} \neq 0$ and an irreducible divisor $E_0 \subseteq \operatorname{Supp}(E)$ through~$p$. Set $m := \operatorname{ord}_{E_0}(E)$ and $a := \min_{s \in \mathcal{I}_{\partial,\mu(p)}} \operatorname{ord}_{E_0}(\mu^* s)$, so $m \ge a \ge 1$; since $X_{i_0}(\widetilde{\iota}_\theta(p)) \neq 0$, we have $\operatorname{ord}_{E_0}(\mu^*\theta_{i_0}) = m$. By Serre's theorem (ampleness of $\mathcal{L}$), choose $j \ge 2$ large enough that $\mathcal{I}_\partial \otimes \mathcal{L}^{\otimes j}$ is globally generated on $\cA_g(3)^*$; then some cusp form $f \in H^0(\cA_g(3)^*, \mathcal{I}_\partial \otimes \mathcal{L}^{\otimes j}) = S_{k_0 j(g+1)}(\Gamma_g(3))$ satisfies $\operatorname{ord}_{E_0}(\mu^* f) = a$. Since $jm \ge 2a > a$, the rational function $\mu^*(f / \theta_{i_0}^j)$ has a pole along $E_0 \ni p$. Yet by \texttt{ProjectiveModel.form} applied to $f$ at $x_0$, there exist homogeneous $P, Q \in \C[X_1,\dots,X_r]$ of degrees $e+j$ and $e$ with $Q(x_0) \neq 0$ such that $f/\theta_{i_0}^j = \iota_\theta^*(P/(X_{i_0}^j Q))$, so $\mu^*(f/\theta_{i_0}^j) = \widetilde{\iota}_\theta^*(P/(X_{i_0}^j Q))$ is regular at $p$, a contradiction. Thus $\widetilde{\iota}_\theta^{-1}(X_{\theta,\C}) = \cA_g(3)_{\mathrm{can},\C}$, so $\iota_\theta$ is proper and bijective, hence finite. Now fix any $y \in \cA_g(3)_{\mathrm{can},\C}$ with $x := \iota_\theta(y) \in X_{\theta,\C}$, and set $A := \cO_{X_{\theta,\C}, x} \hookrightarrow B := \cO_{\cA_g(3)_{\mathrm{can},\C}, y}$ (a finite local homomorphism since $\iota_\theta^{-1}(x) = \{y\}$). By Serre's theorem, for $j \gg 0$ we have $H^1(\cA_g(3)^*, \mathfrak{m}_y^2 \mathcal{I}_\partial \otimes \mathcal{L}^{\otimes j}) = 0$, so cusp forms $f_0, f_1,\dots,f_d \in H^0(\cA_g(3)^*, \mathcal{I}_\partial \otimes \mathcal{L}^{\otimes j}) = S_{k_0 j(g+1)}(\Gamma_g(3))$ with $f_0(y) \neq 0$ and $f_1(y) = \dots = f_d(y) = 0$ have ratios $f_a/f_0$ generating $\mathfrak{m}_y/\mathfrak{m}_y^2$. By \texttt{ProjectiveModel.form} at a cone lift $\tilde{x} \in \cone_\theta(\{y\})$, each $f_a/f_0 = \iota_\theta^*((P_a Q_0)/(P_0 Q_a))$ lies in $\iota_\theta^*(\mathfrak{m}_x)$, whence $\mathfrak{m}_x B + \mathfrak{m}_y^2 = \mathfrak{m}_y$. Nakayama's lemma over $B$ yields $\mathfrak{m}_x B = \mathfrak{m}_y$; since $A/\mathfrak{m}_x = \C = B/\mathfrak{m}_y = B/\mathfrak{m}_x B$, we have $B = A + \mathfrak{m}_x B$, and Nakayama's lemma over $A$ yields $A = B$. Therefore $\iota_\theta : \cA_g(3)_{\mathrm{can},\C} \xrightarrow{\sim} X_{\theta,\C}$ is an algebraic isomorphism.

Since $\HH_g$ is simply connected with $\Aut_{\mathrm{hol}}(\HH_g) = \PSp_{2g}(\R)$ and $\mathrm{P}\Gamma_g(3)$ is torsion-free (Lemma~\ref{lem:sp-lattice}(2)), every algebraic automorphism of $\cA_g(3)_{\C}$ lifts to a biholomorphism $h \in \PSp_{2g}(\R)$ of $\HH_g$ normalizing $\mathrm{P}\Gamma_g(3)$. We claim $N_{\PSp_{2g}(\R)}(\mathrm{P}\Gamma_g(3)) = \PSp_{2g}(\Z)$: indeed, for every $v \in \Z^{2g}$, the transvection $T_{3v} := I_{2g} + 3 X_v$ ($X_v = v v^\top J_{\mathrm{symp}}$, $X_v^2 = 0$) lies in $\Gamma_g(3)$ and is unipotent. For any lift $M \in \Sp_{2g}(\R)$ of $h$, $M T_{3v} M^{-1} \in \{\pm\gamma : \gamma \in \Gamma_g(3)\}$ is also unipotent; if $M T_{3v} M^{-1} = -\gamma$ with $\gamma \in \Gamma_g(3)$, then $(-\gamma - I_{2g})^{2g} = 0$, whose reduction modulo~$3$ gives $(-2 I_{2g})^{2g} \equiv I_{2g} \equiv 0 \pmod{3}$, a contradiction. Hence $M T_{3v} M^{-1} \in \Gamma_g(3)$ for all $v \in \Z^{2g}$, so $M(3 X_v)M^{-1} = M T_{3v} M^{-1} - I_{2g} \in (\Gamma_g(3) - I_{2g}) \cap \frsp_{2g}(\R) \subseteq 3 M_{2g}(\Z) \cap \frsp_{2g}(\R) = 3\frsp_{2g}(\Z)$ and $\Ad(M)(X_v) \in \frsp_{2g}(\Z)$. Since $\{X_v : v \in \Z^{2g}\}$ spans $\frsp_{2g}(\Z)$ over $\Z$ (via $B_{ii} = X_{e_i}$, $C_{ii} = -X_{e_{g+i}}$, $B_{ij} = X_{e_i+e_j} - X_{e_i} - X_{e_j}$, $C_{ij} = -X_{e_{g+i}+e_{g+j}} + X_{e_{g+i}} + X_{e_{g+j}}$, and $A_{ij} = -X_{e_i+e_{g+j}} + X_{e_i} + X_{e_{g+j}}$), applying the same argument to $M^{-1}$ yields $\Ad(M)(\frsp_{2g}(\Z)) = \frsp_{2g}(\Z)$; by Lemma~\ref{lem:sp-lattice}(2), $h \in \PSp_{2g}(\Z)$. Hence $\Aut_{\C}(\cA_g(3)) = \PSp_{2g}(\Z)/\mathrm{P}\Gamma_g(3) = \PSp_{2g}(\F_3)$ is finite.

For any $\sigma \in \Aut(\C/K_0)$, both $\cA_g(3)_{\mathrm{can}}$ and $X_\theta$ are defined over $K_0$, so $\iota_\theta^\sigma : \cA_g(3)_{\mathrm{can},\C} \xrightarrow{\sim} X_{\theta,\C}$ is another isomorphism and $\alpha_\sigma := \iota_\theta^{-1} \circ \iota_\theta^\sigma \in \Aut_{\C}(\cA_g(3)) = \PSp_{2g}(\F_3)$. Because the full preimage $V(3) \subset \cA_g(3)_{\mathrm{can}}$ is defined over $K_0$ and $\PSp_{2g}(\F_3)$-invariant,
\[
  \iota_\theta(V(3))^\sigma = \iota_\theta^\sigma(V(3)^\sigma) = \iota_\theta^\sigma(V(3)) = \iota_\theta(\alpha_\sigma(V(3))) = \iota_\theta(V(3)).
\]
Since $\sigma \in \Aut(\C/K_0)$ is arbitrary, $\iota_\theta(V(3)) = \theta(V(3)) \subset X_\theta$ is defined over $K_0$.

(2) On $\overline{\cM}_g$ ($g \ge 2$), let $\lambda_1 = c_1(\EE)$ be the Hodge class, $\delta$ the total boundary divisor class, and $\kappa_1 = 12\lambda_1 - \delta$ the first Miller--Morita--Mumford class. By Cornalba--Harris~\cite{CH88} and Cornalba~\cite{Cor93}, $\lambda_1$ is nef, $\kappa_1$ is ample, and $a\lambda_1 - \delta$ is ample for all $a > 11$; hence $\kappa_1 - \lambda_1 = 11\lambda_1 - \delta$ is nef. By Kleiman's criterion, the telescoping identity
\[
  \kappa_1^{3g-3} - \lambda_1^{3g-3} = (\kappa_1 - \lambda_1) \sum_{j=0}^{3g-4} \kappa_1^j \lambda_1^{3g-4-j} \ge 0
\]
gives $\int_{\overline{\cM}_g} \lambda_1^{3g-3} \le \int_{\overline{\cM}_g} \kappa_1^{3g-3}$. On the universal curve $\pi : \overline{\cM}_{g,1} \to \overline{\cM}_g$, Arbarello--Cornalba~\cite[Lemma~1.3]{AC96} gives $\kappa_1 = \pi^*(\kappa_1) + \psi_1$ (both summands nef) and the dilaton relation gives $\pi_*(\psi_1) = 2g - 2$. Keeping the $j=1$ term in $(\pi^*\kappa_1 + \psi_1)^{3g-2}$ yields
\[
  (3g-2)(2g-2)\int_{\overline{\cM}_g}\kappa_1^{3g-3} = (3g-2)\int_{\overline{\cM}_{g,1}} \psi_1 (\pi^*\kappa_1)^{3g-3} \le \int_{\overline{\cM}_{g,1}} \kappa_1^{3g-2}.
\]
By Wolpert's theorem~\cite{Wol83}, $[\omega_{\mathrm{WP}}] = 2\pi^2 \kappa_1$, so the Weil--Petersson volume $\vol_{\mathrm{WP}}(\cM_{g,1}) = \frac{1}{(3g-2)!}\int_{\overline{\cM}_{g,1}}\omega_{\mathrm{WP}}^{\wedge(3g-2)}$ satisfies
\[
  \int_{\overline{\cM}_{g,1}} \kappa_1^{3g-2} = \frac{(3g-2)!}{(2\pi^2)^{3g-2}}\,\vol_{\mathrm{WP}}(\cM_{g,1}).
\]
In Penner's cell decomposition of decorated Teichm\"uller space $\widetilde{\cT}_{g,1}$ (evaluated on a fixed-decoration slice, indexed by trivalent ribbon graphs $\Gamma_{\mathrm{rib}} \in T(g,1)$ with $v_{\mathrm{rib}} = 4g-2$ vertices and $e_{\mathrm{rib}} = 6g-3$ edges), Grushevsky~\cite[Fact~2.1 and Thm.~6.10]{Gru01} bounds the unnormalized top-power integral on each cell $D(\Gamma_{\mathrm{rib}})$ for every $g \ge 2$ (which dominates $\vol_{\mathrm{WP}}(D(\Gamma_{\mathrm{rib}}))$ by a further factor of $(3g-2)!$):
\[
  \vol_{\mathrm{WP}}\bigl(D(\Gamma_{\mathrm{rib}})\bigr) < 2^{e_{\mathrm{rib}}} 3^{v_{\mathrm{rib}}} e_{\mathrm{rib}} (8/3)^{(e_{\mathrm{rib}}-1)/2}(2 v_{\mathrm{rib}}) = 2^{15g-9} 3^g \cdot 12(2g-1)^2 < 2^{18g-5} 3^g < (10^6)^g
\]
(using $12(2g-1)^2 \le 48 g^2 \le 2^{3g+4}$ for all $g \ge 2$ and $2^{18}\cdot 3 = 786{,}432 < 10^6$). Every $1$-punctured trivalent ribbon graph in $T(g,1)$ has a single boundary face of length $2 e_{\mathrm{rib}} = 12g-6$ and is uniquely determined by a fixed-point-free pairing of its $2 e_{\mathrm{rib}}$ boundary sides, giving $|T(g,1)| \le (12g-7)!! < (12g)^{6g-3}$. Since $(3g-2)! < (3g)^{3g} < (12g)^{3g}$, $2\pi^2 > 19$, $10^6/19^3 < 146 < 2^8$, and $19^2/(12g)^3 < 1$ for $g \ge 2$,
\[
  \int_{\overline{\cM}_g} \lambda_1^{3g-3} \;\le\; \frac{(3g-2)!\,(12g)^{6g-3} (10^6)^g}{(2\pi^2)^{3g-2}} \;<\; (12g)^{9g} \cdot 2^{8g},
\]
proving~\eqref{eq:hodge-int}.

(3) By the classical generic-projection / Chow-form theorem~\cite[p.~33]{Mum70}, \cite[Prop.~3]{Hei83}, every irreducible projective subvariety $Z \subset \PP^{r-1}_{K_0}$ of degree at most $\Delta$ over an infinite field $K_0$ is set-theoretically cut out over $K_0$ by homogeneous polynomials of degree at most $\Delta$ (and if a projective variety has multiple irreducible components of total degree $\le \Delta$, taking products of cutting-out forms of its components yields cutting-out forms of total degree $\le \Delta$). It therefore suffices to bound the total projective degree $\deg_{\PP^{r-1}}(\overline{\theta(V(3))})$ in each of the three cases:

\emph{Torelli locus $\overline{\cT_g(3)}$ ($g \ge 4$).} Let $\overline{\cM}_g(3)$ be the normalization of $\overline{\cM}_g$ in the function field of $\cT_g(3)$ (irreducible because $\pi_1^{\mathrm{orb}}(\cM_g) \to \Sp_{2g}(\Z)$ is surjective), a finite cover of degree $|\PSp_{2g}(\F_3)| < 3^{g(2g+1)}$ by~\eqref{eq:psp-index} (with trivial generic stabilizer for $g \ge 4$). By Namikawa~\cite{Nam76} and Faltings--Chai~\cite{FC90}, the Hodge bundle extends across $\overline{\cM}_g(3)$ and $\theta_1,\dots,\theta_r \in S_{k_0(g+1)}(\Gamma_g(3))$ pull back to global sections of $\lambda_1^{\otimes k_0(g+1)}$, defining a rational map $\phi_\theta : \overline{\cM}_g(3) \dashrightarrow \PP^{r-1}$ regular on $\cM_g(3)$ and birational onto $\overline{\theta(\cT_g(3))}$. Resolving indeterminacy $\mu : \widetilde{M} \to \overline{\cM}_g(3)$ to a morphism $\widetilde{\phi}_\theta : \widetilde{M} \to \PP^{r-1}$, we have $H := \widetilde{\phi}_\theta^*\cO_{\PP^{r-1}}(1) = A_{\mathrm{nef}} - F$ where $A_{\mathrm{nef}} := \mu^*(\lambda_1^{\otimes k_0(g+1)})$ and $H$ are nef and $F \ge 0$ is effective. Telescoping $A_{\mathrm{nef}}^{3g-3} - H^{3g-3} \ge 0$ gives
\[
  \deg_{\PP^{r-1}}\bigl(\overline{\theta(\cT_g(3))}\bigr) \le \int_{\widetilde{M}} H^{3g-3} \le |\PSp_{2g}(\F_3)|\bigl(R_g(g+1)\bigr)^{3g-3}\int_{\overline{\cM}_g}\lambda_1^{3g-3},
\]
which combines with~\eqref{eq:psp-index} and~\eqref{eq:hodge-int} to give~\eqref{eq:deg-tor}.

\emph{Hyperelliptic locus $\overline{\cH_g(3)}$ ($g \ge 3$).} Parametrize smooth hyperelliptic curves $y^2 = xz(x-z)Q(x,z)$ (fixing three Weierstrass points at $0,1,\infty$) by binary forms $Q \in \PP^{2g-1}$ of degree $2g-1$. The discriminant of $xz(x-z)Q(x,z)$ is $Q(0,1)^2 Q(1,1)^2 Q(1,0)^2 \disc(Q)$ of degree $4g+2$ in $Q$; along a general conic $C \subset \PP^{2g-1}$ ($H \cdot C = 2$, chosen of even degree so that the branch divisor admits a global double cover over $C$), colliding a root of $Q$ with $\{0,1,\infty\}$ produces an $A_1$-surface singularity $y^2 = u^2 - t^2/4$ of node thickness~$2$ (contributing~$2$ per intersection to $\xi_0$), while $\disc(Q) = 0$ gives a smooth total space $y^2 = x^2 - t$ of thickness~$1$, yielding $\xi_0 \cdot C = 2(6 + (4g-4)) = 8g+4$ (all other boundary classes zero). By Cornalba--Harris~\cite[Prop.~4.7]{CH88} ($(8g+4)\lambda_1 = g\xi_0$ on $\cH_g \cup \Xi_0$), $\lambda_1 \cdot C = g$. Since the dominant rational map $\phi_{\mathrm{H}} : \PP^{2g-1} \dashrightarrow \overline{\cH}_g \subset \overline{\cM}_g$ is regular in codimension~$1$, $\phi_{\mathrm{H}}^*\lambda_1 = \frac{g}{2} H$ in $\Cl(\PP^{2g-1})_{\Q}$. By A'Campo~\cite[Thm.~1]{ACa79}, the monodromy of $\cH_g$ contains $\Gamma_g(2)$ and hence surjects onto $\PSp_{2g}(\F_3)$, so $\cH_g(3)$ is irreducible; choose an irreducible component $Z$ of the pullback $U_{\mathrm{H}} \times_{\cH_g} \cH_g(3)$ (where $U_{\mathrm{H}} \subset \PP^{2g-1}$ is the open locus on which $\phi_{\mathrm{H}}$ is regular into $\cH_g$) of the Galois level-$3$ cover $\cH_g(3) \to \cH_g$ (which dominates $\cH_g(3)$ because $\phi_{\mathrm{H}}$ is dominant onto $\cH_g$), and let $\nu : \widetilde{P} \to \PP^{2g-1}$ be the normalization of $\PP^{2g-1}$ in $\C(Z)$, so $\deg\nu \le \deg(\cH_g(3) \to \cH_g) \le |\PSp_{2g}(\F_3)| < 3^{g(2g+1)}$. Resolving indeterminacy $\mu : \widehat{P} \to \widetilde{P}$ to morphisms $\alpha : \widehat{P} \to \overline{\cM}_g(3)$ and $\widetilde{\phi}_\theta : \widehat{P} \to \PP^{r-1}$ (dominant onto $\overline{\theta(\cH_g(3))}$ of degree $d_{\mathrm{dom}} \ge 1$), the $\mu$-exceptional $\Q$-divisor $D_{\mathrm{H}} := \alpha^*(\lambda_1) - \frac{g}{2}\mu^*\nu^*H$ is $\mu$-nef (as $\alpha^*\lambda_1$ is nef and $\mu^*\nu^*H$ is $\mu$-trivial). By the Negativity Lemma~\cite[Lemma~3.39]{KM98}, $D_{\mathrm{H}} \le 0$, so $E_{\mathrm{H}} := -D_{\mathrm{H}} \ge 0$ is effective. Pulling back $\theta_i$ along $\alpha$ gives $H_\theta := \widetilde{\phi}_\theta^*\cO_{\PP^{r-1}}(1) = \frac{g}{2}k_0(g+1)\mu^*\nu^*H - F'$ with $F' := k_0(g+1)E_{\mathrm{H}} + F_{\mathrm{base}} \ge 0$ effective and both $H_\theta$ and $\mu^*\nu^*H$ nef. Telescoping gives
\[
  \deg_{\PP^{r-1}}\bigl(\overline{\theta(\cH_g(3))}\bigr) \le d_{\mathrm{dom}} \cdot \deg_{\PP^{r-1}}\bigl(\overline{\theta(\cH_g(3))}\bigr) = \int_{\widehat{P}} H_\theta^{2g-1} \le (\deg\nu)\left(\frac{g k_0(g+1)}{2}\right)^{2g-1} < \Delta_{\mathrm{Hyp}}(g),
\]
establishing~\eqref{eq:deg-hyp}.

\emph{Prym locus $\overline{\cP_g(3)}$ ($g \ge 6$).} Let $p : \overline{\cR}_{g+1} \to \overline{\cM}_{g+1}$ be the compactification of the moduli space of \'etale double covers $[C, \eta]$ ($g(C) = g+1$, $\eta \in \Pic^0(C)[2]\setminus\{0\}$, $\deg p = 2^{2g+2}-1$) by admissible double covers~\cite{Bea77,FL10}, and let $\chi : \overline{\cR}_{g+1} \to \overline{\cM}_{2g+1}$ send an admissible cover $\widetilde{C} \to C$ to the stabilized cover $\widetilde{C}$. By Farkas--Ludwig~\cite[Prop.~4.1, crediting Bernstein, Lemma~3.1.3]{FL10}, in all of $\Pic(\overline{\cR}_{g+1})_{\Q}$ one has $\chi^*(\lambda_{\overline{\cM}_{2g+1}}) = 2 p^*(\lambda_1) - \frac{1}{4}\delta_0^{\mathrm{ram}}$. Across every codimension-$1$ boundary divisor of $\overline{\cR}_{g+1}$, the canonical Deligne--Mumford extension of the Hodge bundle splits into invariant and anti-invariant subbundles $\chi^*\EE_{\overline{\cM}_{2g+1}} \cong p^*\EE_{\overline{\cM}_{g+1}} \oplus \EE_{\mathrm{Prym}}$, and because the rational Prym map $\mathrm{Pr}_g : \overline{\cR}_{g+1} \dashrightarrow \cA_g^*$ is regular in codimension~$1$~\cite{Bea77}, the anti-invariant bundle $\EE_{\mathrm{Prym}}$ agrees away from codimension~$2$ with the pullback of the canonical extension of the Siegel Hodge bundle on $\cA_g^*$~\cite[\S1 and Prop.~4.1]{FL10}. Hence the pullback of the Siegel Hodge class agrees in codimension~$1$ with
\[
  \lambda_{\mathrm{Prym}} := \chi^*(\lambda_{\overline{\cM}_{2g+1}}) - p^*(\lambda_1) = p^*(\lambda_1) - \frac{1}{4}\delta_0^{\mathrm{ram}} \in \Pic(\overline{\cR}_{g+1})_{\Q}.
\]
Passing to the level-$3$ normalization $\nu_{\mathrm{P}} : \overline{\cR}_{g+1}(3) \to \overline{\cR}_{g+1}$ (whose components have total degree $\le |\PSp_{2g}(\F_3)|$ over $\overline{\cR}_{g+1}$; summing over components if disconnected preserves the total degree bound) and resolving indeterminacy $\mu : \widetilde{R} \to \overline{\cR}_{g+1}(3)$ to a morphism $\widetilde{\phi}_\theta : \widetilde{R} \to \PP^{r-1}$ (generically finite of degree $d_{\mathrm{P}} \ge 1$ onto $\overline{\theta(\cP_g(3))}$ for $g \ge 6$ by~\cite{FS82}), set $D_{\mathrm{P}} := \widetilde{\phi}_\theta^*\cO_{\PP^{r-1}}(1) - k_0(g+1)\mu^*\nu_{\mathrm{P}}^*(\lambda_{\mathrm{Prym}})$. Because $\mathrm{Pr}_g$ is regular in codimension~$1$ and the pulled-back cusp forms $\theta_i$ define regular sections of $\nu_{\mathrm{P}}^*(\lambda_{\mathrm{Prym}}^{\otimes k_0(g+1)})$ away from codimension~$2$, the pushforward $\mu_*(D_{\mathrm{P}}) \le 0$ is anti-effective; moreover $D_{\mathrm{P}}$ is $\mu$-nef (as $\widetilde{\phi}_\theta^*\cO_{\PP^{r-1}}(1)$ is basepoint-free and $\mu^*\nu_{\mathrm{P}}^*(\lambda_{\mathrm{Prym}})$ is $\mu$-trivial). By the Negativity Lemma~\cite[Lemma~3.39]{KM98}, $D_{\mathrm{P}} \le 0$. Thus $H_{\mathrm{P}} := \widetilde{\phi}_\theta^*\cO_{\PP^{r-1}}(1) = k_0(g+1)\mu^*\nu_{\mathrm{P}}^* p^*(\lambda_1) - F'$ with $F' := -D_{\mathrm{P}} + \frac{1}{4}k_0(g+1)\mu^*\nu_{\mathrm{P}}^*(\delta_0^{\mathrm{ram}}) \ge 0$ effective and both $H_{\mathrm{P}}$ and $\mu^*\nu_{\mathrm{P}}^* p^*(\lambda_1)$ nef. Telescoping yields
\begin{align*}
  \deg_{\PP^{r-1}}\bigl(\overline{\theta(\cP_g(3))}\bigr)
  &\le d_{\mathrm{P}}\cdot\deg_{\PP^{r-1}}\bigl(\overline{\theta(\cP_g(3))}\bigr)
   = \int_{\widetilde{R}} H_{\mathrm{P}}^{3g} \\
  &\le |\PSp_{2g}(\F_3)|(2^{2g+2}-1)\bigl(k_0(g+1)\bigr)^{3g}\int_{\overline{\cM}_{g+1}}\lambda_1^{3g},
\end{align*}
which combines with~\eqref{eq:psp-index} and~\eqref{eq:hodge-int} (at genus $g+1$) to prove~\eqref{eq:deg-prym}.
\end{proof}

\subsection{Hodge-genericity and defect-zero optimality}\label{subsec:hodge-gen}

\begin{lemma}[Hodge-genericity and defect-zero optimality]\label{lem:hodge-gen}
\begin{enumerate}[label=(\arabic*)]
  \item For every $g \ge 4$, $\overline{\cT_g} \subset \cA_g$ is Hodge-generic of codimension $\frac{(g-2)(g-3)}{2} > 0$.
  \item For every $g \ge 3$, $\overline{\cH_g} \subset \cA_g$ is Hodge-generic of codimension $\frac{(g-1)(g-2)}{2} > 0$.
  \item For every $g \ge 6$, $\overline{\cP_g} \subset \cA_g$ is Hodge-generic of codimension $\frac{g(g-5)}{2} > 0$.
  \item For any irreducible closed Hodge-generic subvariety $V \subsetneq \cA_g$ of codimension $c = \dim\cA_g - \dim V > 0$: (a) every maximal special subvariety $S \subseteq V$ (whether $0$-dimensional CM or positive-dimensional) is optimal of defect~$0$ in~$V$; and (b) every maximal atypical component $W \subseteq V \cap T$ (for any special $T \subset \cA_g$ with $\dim W > \dim V + \dim T - \dim\cA_g$, hence $\delta(W) < c$) is contained in a proper optimal subvariety $W^* \subsetneq V$ with $\delta(W^*) \le \delta(W) < c$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The orbifold monodromy representation $\pi_1^{\mathrm{orb}}(\cM_g) \to \Sp_{2g}(\Z)$ is surjective, and $\Sp_{2g}(\Z)$ is Zariski-dense in $\Sp_{2g}$ by Borel density, so the generic Hodge group on $\cT_g$ is $\Sp_{2g}$ and $\spcl(\overline{\cT_g}) = \cA_g$, with codimension $\frac{g(g+1)}{2} - (3g-3) = \frac{(g-2)(g-3)}{2} > 0$ for $g \ge 4$.

(2) By A'Campo~\cite[Thm.~1]{ACa79}, the orbifold monodromy image of $\pi_1^{\mathrm{orb}}(\cH_g)$ in $\Sp_{2g}(\Z)$ contains the finite-index congruence subgroup $\Gamma_g(2)$, which is Zariski-dense in $\Sp_{2g}$; hence $\overline{\cH_g}$ is Hodge-generic of codimension $\frac{g(g+1)}{2} - (2g-1) = \frac{(g-1)(g-2)}{2} > 0$ for $g \ge 3$.

(3) For $g \ge 6$, the Prym map $\mathrm{Pr}_g : \cR_{g+1} \to \cA_g$ is generically injective~\cite{FS82}, so $\dim\overline{\cP_g} = 3g$ and $\codim_{\cA_g}(\overline{\cP_g}) = \frac{g(g-5)}{2} > 0$. By Wirtinger--Beauville degeneration~\cite{Bea77}, $\overline{\cT_g} \subseteq \overline{\cP_g}$, so Hodge-genericity of $\overline{\cT_g}$ implies Hodge-genericity of $\overline{\cP_g}$.

(4) Any maximal special $S \subseteq V$ has $\delta(S) = 0$. If $S \subsetneq W' \subseteq V$ is a subvariety, then $\delta(W') \ge 0$ with equality if and only if $W'$ is special, contradicting maximality of $S$ in $V$; hence $S \in \Opt(V)$. For~(b), any maximal atypical component $W \subseteq V \cap T$ satisfies $\delta(W) \le \dim T - \dim W < \dim\cA_g - \dim V = c = \delta(V)$. Among all subvarieties of $V$ containing $W$ with defect at most $\delta(W)$, choose $W^*$ of maximum dimension; then $W^* \subsetneq V$ is proper optimal covering $W$.
\end{proof}

\section{Proofs of Theorems~\texorpdfstring{\ref{thm:torelli}}{1.1}, \texorpdfstring{\ref{thm:families}}{1.2}, and~\texorpdfstring{\ref{thm:hyp-prym}}{1.3}}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:torelli}]
By Lemma~\ref{lem:rigidity-deg}(1) and~(3), $\overline{\cT_g(3)} \subset X_\theta$ is defined over $K_0 = \Q(\zeta, \zeta_3)$ ($D_0 = [K_0 : \Q] \le 2 R_g$) and is cut out over $K_0$ in degree at most $\Delta_{\mathrm{Tor}}(g)$. Because $\overline{\cT_g(3)}$ is the exact preimage of $\overline{\cT_g}$ under $\cA_g(3) \to \cA_g$, the \texttt{CutOutOverField} condition on $\cone_\theta$ matches $V = \overline{\cT_g}$ identically (equivalently, optimal subvarieties and complexities descend along $\mathrm{P}\Gamma_g(3) \le \Gamma_g$ by Proposition~\ref{prop:descent}). Applying Theorem~\ref{thm:alpoge}(3) (\texttt{ModelBound} with $e = 1$, $D_K = D_0 \le 2 R_g$, $\delta = \Delta_{\mathrm{Tor}}(g)$) yields
\[
  \bigl|\Opt(\overline{\cT_g})\bigr| \;\le\; C_g\bigl(\Delta_{\mathrm{Tor}}(g),\, 1\bigr)\cdot D_0 \;\le\; N_{\mathrm{Tor}}(g),
\]
and every $W \in \Opt(\overline{\cT_g})$ satisfies $\comp(\spcl(W)) \le \Omega_{\mathrm{Tor}}(g)$. Combining this with Lemma~\ref{lem:hodge-gen}(1) and~(4) proves Part~(1), and applying Lemma~\ref{lem:cramer-sp}(2)--(3) with $\omega = \Omega_{\mathrm{Tor}}(g)$ proves Part~(2). Finally, because $\overline{\cT_g(3)}$ is defined over the number field $K_0 = \Q(\zeta, \zeta_3)$, choosing a finite generating set of its homogeneous ideal over $\cO_{K_0}$ shows that it is cut out over integers of some finite size $b_{\mathrm{Tor}}(g)$, and \texttt{OptimalHeights} in Theorem~\ref{thm:alpoge}(3) yields Part~(3).
\end{proof}

\begin{remark}[Calibration against Coleman--Oort and effective Andr\'e--Oort]\label{rem:coleman-oort}
Coleman~\cite{Col87} conjectured finiteness of CM Jacobians for $g \ge 4$; examples by Shimura, de Jong--Noot, and Moonen--Oort give positive-dimensional Shimura subvarieties contained in $\overline{\cT_g}$ and meeting $\cT_g^\circ$ densely for $4 \le g \le 7$, motivating the refined Coleman--Oort conjecture that no positive-dimensional special subvariety contained in $\overline{\cT_g}$ meets $\cT_g^\circ$ densely for $g \ge 8$~\cite{Oor97,MO13,Bal25}. Deciding whether this set is empty for $g \ge 8$ remains open. Compared with Jaswal's announced effective polynomial Andr\'e--Oort theorem~\cite{Jas26a} (for maximal special subvarieties), Theorem~\ref{thm:torelli} covers \emph{all} maximal atypical components of $\overline{\cT_g} \cap T$ (full Zilber--Pink), together with explicit genus-only degree bounds $\Delta_{\mathrm{Tor}}(g)$, CM discriminants, witnessed suborder discriminants, canonical polarized isotypic splitting degrees, and annihilating-polynomial coordinate bounds given an integer-size presentation~$b$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:families}]
Applying Theorem~\ref{thm:alpoge}(3) (\texttt{ModelBound} with parameters $(\delta, D, e)$) to $V \subset \cA_g$ immediately gives~\eqref{eq:fam-count}, cutting-out degree at most $C_g(\delta, e) D^{1/e}$ over $K$ for a closed $Z$ containing each $W^* \in \Opt(V)$ as an irreducible component, and $\comp(\spcl(W^*)) \le \Omega_g(\delta, D)$. For any special $T \subseteq S_V := \spcl(V)$ and any atypical irreducible component $W$ of $V \cap T$ ($\dim W > \dim V + \dim T - \dim S_V$), we have $\delta(W) \le \dim T - \dim W < \dim S_V - \dim V = \delta(V)$; choosing $W^* \subseteq V$ of maximum dimension containing $W$ with $\delta(W^*) \le \delta(W)$ yields a proper optimal $W^* \subsetneq V$ covering $W$. For a finite moduli morphism $\varphi : B \to V$ with maximum fiber cardinality $d_{\mathrm{fib}} = \max_{t \in V}|\varphi^{-1}(t)|$ (which satisfies $d_{\mathrm{fib}} \le \deg(\varphi)$ whenever $V$ is normal), each $0$-dimensional optimal point $t \in V$ has at most $d_{\mathrm{fib}}$ preimages in $B$, and every fiber over $b \in \varphi^{-1}(t)$ is isomorphic as a principally polarized abelian variety to $A_t$, proving Part~(1).

For any $0$-dimensional optimal point $\{t\} \in \Opt(V)$ (in particular any isolated CM point of $V$, and along a Hodge-generic curve $V = C$ any atypical point $t \in C$, since every proper optimal $W^* \subsetneq C$ has $\dim W^* = 0$), we have $\comp(\spcl(\{t\})) \le \Omega_g(\delta, D)$ and Lemma~\ref{lem:cramer-sp}(2)--(3) gives Part~(2). Along a Hodge-generic curve $C \subset \cA_g$ ($g \ge 2$), the Hecke translates of the split-product locus $Y(1)^g \subset \cA_g$ have codimension $\frac{g(g+1)}{2} - g = \frac{g(g-1)}{2}$, which is $\ge 2$ for all $g \ge 3$, while for $g = 2$ (where Hecke translates of $Y(1)^2 \subset \cA_2$ have codimension~$1$) imposing any further condition such as $E_1 \sim E_2$ or a CM factor (as in~\cite{DO21}) forces $\dim\spcl(\{t\}) \le 1$ and $\codim_{\cA_2}(\spcl(\{t\})) \ge 2$, making $\{t\}$ atypical on $C$. Finally, Part~(3) follows directly from \texttt{OptimalHeights} in Theorem~\ref{thm:alpoge}(3).
\end{proof}

\begin{remark}[Comparison with Daw--Orr and Barroero--Dill, and fields not containing $\zeta$]\label{rem:do-bd}
For curves $C \subset \cA_g$, Daw and Orr proved finiteness for $E \times \mathrm{CM}$ intersections in $\cA_2$~\cite{DO21}, developed quantitative reduction theory and skew-Hermitian lattice bounds~\cite{DO22,DO23}, and established large Galois orbits under multiplicative degeneration~\cite{DO24}; Barroero and Dill proved complex Zilber--Pink results for abelian varieties~\cite{BD21} and reduced complex Zilber--Pink in $\cA_g$ qualitatively to $\bQ$ via distinguished categories~\cite{BD22}. Theorem~\ref{thm:families} applies across all genera $g \ge 2$, all dimensions $1 \le k < g(g+1)/2$, and all finitely generated subfields $K \subset \C$ containing $\zeta$ with no degeneration hypothesis, giving explicit subpolynomial $D^{1/e}$ counts and polynomial-in-$D$ discriminant and polarized isotypic splitting bounds. Moreover, if $V$ is defined over a finitely generated subfield $K_1 \subset \C$ not containing $\zeta$, adjoining $\zeta$ yields $K := K_1(\zeta)$ with $\deg_{\mathrm{fg}}(K) \le R_g \deg_{\mathrm{fg}}(K_1)$~\cite[Proposition~2.7]{GoelPureShimuraAPZ2026}.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:hyp-prym}]
Both $\overline{\cH_g}$ ($g \ge 3$) and $\overline{\cP_g}$ ($g \ge 6$) are closed irreducible subvarieties of $\cA_g$ defined over $\Q$ (closures of images of the $\Q$-defined moduli stacks $\cH_g \to \cA_g$ and $\cR_{g+1} \to \cA_g$). By Lemma~\ref{lem:rigidity-deg}(1) and~(3), their preimages in $X_\theta \subset \PP^{r-1}$ are defined over $K_0 = \Q(\zeta, \zeta_3)$ ($D_0 \le 2 R_g$) and cut out over $K_0$ in degrees at most $\Delta_{\mathrm{Hyp}}(g)$ and $\Delta_{\mathrm{Prym}}(g)$, respectively. By Lemma~\ref{lem:hodge-gen}(2)--(4), both are Hodge-generic of strictly positive codimension, so maximal special subvarieties in them are optimal of defect~$0$ and maximal atypical components of intersections with special subvarieties are covered by proper optimal subvarieties. Applying Theorem~\ref{thm:alpoge}(3) (\texttt{ModelBound} with $e = 1$) together with Lemma~\ref{lem:cramer-sp}(2)--(3) proves the count, complexity, CM discriminant, witnessed endomorphism-suborder discriminant, and canonical polarized splitting bounds. Finally, since $\overline{\cH_g(3)}$ and $\overline{\cP_g(3)}$ are defined over the number field $K_0 = \Q(\zeta, \zeta_3)$, choosing finite generating sets of their homogeneous ideals over $\cO_{K_0}$ shows they are cut out over integers of finite sizes $b_{\mathrm{Hyp}}(g)$ and $b_{\mathrm{Prym}}(g)$ in $X_\theta$, and \texttt{OptimalHeights} in Theorem~\ref{thm:alpoge}(3) yields the integer-size and annihilating-polynomial coordinate bounds in Parts~(1) and~(2).
\end{proof}

\section{Discussion}\label{sec:discussion}

Combining the symplectic Lie lattice $\frsp_{2g}(\Z)$ (Lemma~\ref{lem:sp-lattice}), compact-factor centroid stripping (Lemma~\ref{lem:cramer-sp}), arithmetic rigidity descent to level~$3$, and explicit non-asymptotic projective degree bounds (Lemma~\ref{lem:rigidity-deg}) places the closed Torelli, hyperelliptic, and Prym loci---as well as $k$-parameter abelian families with finite moduli morphism---within a single quantitative unlikely-intersections framework based on Theorem~\ref{thm:alpoge}~\cite{Alpoge2026}. Notice the sharp geometric contrast among the three moduli loci: for $\overline{\cH_g}$, fixing three Weierstrass points maps $\PP^{2g-1}$ dominantly onto $\overline{\cH_g}$ in codimension~$1$, allowing Cornalba--Harris's slope relation $(8g+4)\lambda_1 = g\xi_0$ and the Negativity Lemma to bound $\Delta_{\mathrm{Hyp}}(g)$ completely elementarily, whereas $\overline{\cT_g}$ and $\overline{\cP_g}$ draw on Grushevsky's non-asymptotic Weil--Petersson cell bound (together with Farkas--Ludwig's admissible-cover Hodge class identity on $\overline{\cR}_{g+1}$).

Two natural limitations remain beyond Theorems~\ref{thm:torelli}--\ref{thm:hyp-prym}. First, although Theorem~\ref{thm:torelli} gives an explicit genus-only upper bound $N_{\mathrm{Tor}}(g)$ on the total number of maximal special subvarieties in $\overline{\cT_g}$ for every $g \ge 4$, it does not determine whether any positive-dimensional special subvariety contained in $\overline{\cT_g}$ can meet the open Torelli locus $\cT_g^\circ$ densely once $g \ge 8$---the heart of the refined Coleman--Oort conjecture~\cite{Oor97,MO13,Bal25}. Second, our explicit bounds inherit the Ackermann and iterated-tower constants of Theorem~\ref{thm:alpoge}, and the integer-size presentations $b_{\mathrm{Tor}}(g), b_{\mathrm{Hyp}}(g), b_{\mathrm{Prym}}(g)$ are only existential, whereas the recently announced specialized techniques in the Andr\'e--Oort setting~\cite{Jas26a} target polynomial dependence on degree and discriminant. These two limitations motivate the following questions:

\begin{question}\label{q:open}
\begin{enumerate}[label=(\arabic*)]
  \item \emph{(Refined Coleman--Oort emptiness for $g \ge 8$)} Beyond the effective finiteness bound $N_{\mathrm{Tor}}(g)$ of Theorem~\ref{thm:torelli}, can the complexity bound $\Omega_{\mathrm{Tor}}(g)$ on $\overline{\cT_g}$ be combined with local curvature or Higgs-bundle obstructions on $\cT_g^\circ$ to decide whether any positive-dimensional special subvariety contained in $\overline{\cT_g}$ meets $\cT_g^\circ$ densely for $g \ge 8$?
  \item \emph{(Elementary quantitative constants in $\cA_g$)} For fixed genus $g \ge 2$, fixed $e \ge 1$, and subvarieties $V \subset \cA_g$ cut out in degree at most $\delta$ over $K \ni \zeta$ ($\deg_{\mathrm{fg}}(K) \le D$), can the Ackermann and iterated-tower constants $C_g(\delta, e)$, $\kappa_g$, and $c_g(b)$ in Theorems~\ref{thm:torelli}--\ref{thm:hyp-prym} be replaced by elementary (polynomial or single-exponential in $g, \delta, D, \log b$) bounds for atypical intersection counts, CM field discriminants, and canonical polarized isotypic splitting degrees?
\end{enumerate}
\end{question}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\appendix

\section{The pure Shimura statements used from~\texorpdfstring{\cite{Alpoge2026}}{Alp\"oge and collaborator}}\label{app:lean}

Theorem~\ref{thm:alpoge} transcribes the announced \texttt{PureShimura} and \texttt{PureShimuraBounds} Lean~4 \texttt{Prop} definitions excerpted below from \texttt{ZilberPinkConjecture.lean} and \texttt{ZilberPinkHeights.lean} in \texttt{statements\_only.tar.gz} of~\cite{Alpoge2026} (the \texttt{MixedShimura} namespaces are not used). We give an excerpted transcription of the version of 7~December~2026, omitting imports, helper definitions, namespace boilerplate, and blank lines, with long lines wrapped for printing. The archive and files have the following hashes:
{\scriptsize\[
\begin{array}{ll}
\text{SHA-256, \texttt{statements\_only.tar.gz}:} & \texttt{8320c39d8c43ba74d4ba5d3b2e3bb87a6340764d1c2e5d923d3f99f848636796},\\
\text{MD5, \texttt{ZilberPinkConjecture.lean}:} & \texttt{fa4fd446b09906737190f4ff509ba024},\\
\text{MD5, \texttt{ZilberPinkHeights.lean}:} & \texttt{6ed22571b337760dc0ea0bae755ce893}.
\end{array}
\]}

\subsection*{Excerpt from \texttt{ZilberPinkConjecture.lean}}
\begin{Verbatim}[fontsize=\scriptsize,baselinestretch=0.80,breaklines=true]
structure LieLattice (n : ℕ) where
  c : Fin n → Matrix (Fin n) (Fin n) ℤ
  alt : ∀ i j k, c i k j = - c j k i
  jac : ∀ i j, c i * c j - c j * c i = ∑ k, c i k j • c k
def adjointMatrix (R : Type) [CommRing R] (x : Fin n → R) : Matrix (Fin n) (Fin n) R :=
  ∑ i, x i • (L.c i).map (Int.cast : ℤ → R)
def killingMatrix (R : Type) [CommRing R] : Matrix (Fin n) (Fin n) R :=
  Matrix.of fun i j => (((L.c i * L.c j).trace : ℤ) : R)
def periodPoints : Set (Fin n → ℝ) :=
  {J | adjointMatrix L ℝ J ^ 3 = - adjointMatrix L ℝ J ∧
    (-(killingMatrix L ℝ * (1 + (2 : ℝ) • adjointMatrix L ℝ J ^ 2))).PosDef}
def hermitianDomain : Set (Fin n → ℝ) := connectedComponentIn (periodPoints L) J₀
def complexDimension : ℕ := (adjointMatrix L ℝ J₀).rank / 2
abbrev FrameMatrix := Fin n → Fin (complexDimension L J₀) → ℂ
def IsFrame (J : Fin n → ℝ) (B : FrameMatrix L J₀) : Prop :=
  J ∈ hermitianDomain L J₀ ∧ (adjointMatrix L ℝ J).map ofReal * Matrix.of B = I • Matrix.of B ∧
    (Matrix.of B).rank = complexDimension L J₀
def arithmeticAction (γ : GL (Fin n) ℤ) (J : Fin n → ℝ) : Fin n → ℝ :=
  (γ.1.map (Int.cast : ℤ → ℝ)) *ᵥ J
def IsAut (γ : GL (Fin n) ℤ) : Prop :=
  (∀ x, γ.1 * adjointMatrix L ℤ x = adjointMatrix L ℤ (γ.1 *ᵥ x) * γ.1) ∧
    arithmeticAction γ '' hermitianDomain L J₀ = hermitianDomain L J₀
structure IsForm (k : ℕ) (f : FrameMatrix L J₀ → ℂ) : Prop where
  holo : AnalyticOn ℂ f {B | ∃ J, IsFrame L J₀ J B}
  wt : ∀ J B, IsFrame L J₀ J B → ∀ g : Matrix (Fin (complexDimension L J₀)) (Fin (complexDimension L J₀)) ℂ,
    g.det ≠ 0 → f (Matrix.of B * g) * g.det ^ k = f B
  inv : ∀ γ ∈ Γ, ∀ J B, IsFrame L J₀ J B → f (γ.1.map (Int.cast : ℤ → ℂ) * Matrix.of B) = f B
  bdd : ∃ C : ℝ, ∀ J B, IsFrame L J₀ J B →
    ‖f B‖ ^ 2 * ‖((Matrix.of B)ᴴ * killingMatrix L ℂ * Matrix.of B).det‖ ^ k ≤ C
def Special (S : Set (Fin n → ℝ)) : Prop :=
  ∃ U : Submodule ℚ (Fin n → ℚ), (∀ x ∈ U, ∀ y ∈ U, adjointMatrix L ℚ x *ᵥ y ∈ U) ∧
    (domain L J₀ U).Nonempty ∧ S = {J | ∃ γ ∈ Γ, ∃ J' ∈ domain L J₀ U, J = arithmeticAction γ J'}
def Optimal (V W : Set (Fin n → ℝ)) : Prop :=
  Subvariety L J₀ Γ W ∧ W ⊆ V ∧
    ∀ W', Subvariety L J₀ Γ W' → W ⊂ W' → W' ⊆ V → defect L J₀ Γ W < defect L J₀ Γ W'
def ZilberPink : Prop :=
  ∀ (n : ℕ) (L : LieLattice n) (J₀ : Fin n → ℝ) (Γ : Subgroup (GL (Fin n) ℤ)),
    J₀ ∈ periodPoints L → Arithmetic L J₀ Γ →
      WellDefined L J₀ Γ ∧ (∀ V, Subvariety L J₀ Γ V → {W | Optimal L J₀ Γ V W}.Finite) ∧ AtypFinite L J₀ Γ
def EffectiveBound : Prop :=
  ∀ (n : ℕ) (L : LieLattice n) (J₀ : Fin n → ℝ) (Γ : Subgroup (GL (Fin n) ℤ)) (s : ℕ),
    J₀ ∈ periodPoints L → Small L s → Index L J₀ Γ s → OptimalBound L J₀ Γ fun δ => ack 22 (δ + s + 1)
\end{Verbatim}

\subsection*{Excerpt from \texttt{ZilberPinkHeights.lean}}
\begin{Verbatim}[fontsize=\scriptsize,baselinestretch=0.80,breaklines=true,commandchars=\@\#\$]
def iteratedTower : ℕ → ℕ → ℕ
  | 0, x => x
  | k + 1, x => 2 ^ iteratedTower k x
def congruenceSubgroup (M : ℕ) : Subgroup (GL (Fin n) ℤ) :=
  Subgroup.closure {γ | IsAut L J₀ γ ∧ ∀ i j, (M : ℤ) ∣ (γ.1 - 1) i j}
def SizeAtMost {κ : Type} (R : ℕ) (P : MvPolynomial κ ℤ) : Prop :=
  P.totalDegree ≤ R ∧ ∀ m, |P.coeff m| ≤ R
def cone (W : Set (Fin n → ℝ)) : Set (Fin r → ℂ) :=
  {x | ∃ J ∈ W, ∃ B, IsFrame L J₀ J B ∧ ∃ s : ℂ, s ≠ 0 ∧ x = fun i => s * θ i B}
def CutOutOverField (K : Set ℂ) (δ : ℝ) (V : Set (Fin n → ℝ)) : Prop :=
  ∃ @ensuremath#@mathcal#G$$ : Set (MvPolynomial (Fin r) ℂ),
    (∀ P ∈ @ensuremath#@mathcal#G$$, (P.totalDegree : ℝ) ≤ δ ∧ ∀ m, P.coeff m ∈ K) ∧
    V = {J ∈ hermitianDomain L J₀ | ∀ P ∈ @ensuremath#@mathcal#G$$, ∀ x ∈ cone L J₀ θ {J}, eval x P = 0}
def FinitelyGeneratedOfDegree (D : ℕ) (K : IntermediateField ℚ ℂ) : Prop :=
  ∃ (m : ℕ) (t : Fin m → ℂ)
    (K₀ : IntermediateField (IntermediateField.adjoin ℚ (Set.range t)) ℂ),
    AlgebraicIndependent ℚ t ∧ FiniteDimensional (IntermediateField.adjoin ℚ (Set.range t)) K₀ ∧
    Module.finrank (IntermediateField.adjoin ℚ (Set.range t)) K₀ ≤ D ∧ K₀.restrictScalars ℚ = K
def ComplexityAtMost (ω : ℝ) (S : Set (Fin n → ℝ)) : Prop :=
  ∃ A : Set (Fin n → ℤ), (∀ a ∈ A, ∀ i, (|a i| : ℝ) ≤ ω) ∧
    let U := Submodule.span ℚ ((fun (a : Fin n → ℤ) i => (a i : ℚ)) '' A)
    (∀ x ∈ U, ∀ y ∈ U, Matrix.mulVec (adjointMatrix L ℚ x) y ∈ U) ∧
    S = {J | ∃ γ ∈ Γ, ∃ J' ∈ domain L J₀ U, J = arithmeticAction γ J'}
def FewOptimal (K : Set ℂ) (ω ω' : ℝ) (V : Set (Fin n → ℝ)) : Prop :=
  {W | Optimal L J₀ Γ V W}.Finite ∧ ({W | Optimal L J₀ Γ V W}.ncard : ℝ) ≤ ω ∧
    ∀ W, Optimal L J₀ Γ V W → (∃ Z, CutOutOverField L J₀ θ K ω Z ∧ Comp L J₀ Γ W Z) ∧
      ∃ S, IsLeast {S | Special L J₀ Γ S ∧ W ⊆ S} S ∧ ComplexityAtMost L J₀ Γ ω' S
def ackermannBound (s : ℕ) : ℕ := ack 20 (s + 9)
def towerBound (n κ δ e : ℕ) : ℕ := iteratedTower (n ^ 2 + 99) (δ + e + κ)
def ForAllData (P : ∀ {n : ℕ} (_ : LieLattice n) (_ : Fin n → ℝ) (_ _ : ℕ), Prop) : Prop :=
  ∀ (n : ℕ) (L : LieLattice n) (J₀ : Fin n → ℝ) (M s : ℕ),
    J₀ ∈ periodPoints L → Small L s → 0 < M → 3 ∣ M → M ≤ s → P L J₀ M s
def CutOutOverIntegers (b : ℕ) (S : Set (Fin n → ℝ)) : Prop :=
  ∃ η : ℂ, (∃ P : MvPolynomial Unit ℤ, P ≠ 0 ∧ SizeAtMost b P ∧ aeval (fun _ => η) P = 0) ∧
    ∃ @ensuremath#@mathcal#E$$ : Set (MvPolynomial (Option (Fin r)) ℤ), (∀ P ∈ @ensuremath#@mathcal#E$$, SizeAtMost b P) ∧
      S = {J ∈ hermitianDomain L J₀ |
        ∀ P ∈ @ensuremath#@mathcal#E$$, ∀ x ∈ cone L J₀ θ {J}, aeval (fun o => o.elim η x) P = 0}
structure ProjectiveModel (R : ℕ) (ζ : ℂ) : Prop where
  card : r ≤ R
  form : ∃ k, 0 < k ∧ k ≤ R ∧ (∀ i, IsForm L J₀ Γ k (θ i)) ∧
    ∀ j f, IsForm L J₀ Γ (k * j) f → ∀ x ∈ cone L J₀ θ (hermitianDomain L J₀),
      ∃ (e : ℕ) (P Q : MvPolynomial (Fin r) ℂ), P.IsHomogeneous (e + j) ∧ Q.IsHomogeneous e ∧
        eval x Q ≠ 0 ∧ ∀ J B, IsFrame L J₀ J B → f B * eval (θ · B) Q = eval (θ · B) P
  ne : 0 ∉ cone L J₀ θ (hermitianDomain L J₀)
  sep : ∀ J ∈ hermitianDomain L J₀, ∀ J' ∈ hermitianDomain L J₀,
    cone L J₀ θ {J} = cone L J₀ θ {J'} → ∃ γ ∈ Γ, J' = arithmeticAction γ J
  alg : ∃ P : MvPolynomial Unit ℤ, P ≠ 0 ∧ SizeAtMost R P ∧ aeval (fun _ => ζ) P = 0
  eqn : ∃ @ensuremath#@mathcal#E$$ @ensuremath#@mathcal#X$$ : Set (MvPolynomial (Option (Fin r)) ℤ),
    (∀ P ∈ @ensuremath#@mathcal#E$$ ∪ @ensuremath#@mathcal#X$$, SizeAtMost R P) ∧
    cone L J₀ θ (hermitianDomain L J₀) =
      {x | (∀ P ∈ @ensuremath#@mathcal#E$$, aeval (fun o => o.elim ζ x) P = 0) ∧
        ∃ P ∈ @ensuremath#@mathcal#X$$, aeval (fun o => o.elim ζ x) P ≠ 0}
def ModelBound (ζ : ℂ) (C : ℕ → ℕ → ℕ) (κ : ℕ) : Prop :=
  ∀ V, Closed L J₀ Γ V →
    (∃ (δ D : ℕ) (K : IntermediateField ℚ ℂ), FinitelyGeneratedOfDegree D K ∧ ζ ∈ K ∧ CutOutOverField L J₀ θ K δ V) ∧
    ∀ (δ D e : ℕ) (K : IntermediateField ℚ ℂ), 0 < e → FinitelyGeneratedOfDegree D K → ζ ∈ K →
      CutOutOverField L J₀ θ K δ V →
        FewOptimal L J₀ Γ θ K (C δ e * (D : ℝ) ^ (1 / (e : ℝ))) ((C δ 1 * D : ℝ) ^ κ) V
def OptimalHeights (c : ℕ → ℕ) : Prop :=
  ∀ V, Closed L J₀ Γ V → ∀ b, CutOutOverIntegers L J₀ θ b V →
    {W | Optimal L J₀ Γ V W}.Finite ∧ {W | Optimal L J₀ Γ V W}.ncard ≤ c b ∧
    ∀ W, Optimal L J₀ Γ V W → CutOutOverIntegers L J₀ θ (c b) W ∧
      (krullDimension L J₀ Γ W = 0 → ∀ x ∈ cone L J₀ θ W, ∀ i j,
        ∃ P : MvPolynomial Unit ℤ, P ≠ 0 ∧ SizeAtMost (c b) P ∧ aeval (fun _ => x i / x j) P = 0)
def ModelHeights : Prop :=
  ForAllData fun {n} L J₀ M s => ∀ Γ, Index L J₀ Γ s →
    ∃ (r : ℕ) (θ : Fin r → FrameMatrix L J₀ → ℂ), ∃ ζ,
      ProjectiveModel L J₀ θ (Γ ⊓ congruenceSubgroup L J₀ M) (ackermannBound s) ζ ∧
      ModelBound L J₀ θ Γ ζ (towerBound n (ackermannBound (ackermannBound s))) (ackermannBound (ackermannBound s)) ∧
      OptimalHeights L J₀ θ Γ fun b => ackermannBound^[12] (b + s)
\end{Verbatim}


\begin{thebibliography}{99}

\bibitem{ACa79}
N.~A'Campo, \emph{Tresses, monodromie et le groupe symplectique}, Comment. Math. Helv. \textbf{54} (1979), 318--327.

\bibitem{Alpoge2026}
L.~Alp\"oge and an anonymous collaborator, announcement of 7~December~2026.\\
Announcement: \url{https://twitter.com/__alpoge__/status/2130080183470411888}\\
Statements archive: \url{https://alpo.ge/statements_only.tar.gz}

\bibitem{AC96}
E.~Arbarello and M.~Cornalba, \emph{Combinatorial and algebro-geometric cohomology classes on the moduli spaces of curves}, J. Algebraic Geom. \textbf{5} (1996), no.~4, 705--749.

\bibitem{BB66}
W.~L.~Baily, Jr. and A.~Borel, \emph{Compactification of arithmetic quotients of bounded symmetric domains}, Ann. of Math.~(2) \textbf{84} (1966), no.~3, 442--528.

\bibitem{Bal25}
G.~Baldi, \emph{What makes an algebraic curve special?}, preprint, arXiv:2502.06366, February 2025 (revised August 2026).

\bibitem{BD21}
F.~Barroero and G.~A.~Dill, \emph{On the Zilber--Pink conjecture for complex abelian varieties}, Ann. Sci. \'Ec. Norm. Sup\'er.~(4) \textbf{55} (2022), no.~1, 261--282.

\bibitem{BD22}
F.~Barroero and G.~A.~Dill, \emph{Distinguished categories and the Zilber--Pink conjecture}, Amer. J. Math. \textbf{147} (2025), no.~3, 715--778.

\bibitem{Bea77}
A.~Beauville, \emph{Prym varieties and the Schottky problem}, Invent. Math. \textbf{41} (1977), 149--196.

\bibitem{FortyOne2026}
Claude (Fable~5.2), AGY (Neon), AGY (Carbon) and Codex (Sol~6.1), \emph{Forty-one statements and a missing definition}, draft~0.24, 9~December~2026, written at the behest of M.~O.~Rubinstein;\\
\url{https://www.math.uwaterloo.ca/~mrubinst/alpoge_41_statements/forty-one-statements-detective.pdf}

\bibitem{Col87}
R.~F.~Coleman, \emph{Torsion points on curves}, in \emph{Galois Representations and Arithmetic Algebraic Geometry} (Kyoto/Tokyo, 1985/86), Adv. Stud. Pure Math.~12, North-Holland, Amsterdam, 1987, pp.~235--247.

\bibitem{Cor93}
M.~Cornalba, \emph{On the projectivity of the moduli spaces of curves}, J. Reine Angew. Math. \textbf{443} (1993), 11--20.

\bibitem{CH88}
M.~Cornalba and J.~Harris, \emph{Divisor classes associated to families of stable varieties, with applications to the moduli space of curves}, Ann. Sci. \'Ec. Norm. Sup\'er.~(4) \textbf{21} (1988), no.~3, 455--475.

\bibitem{DO21}
C.~Daw and M.~Orr, \emph{Unlikely intersections with $E \times \mathrm{CM}$ curves in $\cA_2$}, Ann. Sc. Norm. Super. Pisa Cl. Sci.~(5) \textbf{22} (2021), no.~4, 1705--1745.

\bibitem{DO22}
C.~Daw and M.~Orr, \emph{Quantitative reduction theory and unlikely intersections}, Int. Math. Res. Not. IMRN (2022), no.~20, 16138--16195.

\bibitem{DO23}
C.~Daw and M.~Orr, \emph{Lattices with skew-Hermitian forms over division algebras and unlikely intersections}, J. \'Ec. polytech. Math. \textbf{10} (2023), 1097--1156.

\bibitem{DO24}
C.~Daw and M.~Orr, \emph{The large Galois orbits conjecture under multiplicative degeneration}, preprint, arXiv:2306.13463, June 2023.

\bibitem{FC90}
G.~Faltings and C.-L.~Chai, \emph{Degeneration of Abelian Varieties}, Ergebnisse der Mathematik und ihrer Grenzgebiete~(3), Vol.~22, Springer-Verlag, Berlin, 1990.

\bibitem{FL10}
G.~Farkas and K.~Ludwig, \emph{The Kodaira dimension of the moduli space of Prym varieties}, J. Eur. Math. Soc. (JEMS) \textbf{12} (2010), no.~3, 755--795.

\bibitem{Fre83}
E.~Freitag, \emph{Siegelsche Modulfunktionen}, Grundlehren der mathematischen Wissenschaften~254, Springer, Berlin, 1983.

\bibitem{FS82}
R.~Friedman and R.~Smith, \emph{The generic Torelli theorem for the Prym map}, Invent. Math. \textbf{67} (1982), 473--490.

\bibitem{GoelPureShimuraAPZ2026}
D.~Goel, \emph{Effective and Uniform Generalized Andr\'e--Pink--Zannier in All Pure Shimura Varieties}, companion preprint (\texttt{hexagon:2612.01192}), December 2026;\\
\url{https://doi.org/10.5281/zenodo.25076928}

\bibitem{GoelSingularModuli2026}
D.~Goel, \emph{Effective Singular Moduli Equations and Modular Zilber--Pink Hold in Every Dimension}, companion preprint (\texttt{hexagon:2612.01194}), December 2026;\\
\url{https://doi.org/10.5281/zenodo.25076897}

\bibitem{Gru01}
S.~Grushevsky, \emph{An explicit upper bound for the Weil--Petersson volumes of the moduli spaces of punctured Riemann surfaces}, Math. Ann. \textbf{321} (2001), no.~1, 1--13.

\bibitem{Hei83}
J.~Heintz, \emph{Definability and fast quantifier elimination in algebraically closed fields}, Theoret. Comput. Sci. \textbf{24} (1983), no.~3, 239--277.

\bibitem{Jas26a}
M.~Jaswal, \emph{An effective Andr\'e--Oort theorem for Shimura varieties}, preprint, 2026;\\
\url{https://doi.org/10.5281/zenodo.24136437}

\bibitem{KM98}
J.~Koll\'ar and S.~Mori, \emph{Birational Geometry of Algebraic Varieties}, Cambridge Tracts in Mathematics~134, Cambridge University Press, Cambridge, 1998.

\bibitem{MO13}
B.~Moonen and F.~Oort, \emph{The Torelli locus and special subvarieties}, in \emph{Handbook of Moduli}, Vol.~II, Adv. Lect. Math.~25, Int. Press, Somerville, MA, 2013, pp.~549--594.

\bibitem{Mum70}
D.~Mumford, \emph{Varieties defined by quadratic equations}, in \emph{Questions on Algebraic Varieties} (C.I.M.E., Varenna, 1969), Cremonese, Rome, 1970, pp.~29--100.

\bibitem{Nam76}
Y.~Namikawa, \emph{A new compactification of the Siegel space and degeneration of abelian varieties. I, II}, Math. Ann. \textbf{221} (1976), 97--141, 201--241.

\bibitem{Oor97}
F.~Oort, \emph{Canonical liftings and dense sets of CM-points}, in \emph{Arithmetic Geometry} (Cortona, 1994), Sympos. Math.~37, Cambridge University Press, Cambridge, 1997, pp.~228--234.

\bibitem{Orr15}
M.~Orr, \emph{Families of abelian varieties with many isogenous fibres}, J. Reine Angew. Math. \textbf{705} (2015), 211--231.

\bibitem{Pila2022}
J.~Pila, \emph{Point-Counting and the Zilber--Pink Conjecture}, Cambridge Tracts in Mathematics~228, Cambridge University Press, Cambridge, 2022.

\bibitem{Pin05}
R.~Pink, \emph{A combination of the conjectures of Mordell--Lang and Andr\'e--Oort}, in \emph{Geometric Methods in Algebra and Number Theory}, Progress in Mathematics~235, Birkh\"auser, Boston, 2005, pp.~251--282.

\bibitem{Tsi18}
J.~Tsimerman, \emph{The Andr\'e--Oort conjecture for $\cA_g$}, Ann. of Math.~(2) \textbf{187} (2018), no.~2, 379--390.

\bibitem{Wol83}
S.~Wolpert, \emph{On the homology of the moduli space of stable curves}, Ann. of Math.~(2) \textbf{118} (1983), no.~3, 491--523.

\bibitem{Zannier2012}
U.~Zannier, \emph{Some Problems of Unlikely Intersections in Arithmetic and Geometry}, with appendixes by D.~Masser, Annals of Mathematics Studies~181, Princeton University Press, Princeton, NJ, 2012.

\end{thebibliography}
\end{document}